\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Deterministic simulation under restricted certificate access},pdfauthor={OpenAI ChatGPT},pdfsubject={State complexity and upper bounds for deterministic simulation}}
\renewcommand{\headrulewidth}{0.3pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}\renewcommand{\headrulewidth}{0pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pclass}{\mathsf P}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\lf}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\pos}[1]{\left(#1\right)_{+}}
\DeclareMathOperator{\lcm}{lcm}

\DeclareMathOperator{\Var}{Var}

\allowdisplaybreaks[2]
\begin{document}
\title{\bfseries Deterministic simulation under restricted\\ certificate access\\[6pt]
\large Counting quantifiers in width two and unary state complexity}
\author{Kaoru Aguilera Katayama}
\date{Research draft 20 \enspace$\cdot$\enspace 20 December 2026}
\maketitle
\fancypagestyle{repository}{%
  \fancyhf{}%
  \fancyfoot[L]{\footnotesize Research archive\quad
  \url{https://github.com/PolloXDDD/pnp-trial-astra-repo}}%
  \fancyfoot[R]{\small\thepage}%
  \renewcommand{\headrulewidth}{0pt}}
\thispagestyle{repository}

\begin{abstract}
We study upper bounds for deterministic simulation motivated by
$\Pclass$ versus $\NP$. A width-two oblivious program may reread
individual certificate bits in any order. We compute its number of
successful certificates, capped at $c$, in optimal width $2c+1$ while
preserving the public query schedule. If at most $k$ certificates
succeed per input, at most $2k$ ever succeed.

Allowing affine queries that mix public and private bits, we
characterize the predicates $q$ of the certificate count that always
preserve width two. The indices $i$ with $q(i)\ne q(i+1)$, written
in binary, must form an affine space or the empty set. This gives
polynomial-time elimination for arbitrary sequences of such
quantifiers. Four public bits suffice to witness every failure.
This characterization is verified in Lean. For predicates with
parameters and partial tables we give an exact test on triples.
At width three, two visits to each private bit suffice to represent
all of $\NP$.

For one-way unary automata let $D(n,k)$ be
the maximum deterministic state count required for $n$ states and
at most $k$ accepting paths per word. For fixed $k$ let $y$ be the
largest prime with $\sum_{p\le y}\sqrt p\le\sqrt{nk}$. We prove
\[
 \log D(n,k)=\sum_{p\le y}\log p+\tfrac54\sqrt y+o(\sqrt y).
\]
The coefficient reflects two uses of the same prime in the periods
of different runs. We identify distinct transitions in the leading
term and the correction as $k$ grows. We determine the leading curve,
the variational correction and its analogue for a fixed return.
A three-term expansion quantifies the value of repeated classes.
We determine the sharp growth rate of the required cover length.
For every fixed length a simultaneous price gives the exact third
coefficient, with certified rational approximations. The optimal price
first increases locally at length seven. Under the Riemann
hypothesis we locate the optimal coefficient of a smooth upper bound
within an interval of length $0.000042$. These results leave $\Pclass$ versus $\NP$ open.
\end{abstract}

\medskip
\noindent\textbf{Reading guide.}
The binary results are in Sections~\ref{sec:boundary}--\ref{sec:arity}.
The unary estimates are summarized in Theorem~\ref{thm:summary}.
Section~\ref{sec:rh} specifies the external analytic input.
Sections~\ref{sec:sharp-price} and~\ref{sec:turns} give the prices for fixed lengths.
Section~\ref{sec:limits} lists open questions.
Appendix~\ref{app:checks} identifies the results checked in Lean.


\clearpage
\begingroup
\small
\let\savedaddvspace\addvspace
\renewcommand{\addvspace}[1]{\savedaddvspace{.58em}}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}
A polynomial-time verifier may need the same certificate bit at
distant stages of a computation. How much does deterministic simulation
cost when this access is restricted? We separate two issues. In a
layered program we can hold the width fixed and vary the order of
private queries. In a unary automaton we can require fresh choices,
repeat a single transition rule and vary the number of successful
certificates. The first model concerns uniform verification on binary
inputs. The second measures memory over all input lengths.

The width-two case illustrates how strongly the representation of
a verifier can constrain its witnesses. For example, suppose there is
at most one successful certificate per input. Can a different private
string be needed at each public input? With separate bit queries, two
strings already cover all inputs that have a witness. If one can
compare a public bit with a private bit in a single query, there can
be exponentially many necessary strings. Yet we can count how many
inputs have a witness in either setting. The underlying statement
about counting quantifiers is Theorem~\ref{thm:classification}.

Consider a unary verifier that may make choices at every letter but has
at most one successful sequence of choices on each word. How much
information must a deterministic simulator keep about the unsuccessful
alternatives? Even on a one-letter alphabet the number of possible
states grows faster than any polynomial in the number of verifier states.
The arithmetic difficulty is that two cycles may share a prime factor
to prevent simultaneous acceptance. The same prime can also increase
the period of the language. Accounting for just one of these uses
misses the first correction to the logarithm of the state count.

\paragraph{Model.}
Use a one-way nondeterministic finite automaton with one initial state,
a set of final states, no empty transitions and alphabet $\{a\}$.
Transitions may be missing. A path reads exactly one letter per step.
The automaton is $k$-ambiguous if every word has at most $k$ accepting
paths. Let $D(n,k)$ be the maximum, over such automata on at most $n$
states, of the number of states of the minimal complete deterministic
automaton for the same language. All logarithms are natural,
$\N=\{1,2,\ldots\}$, and $p$ in a prime sum ranges over primes.

\paragraph{Context.}
Chrobak~\cite{Chrobak} studied unary determinization. Okhotin~\cite{Okhotin}
gave an exact analysis of the unambiguous case and introduced the maximum
least common multiple with disjoint arithmetic progressions. For this
Landau--Okhotin function, Petrov~\cite{Petrov} proved the sharp first
term $(n\log^2 n/4)^{1/3}$ on the logarithmic scale. We build on the
density argument in that work. The unconstrained arithmetic problem
is Landau's maximal permutation order~\cite{Landau}. Del\'eglise and
Nicolas~\cite{DN} studied its prime-power correction and its relation
to zeros of the zeta function. Recent work of Czerwi\'nski et
al.~\cite{Czerwinski} treats operations and decision problems on unary
automata. We focus on deterministic description size. Our claims concern
the estimates proved here. We do not assert priority for the elementary
reductions or claim that the literature search is exhaustive.

\subsection{Principal results}
For binary verification we study two different constraints on
simulation. If the original order of public queries is mandatory,
we precompute the effect of future private queries without knowing
the input (Theorem~\ref{thm:reset}). If we may change that order,
the number of \emph{different} successful certificates and the
structure of their fibers become useful. At width two a set of at
most $\lfloor\log_2 k\rfloor+2$ public inputs exposes all the useful
certificates. Both this bound and $2k$ are sharp
(Theorem~\ref{thm:support}). Linear matroid intersection controls the
loss when queries mix public and private bits (Theorem~\ref{thm:rank}).
Theorems~\ref{thm:threshold} and~\ref{thm:eliminate} give a different
polynomial simulation independent of that loss. They use the fact that
at most one subproblem survives each step of the elimination. The
equivalent formulation of $\Pclass$ versus $\NP$ in
Proposition~\ref{prop:NP} makes precise which restriction remains.

The classification in Theorem~\ref{thm:classification} uses
\emph{adjacent changes} of a function of the count. For a predicate on
$\{0,\ldots,2^m\}$ one stores just its first value and equations for
the set of changes. The crucial operation removes one half of a
private fiber. Translation of the surviving interval need not be
linear in ordinary integer coordinates. The only translations needed
here have affine descriptions on the binary digits of the indices.
Conversely a missing fourth point of a plane of changes supplies an
explicit obstruction. No assumptions about complexity classes enter
either argument.

The size of an individual parity test matters. Under unambiguity,
if each query contains at most $s\ge2$ bits, eliminating $m$ private
bits requires at most $s+(s-2)m$ per query. This is optimal when the
public dimension is sufficiently large. For a general counting
predicate, Theorem~\ref{thm:arity} gives the exact worst case even
when only an initial segment of the count table is specified.
Theorem~\ref{thm:parameter} allows a public-dependent predicate.
Theorem~\ref{thm:joint} treats partial parameter tables by testing
at most three parameter values at once. This amounts to completing
one missing count on an affine plane. Theorem~\ref{thm:caps} gives
an exact boundary for when this completion always respects the cap.
We give a second proof of that boundary in Lean, including the
realization of the optimal count by a two-state machine.

For unary automata two scales govern the answer. Put
\[
 X=\sqrt{n\log n},\qquad M_n=X/\log X,\qquad
 \kappa_n=n^{1/5}(\log n)^{-4/5}.
\]
The function $\theta(y)=\sum_{p\le y}\log p$ is Chebyshev's first
function. The following statements summarize the results proved below.

\begin{theorem}[Summary]\label{thm:summary}
Let $n\to\infty$ and allow $k=k(n)\ge1$.
\begin{enumerate}
\item For $k=o(M_n)$ one has
$\log D(n,k)\sim(nk\log^2(nk)/4)^{1/3}$. For $k/M_n\to r>0$
the leading term is $C(r)X$, where $C$ is explicit, strictly concave
up to $1$ and equal to $1$ thereafter.
\item For $k=O(\kappa_n)$ let $y$ be as in the abstract. Then
\[
 \log D(n,k)=\theta(y)+
 \left[\frac14+\mathcal J\left((5/3)^{2/3}(k/\kappa_n)^{-5/6}\right)
     +o(1)\right]\sqrt y .
\]
The continuous function $\mathcal J$ satisfies
$\mathcal J(b)=C_*\sqrt b-K_*b+
\zeta(2)^{3/4}(\zeta(2)-1)b^{3/2}+O(b^2)$ at zero and
$1-\mathcal J(b)\sim 1/(4608b^2)$ at infinity. For $k/\kappa_n\to\infty$ a prime-power relaxation determines
the log state count to an error $o(\sqrt{\log D(n,k)})$.
\item Fix $k$ and define $U$ by
$\int_2^U \sqrt t\,\dd t/\log t=\sqrt{nk}$.
The statement $\log D(n,k)\le U+0.78\sqrt U$ for all sufficiently
large $n$ is equivalent to the classical Riemann hypothesis.
Using the released proof of the classical hypothesis, the infimum of admissible
coefficients in place of $0.78$ belongs to $(0.77304021,0.773082)$.
\end{enumerate}
\end{theorem}
\begin{proof}[Location of the proofs]
Part 1 is Theorem~\ref{thm:leading}. Part 2 combines
Theorems~\ref{thm:comp}, \ref{thm:forth}, \ref{thm:crit},
\ref{thm:limit} and~\ref{thm:third} with Lemma~\ref{lem:psum}, by passing to convergent
subsequences of $k/\kappa_n$. Part 3 is proved in Theorems~\ref{thm:RH} and~\ref{thm:optimal}.
\end{proof}

The centering at $\theta(y)$ in part 2 matters. The first term in
part 1 has a much larger error than $\sqrt y$. The coefficient $1/4$
comes from the choice between a prime and its square. For small
ambiguity there is room for one more power of nearly every prime up
to $\sqrt y$, which contributes the additional unit.

\paragraph{Outline.}
Section~\ref{sec:boundary} places the model relative to polynomial-time
verification. Sections~\ref{sec:support}--\ref{sec:arity}
give the global support and counting theorems. Sections~\ref{sec:defs}--\ref{sec:squares} reduce the
problem to arithmetic progressions and give the first transition. The
main proof for fixed $k$ occupies Sections~\ref{sec:sharing}
and~\ref{sec:sparse}. Sections~\ref{sec:critical} and~\ref{sec:limit}
analyze the intermediate coefficient. Section~\ref{sec:rh} turns the
prime sum into a smooth upper bound and proves an unconditional
oscillation theorem. Section~\ref{sec:return} tests the argument on a
machine that makes one additional pass. For this machine,
Theorems~\ref{thm:critreturn} and~\ref{thm:coprime} determine
the correction at fixed return budget and the least budget, $2310$,
where the use of certain common factors is beneficial.
Section~\ref{sec:repetitions} shows that every fixed bound on
the length of a covering list loses value at sufficiently small $b$.
Section~\ref{sec:length} determines the necessary and sufficient
order of that length for a prescribed second-order error.
Section~\ref{sec:three-prices} computes the exact third term
for the first length at which mixed lists can improve the bound.
Section~\ref{sec:sharp-price} gives the exact coefficient for all
fixed lengths by duality and constructs integer covers from an
optimal allocation. Theorem~\ref{p19:grid} bounds the error of a
finite rational linear program. Section~\ref{sec:turns} proves
a quantitative uniqueness criterion and identifies the first
increase and first gap in the optimal prices.
The appendices give quantitative estimates,
finite checks and the scope of the accompanying Lean formalization.

% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{What the simulation measures}\label{sec:boundary}

For a unary automaton a path is a certificate. Fix an ordering of the
outgoing edges at each state. A block of fresh bits selects one outgoing
edge by its index, rejecting out-of-range indices. Use a common fixed
block length large enough for the maximum outdegree and a unique code
for every edge. The resulting verifier has exactly as many successful
certificates as accepting paths at each length. The verifier never
revisits a certificate bit. Its finite control repeats the same rule
at every letter.

It matters that the cost in this paper is charged for retaining a state
between successive letters. Given an explicit $n$-state automaton and a
word of length $N$, one can propagate the set of reachable states in
$O((N+1)n^2)$ time. The question about $D(n,k)$ asks how few possible
internal states suffice for a single deterministic machine that must work
at \emph{all} lengths. Even when the answer is very large, the run-time
bound just given remains polynomial. We next isolate the role of private
access in a model that permits general binary public inputs.

\subsection{Repeated queries and the last reset}\label{sec:reset}

Here is a quantitative upper bound that permits unrestricted reuse of
private bits. Throughout this section an \emph{oblivious} layered program
has a fixed query at each layer, common to every state at that layer.
It has no early exits. Queries may repeat, and there may be layers
applying a fixed transformation without a query. We regard these as
public layers. A reset is a transformation with a one-point image.
The two possible transformations at a query are classified separately.
Write $d\ge2$ for the width, $L$ for the length and $m$ for the number
of private bits, including unused ones. Identify all state sets with
$[d]=\{1,\ldots,d\}$.

Suppose every private nonreset transformation commutes with every
other private nonreset transformation and with each public nonreset
transformation. Public transformations need not commute with one
another. The condition holds automatically at width two, since the
only nonresets there are the identity and the transposition.
The fixed schedule is essential to the statement. For background on
width two see Borodin et al.~\cite{BDFP} and the layer decomposition
of Bogdanov et al.~\cite[Section 2.2]{BDVY}. More general branching
programs can query different bits at different nodes of a single
level~\cite{Makita}.

\begin{theorem}[Projection with the public schedule preserved]\label{thm:reset}
Under the commutation condition above, for every public input the
vector of counts of private strings ending in the $d$ states can be
computed in polynomial time in $d,L,m$. For any positive integer $c$,
a deterministic program following the original public schedule can
output the number of accepting private strings truncated at $c$ in
width at most
\begin{equation}\label{eq:capwidth}
 (c+1)^d-c^d .
\end{equation}
In particular decision takes at most $2^d-1$ states per layer. The
construction is polynomial in $d,L,m$ and the displayed width. The
bound is sharp for $d=2$ at every $c$ and for $c=1$ at every $d$,
when the simulation must preserve the public queries in order, without
additional queries.
\end{theorem}

\begin{proof}
Adjoin an initial reset at time zero to the prescribed start state.
A state count made at an intermediate time will already take account
of private queries still to come. To define it, for each layer $i$ let
$E_i$ be the set of full private strings on which \emph{every private
layer after $i$} is a nonreset. Let $B_i(y)$ be the composite of those
later private transformations on $y\in E_i$, in chronological order.
For a state $s$, define the vector
\[
 A_i(s)=\sum_{y\in E_i}\mathbf e_{B_i(y)s},
\]
using the coordinate vectors $\mathbf e_j$. For a private layer $i$
also define
\[
 R_i=\sum_{y\in E_i\setminus E_{i-1}}
       \mathbf e_{B_i(y)r_i(y)},
\]
where $r_i(y)$ is the state to which layer $i$ resets. Both kinds of
vector are independent of the public input.

These vectors can be precomputed without listing the private strings.
For $A_i(s)$ each private variable has a set of allowed bits, given by
intersecting its nonreset requirements after $i$. For each allowed
bit compose the corresponding transformations of that variable.
Start with unit mass at $s$. For each variable replace the mass vector
by the sum of its images under the allowed composites, counting equal
images with multiplicity. The private nonresets commute, so the order
chosen for the variables has no effect. An unused variable doubles the
mass. For $R_i$, fix each possible resetting bit at $i$ in turn and
use its reset state as the start. This also enforces every later
constraint on that same bit. Each computation uses polynomially many
operations on integers of at most $m+1$ bits.

Let $s_i(x,y)$ be the true state after layer $i$. Maintain
\begin{equation}\label{eq:invariant}
 v_i=\sum_{y\in E_i}\mathbf e_{B_i(y)s_i(x,y)} .
\end{equation}
Initially $v_0=A_0(s_0)$. A public reset to $s$ sets $v_i=A_i(s)$.
A public nonreset $f$ sends $v_{i-1}$ to its image under $f$, adding
masses at collisions. This uses commutation with $B_i(y)$. A private
layer simply adds $R_i$. Indeed, on $E_{i-1}$ the private transformation
at $i$ was already included in $B_{i-1}(y)$, and the other strings
in $E_i$ reset at $i$. At the end $B_L$ is the identity and $E_L$
contains every string. This proves the exact assertion.

For the truncated assertion all updates use only replacement,
addition and routing of nonnegative counts. Capping each coordinate at
$c$ after every operation therefore preserves the capped answer.
The uncapped total $T_i=|E_i|$ is fixed at each layer. Among the
$(c+1)^d$ vectors with entries in $\{0,\ldots,c\}$, count first the
ones having a saturated coordinate. There are $(c+1)^d-c^d$ such
vectors. Any attainable vector with no saturated coordinate has sum
$T_i$. Changing its first coordinate to $c$ gives a saturated vector
of sum greater than $T_i$, hence an unattainable one. This injection
proves \eqref{eq:capwidth}. Enumerating vectors and retaining those
consistent with $T_i$ gives the stated uniform construction, since
$(c+1)^d\le(c+1)((c+1)^d-c^d)$ and $c$ is bounded by the latter
difference for $d\ge2$.

For sharpness use a cyclic set of $d$ states with accepting state zero.
There are $m$ fresh private queries, each choosing between the identity
and a reset to zero. Insert independent public rotations after the
initial state zero and after each private query. A rotation is
implemented by a block of new public bits choosing binary increments
modulo $d$. The private strings are partitioned by their last reset,
including the initial reset, into groups of sizes
\[
 1,1,2,4,\ldots,2^{m-1}.
\]
Each group ends at its own suffix sum of rotations. All $m+1$
destinations may be prescribed independently by taking successive
differences. Append one more public rotation as a suffix test.
It can send any designated coordinate to the accepting state. Thus
different capped vectors at the cut before this test require distinct
states, as the public variables in the suffix are fresh.

For decision take $m+1\ge d$. Every nonempty support is attainable.
For $d=2$, take $2^m\ge2c$. The subset sums of the displayed sizes are
all integers from zero to $2^m$. Capping the pairs $(j,2^m-j)$ gives
$c$ distinct pairs at either end and one common middle pair. This
requires $2c+1$ states.
\end{proof}

\begin{example}[Where the invariant fails]\label{ex:noncomm}
On three states, let a public map exchange 1 and 2, and a private
map exchange 2 and 3. Starting at 1, applying the public map first
gives 3 after the private map. Moving the private map to the beginning
gives 2. Both maps are permutations. In particular, the public image
rule in \eqref{eq:invariant} can fail even when the two individual maps
have full rank. Failure of this invariant alone has no complexity
consequence.
\end{example}

\subsection{Two visits to the certificate}

\begin{proposition}[Certificate access]\label{prop:NP}
Consider deterministic layered branching programs of polynomial length
and width at most three. Each layer reads one designated public input
bit or one designated certificate bit and updates the state. Constant
updates are allowed. A polynomial-time generator given $1^n$ specifies
the entire program, including its query schedule, for public input
length $n$. Project away the certificate by existential quantification.
\begin{enumerate}
\item If each certificate bit is queried at most once, every projected
language is in $\Pclass$.
\item If the certificate bits are read once in order and then once
in a prescribed permutation, the projected languages are precisely
$\NP$. Public input queries may be interspersed. The representation
can preserve the number of accepting certificates of the original
verifier.
\end{enumerate}
\end{proposition}
\begin{proof}
In the first case, propagate a set of possible states. At a private
query both outgoing updates are possible independently of every earlier
choice. Induction over the layers proves exactness. In the second case
membership in $\NP$ follows by guessing the certificate once and
evaluating the program with the same bits at both occurrences.

Conversely, take a polynomial-time verifier with fixed polynomial
certificate length. Use the standard uniform circuit simulation of
deterministic computation and the local gate constraints of the
Cook--Levin construction~\cite{Cook,AB}. In detail, unroll the verifier
for its polynomial time bound, with a separate bit for each circuit
gate value. For each gate of fan-in at most two, exclude each forbidden
local input-output tuple by a clause false exactly on that tuple.
Require the circuit output to be one. For a fixed public input and
certificate the acyclic circuit uniquely determines all gate bits.
If a certificate bit would be unused, include a tautology containing
it. Thus each accepting certificate has exactly one extension.

Give every occurrence of a nonpublic variable in these clauses its own
private bit. In the first pass visit occurrences in clause order. The
three states mean that the current clause is still unsatisfied, that it
has been satisfied, or that a previous clause failed. A constant update
at the end of the clause resets a successful test and permanently rejects
a failed one. In the second pass visit the occurrence bits grouped by
their original variable. Two live states remember the first bit of
each group, and the third is the absorbing failure state. Use the first
query in a group to overwrite the remembered bit and reject subsequent
disagreements. This is a permutation of the first private schedule.
All occurrences are now consistent, and each satisfying assignment
corresponds to exactly one accepted occurrence string. All layers and
their order can be generated in polynomial time from the public length.
\end{proof}

Consequently, polynomial-time decision for every projected family in
part 2 is equivalent to $\Pclass=\NP$. Together with Theorem~\ref{thm:reset}, this locates the change in the
representation of verification between widths two and three. It does
not imply a strict separation of the resulting language classes.
The distinction also holds under uniqueness of the accepting certificate
if one replaces $\NP$ by the class $\mathsf{UP}$ of unambiguous polynomial
time. In particular a small bound on successes alone does not supply
the independence used in part 1. The arithmetic arguments below rely
on the stronger fact that a successful unary run can be reduced to a
simple path and repetitions of one cycle.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{How many certificates can ever succeed?}\label{sec:support}
A bound on successes per input does not usually limit the total number
of successful certificates over all inputs of a fixed length. This
distinction matters in unambiguous verification. At width two the
transition structure that permitted the count simulation gives a
global bound.

Write $\mathbb F_2$ for the two-element field. Let the public input
$x$ range over $\mathbb F_2^n$ and the private string $y$ over
$\mathbb F_2^m$. We first allow \emph{separate} queries, each a
function of $x$ alone or an affine bit of $y$ alone. The public functions
may be arbitrary in the next theorem. The two possible actions at each
step are arbitrary functions on a two-element state set. For a program
$P$ write
\[
 A_x=\{y:P(x,y)=1\},\qquad
 \mathcal U=\bigcup_x A_x,\qquad
 \tau(P)=\min\{|B|:\textstyle\bigcup_{x\in B} A_x=\mathcal U\}.
\]
The set $\mathcal U$ consists of the useful private strings. We include
the values of unused bits and allow the empty union. We write $\log_2$
for the base-two logarithm.

\begin{theorem}[Global support and a small set of public inputs]
\label{thm:support}
Suppose $\max_x|A_x|\le k$, $k\ge1$, in the separate query model.
Then
\begin{equation}\label{eq:support}
 |\mathcal U|\le 2k,\qquad
 \tau(P)\le\lfloor\log_2 k\rfloor+2 .
\end{equation}
Each bound is best possible for every $k$, even for individual bit
queries. The two optima need not use the same program.
\end{theorem}

\begin{proof}
The proof works on an arbitrary nonempty subset of the public domain
and any affine subspace of the private domain. Every nonreset action
toggles the state or leaves it unchanged. On a set where only nonresets
are possible, the contribution of a private query to the final parity
is an affine bit of $y$. A public query contributes a function of $x$.
One may assume the accepting state is one, appending a fixed update
if necessary.

Adjoin the initial reset as layer zero. For $i\ge0$ the set of pairs
for which no reset occurs after $i$ is a rectangle $X_i\times Y_i$.
Indeed the requirements are separate, and the conditions on $y$ are
affine equations, so $Y_i$ is empty or affine. The two factors are
nested in increasing order of $i$, taking them to be the separate sets
of admissible public and private answers even when one is empty.
Assume there is a success, and let $j$ be the largest last-reset index
of any successful pair. All useful certificates lie in $Y_j$. Among
pairs in $X_j\times Y_j$ resetting at $j$, the output has the form
\begin{equation}\label{eq:sep-output}
                  u(x)+v(y)\quad\text{in }\mathbb F_2
\end{equation}
with $v$ affine. This includes the reset value, since it is either
constant or a function of a single answer.

First we prove the auxiliary bound $\tau(P)\le d+1$ for a private
domain of dimension $d$, by induction on $d$. For $d=0$ one input
suffices. If $j=0$ or the reset at $j$ is public, take an input
witnessing this last reset and success. It exposes all of $Y_j$ or
one affine half of it by \eqref{eq:sep-output}. In the latter case
the remaining certificates lie in an affine subspace of dimension
at most $d-1$. Apply induction there. The same proof works if the
reset at $j$ is private and forced on all of $Y_j$.

Otherwise the private reset splits $Y_j$ into two affine halves $G$
and $B=Y_{j-1}$. On $G$ it resets, on $B$ it does not. Every success
in $B$ uses an input in $X_j$, since a later reset on a successful
pair was excluded by the choice of $j$. On $X_j\times G$ the sets of
successes are all or nothing if $v$ is constant on $G$, and otherwise
are two possible complementary halves. If there is a success in $B$,
expose all useful certificates in $B$ by induction, using inputs
in $X_j$. One of these inputs already exposes a half of $G$ in
the nonconstant case. At most one more input suffices in either case.
If there is no success in $B$, at most two inputs suffice. This proves
the auxiliary bound.

We now prove both bounds in \eqref{eq:support} by induction on the
positive integer $k$, treating zero successes separately. If
$|Y_j|\le2k$, apply the auxiliary bound after restricting to $Y_j$.
Otherwise the reset must split the private domain as above. In the
other cases a witnessing input would expose at least $|Y_j|/2>k$.
Write $g=|G|=|B|>k$. A constant $v$ on $G$ is impossible since some
input exposes a member of $G$. Thus every $x\in X_j$ exposes exactly
$g/2$ members of $G$. On $X_j\times B$ the ambiguity is at most
$k'=k-g/2<k/2$. By induction the total number of useful certificates
is at most $g+2k'=2k$. If the restricted problem has a success, its
exposing inputs together with at most one additional input suffice, as
above. Since $\lfloor\log_2 k'\rfloor\le\lfloor\log_2 k\rfloor-1$
when $k'\ge1$, this gives the asserted bound on $\tau$. If there are
no such successes, the bound follows from two inputs alone.

\paragraph{Sharpness of the support bound.}
Choose $s$ with $2^s>k$ and write
$k=\sum_{i=1}^s e_i2^{i-1}$, $e_i\in\{0,1\}$. Use private bits
$u,y_1,\ldots,y_s$ and a public bit $x$. Reset to zero on $y_i=1$
in increasing order of $i$. If the last such index is $i$, the
desired output is $e_i(x+u)$. If no reset occurs it is zero.
To realize these outputs, put $f_i=e_i(x+u)$, $f_0=f_{s+1}=0$,
and toggle by $f_i+f_{i+1}$ after test $i$, including $i=0$ for the
initial state zero. Each block uses individual bit queries. The suffix
sums telescope. There are $2^i$ private strings with last index $i\ge1$,
half successful at each $x$ when $e_i=1$, all then useful. This gives
$k$ successes at each input and $2k$ in the union.

\paragraph{Sharpness of the exposure bound.}
Let $d=\lfloor\log_2 k\rfloor+1$ and take $d$ private bits. Arrange
that the possible accepting sets are the $d$ tests $y_i=1$ and the
test $\sum_i y_i=0$ in $\mathbb F_2$. Use $d$ public bits as reset
flags and the same telescoping construction, now assigning the desired
affine private expressions to the last public reset and to the default.
All tests have $2^{d-1}\le k$ successes. Each unit vector is exposed
only by its coordinate test, and zero only by the even parity test.
All $d+1$ inputs representing the different tests are necessary.
\end{proof}

\begin{corollary}[Listing the useful strings]\label{cor:list}
For single-bit queries the set $\mathcal U$ can be listed in time
polynomial in the program size, the two input lengths and $1+|\mathcal U|$,
without knowing the ambiguity bound.
\end{corollary}
\begin{proof}
Test whether a private prefix extends to a success by fixing that prefix
and treating all remaining bits, including the original public input, as
private. Theorem~\ref{thm:reset} applies. Explore the binary tree of
prefixes, descending only on positive answers. Every positive prefix
extends to a listed string, so at most $1+2m|\mathcal U|$ tests are needed.
\end{proof}

\subsection{What changes under mixed affine queries?}\label{sec:matroids}
Allow a query
\[
              u_i\cdot x+v_i\cdot y+b_i
              \quad\text{over }\mathbb F_2 .
\]
The program is still oblivious. With $n=m$, testing $x_i+y_i=0$
for every $i$ and retaining a failure bit gives $k=1$ and
$|\mathcal U|=\tau(P)=2^m$. A parameter from linear matroid intersection
measures how many independent mixed tests can be made.

\begin{theorem}[Joint independence]\label{thm:rank}
Let $r$ be the maximum size of a set of indices on which the $u_i$
are linearly independent and the $v_i$ are also linearly independent.
Then
\[
 |\mathcal U|\le2^{r+1}k,\qquad
 \tau(P)\le2^r(\lfloor\log_2 k\rfloor+2).
\]
Both estimates are separately sharp for every $r\ge0$ and $k\ge1$.
\end{theorem}
\begin{proof}
For the index set $E$ use the linear case of Edmonds' matroid
intersection theorem~\cite{Edmonds},
\begin{equation}\label{eq:edmonds}
 r=\min_{J\subseteq E}
   \big(\operatorname{rank}(u_J)+\operatorname{rank}(v_{E\setminus J})\big).
\end{equation}
Here is a proof. Every common independent set gives the inequality
$\le$ by splitting at $J$. Fix a largest such set $I$. Outside $I$
call an element a source if its $u$ is outside the span of $u_I$,
and a sink if its $v$ is outside the span of $v_I$. For $i\in I$,
$e\notin I$, put an edge $i\to e$ when $I-i+e$ is $u$-independent,
and $e\to i$ when it is $v$-independent.

A shortest source-to-sink path $e_0,i_1,e_1,\ldots,i_t,e_t$
would allow replacing all $i_j$ by all $e_j$, increasing the size by
one. For $u$, the first new vector lies outside the old span, and
each subsequent $u_{e_j}$ lies inside it. Its coefficient on $u_{i_j}$
is nonzero, while coefficients on $u_{i_l}$ for $l<j$ are zero,
since each would give a shortcut. This triangular matrix proves
independence. Reading the path backwards proves the same for $v$.
The argument includes $t=0$. Hence no such path exists.
Let $R$ be the elements reachable from sources. Every outside element
not in $R$ is spanned in $u$ by $I\setminus R$, and every outside
element in $R$ is spanned in $v$ by $I\cap R$, by the edge definitions.
Thus $J=E\setminus R$ gives equality in \eqref{eq:edmonds}.

For such a $J$, fix the values of the linear forms from a basis of
$u_J$ on the public side and of a basis of $v_{E\setminus J}$ on the
private side. This partitions the input product into $2^r$ rectangles.
On each rectangle all queries are separate, with the same upper bound
$k$ on ambiguity. Apply Theorem~\ref{thm:support} on each and take
unions of the certificates and of the exposing inputs, respectively.
For equality append $r$ disjoint fresh tests $x_i'=y_i'$ to either
extremal example, setting the state to rejection on any failure.
This makes $2^r$ disjoint copies of the useful strings and forces
separate exposing inputs for each copy. Only the appended tests have
both vectors nonzero.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Exact threshold counts with mixed queries}\label{sec:threshold}

For width two, even arbitrary mixing of the public and private
variables in a single affine query leaves a second route to a polynomial
upper bound. The global support from Theorem~\ref{thm:support} can now
be exponential at ambiguity one. Instead we use a nested sequence
of affine subspaces. Write $N(x)=|A_x|$.

\begin{theorem}[Two levels of counting]\label{thm:threshold}
Given a width-two program with affine queries on $(x,y)$ and an integer
$t\ge0$ in binary, one can compute
\[
             \#\{x\in\mathbb F_2^n:N(x)\ge t\}
\]
in deterministic polynomial time in the explicit program size, $n,m$
and the bit length of $t$. In particular the maximum ambiguity is
computable in polynomial time. For each $t$, the threshold predicate on
$x$ has a polynomial-length deterministic width-three program with
ordinary single-bit public queries. Its schedule may differ from the
original schedule.
\end{theorem}

\begin{proof}
Adjoin an initial reset at zero. For $0\le i\le L$ let $E_i$ be
the pairs for which all layers strictly after $i$ are nonresets,
and put $E_{-1}=\varnothing$. Each nonreset requirement is empty,
universal, or one affine equation. Thus
\[
 E_{-1}\subseteq E_0\subseteq\cdots\subseteq E_L
       =\mathbb F_2^{n+m}
\]
is a nested sequence of affine sets. Whenever both consecutive sets
are nonempty, their dimensions differ by at most one. On
$E_i\setminus E_{i-1}$ the output is an affine bit $\lambda_i(x,y)$.
Indeed layer $i$ supplies the reset value and the subsequent layers add
affine toggle bits. A partially specified bit on the permitted answers
of a query can always be extended to an affine function of that answer.

\paragraph{Projecting the nested sets.}
Let $X_i$ be the projection of $E_i$ to the public coordinates. Each
nonempty $E_i$ has fibers of the same dimension $d_i$ over $X_i$.
A particular solution affine in $x$ and a basis for the common kernel
are obtained by row reduction. Both the dimensions of nonempty $X_i$
and the $d_i$ are nondecreasing, and their sum is $\dim E_i$.
Hence each strict nonempty inclusion $X_{i-1}\subsetneq X_i$ has
codimension one, provided $X_{i-1}\ne\varnothing$.

Partition public inputs by the first index $j$ for which $x\in X_j$.
The nonempty regions $R_j=X_j\setminus X_{j-1}$ are affine and number
at most $n+1$. In decreasing order of $j$ they are selected by testing
one affine bit at a time. Indeed after rejecting the larger regions
one knows $x\in X_j$ and tests membership in its affine hyperplane
$X_{j-1}$, stopping unconditionally on the last region.

\paragraph{Weights within a region.}
Fix a nonempty $R_j$. In the fiber over $x$ the first block, with
last reset $j$, has size $2^{d_j}$. For $i>j$, equal consecutive
dimensions $d_{i-1}=d_i$ give identical fibers, so no block. At each
increase the old fiber is an affine hyperplane of the new one. Its
complement is the parallel affine hyperplane, of size $2^{d_{i-1}}$.
The new block thus has exactly as many elements as all preceding
blocks together. All these blocks have descriptions by affine equations
with right sides affine in $x$. For a new block one simply imposes the
opposite of the nonreset equation at layer $i$.

On each block the affine output either varies in a kernel direction,
giving exactly half the block as successes for every $x\in R_j$, or is
constant on each fiber, with its value an affine bit of $x$. Absorb
constant counts into $C_j$ and list the remaining blocks in reverse
chronological order. We have proved the representation
\begin{equation}\label{eq:lex}
 N(x)=C_j+\sum_{\ell=1}^{s_j}w_\ell\, b_\ell(x),\qquad
 w_\ell\ge\sum_{i>\ell}w_i,
 \quad x\in R_j ,
\end{equation}
with affine bits $b_\ell$, viewed as integers in this sum. Deleting
blocks only weakens the right side of the weight inequality. There are
at most $m+1$ nonempty blocks per region.

\paragraph{Thresholds and counting.}
On \emph{all} bit strings the weighted sum is nondecreasing in
lexicographic order, by the first differing position. Equality is
allowed. If the threshold is attainable even on the unrestricted cube,
find its first qualifying string by binary search using
$O(s_j+1)$ evaluations. The predicate is now a lexicographic
comparison with that string. Partition the qualifying public inputs
by the first strict difference, with a separate equality case. Each
piece is given by affine equations on $x$ together with $x\in R_j$.
Inconsistent systems contribute zero, and a consistent system of
rank $r$ contributes $2^{n-r}$. All pieces are disjoint. All counts
and weights have polynomial bit length. Binary search in $[0,2^m]$
gives the maximum ambiguity.

\paragraph{Eliminating the affine queries.}
Each region has a list of affine tests returning a constant at the
first difference, with a default at equality. The regions themselves
are selected by a list of affine tests. Process the latter list from
lowest to highest priority. For each region conditionally overwrite
the current answer by the default and then process its inner tests in
reverse priority, overwriting on the conjunction of the outer and inner
conditions. Each overwrite is controlled by two affine bits $g,h$,
allowing a constant test.

Here is a three-state implementation using the group commutator idea
of bounded-width programs~\cite{Barrington}. Label the states $0,1,*$.
Take two distinct transpositions $A,B$. The sequence
$A^g,B^h,A^g,B^h$ is the identity unless both bits are one, in which
case it is a three-cycle. Reversing the sequence gives its inverse.
Choose the orientation that maps $\{0,1\}$ onto $\{a,*\}$ for the
desired answer $a$. Then map $*$ to $a$, leaving $0,1$ fixed.
Each controlled transposition requires at most $n$ bit queries and
one fixed update by adding the terms of the affine form modulo two.
Thus the resulting length is $O((n+1)^2(m+1))$. In the constant
threshold cases the same bound holds trivially.
\end{proof}

\begin{example}[A tie in the lexicographic comparison]\label{ex:tie}
Suppose two successive private bits reset to zero when they equal one
and otherwise leave the state unchanged. Use public toggles between
the resets to prescribe the three affine outputs
$b_1,b_2,b_3$ for the last reset at the second bit, the first bit,
and the initial state, respectively. This uses the telescoping
construction in Theorem~\ref{thm:support}. Then
$N=2b_1+b_2+b_3$. Threshold two starts at the string $011$, while
$100$ gives the same count. Treating the three bits as an ordinary
binary representation of $N$ would give a wrong cut.
\end{example}

\begin{corollary}[Changing the public schedule]\label{cor:cap-reorder}
For any positive integer $c$, $\min(c,N(x))$ can be output in width
$c+2$ and length $O(c(n+1)^2(m+1))$ with ordinary public queries.
For individual bit queries and ambiguity at most one, the projection
can be computed deterministically in width two.
\end{corollary}
\begin{proof}
Use states $0,\ldots,c$ and one temporary state. At stage $j=1,\ldots,c$
run the preceding threshold program for $N\ge j$ on
$\{j-1,j,*\}$, leaving all lower answers fixed. Its input state is
$j-1$ whenever the earlier tests succeeded. On failure it ends there,
so subsequent stages leave it unchanged.

For the second assertion, reduce \eqref{eq:lex} modulo two. On each
region this gives the exact answer as a single affine bit, since
$N\in\{0,1\}$. With single-bit queries the outer region tests are
public literals. Indeed each nonreset equation is either public or
private, and a proper change between two nonempty public projections
must come from a public equation. Use these literals as reset flags
and the telescoping construction of Theorem~\ref{thm:support} to
produce the corresponding affine public outputs. They use only
ordinary public toggles.
\end{proof}

\begin{remark}[A genuine difference at ambiguity two]
The width-two conclusion for unambiguous projection can fail at
ambiguity two even if public bits may be queried repeatedly in any order.
Use one private selector to choose one of $x_1+x_2$ and $x_3+x_4$
over $\mathbb F_2$, by a single conditional reset with surrounding
public toggles. The projection is their Boolean disjunction.
A deterministic width-two single-bit program either has no possible
reset after initialization, and hence is affine, or has a last layer
where a reset is possible. Fixing its queried bit to a resetting value
then leaves an affine function on that restriction. An unconditional
last reset leaves an affine function on the whole cube. In the
disjunction, fixing any one bit leaves a product of variables from
the two pairs in its multilinear polynomial over $\mathbb F_2$.
Thus no such restriction is affine. Width three suffices by
Theorem~\ref{thm:threshold}.
\end{remark}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{Eliminating a sequence of counting quantifiers}\label{sec:flags}

The preceding count is not needed if we want only the Boolean function
of the remaining variables. In that case a stronger closure property
allows one to continue eliminating blocks. Write $\mathcal F_p$ for
the functions of $p$ bits computed in width two with affine queries.
We allow an affine subspace as the domain, using affine coordinates
on it.

\begin{lemma}[Normal form]\label{lem:flag}
A function belongs to $\mathcal F_p$ precisely when it has the following
description. Test affine bits in order. At the first true test return
the corresponding affine output bit. If all tests fail, return a
default affine bit. At most $p$ tests are needed. This description,
called an affine decision list here, is closed under affine substitution
and adding an affine bit to the output. A list with $s$ tests takes
at most $2s+1$ width-two layers with affine queries.
\end{lemma}
\begin{proof}
In a program, inspect layers in reverse order and test for a reset.
This is an affine condition on the queried bit. On the corresponding
exit the reset value plus the subsequent toggles is affine. Restrict
to the remaining affine space after each test, omitting impossible
exits and ending at a forced one. Every surviving nontrivial test
lowers the dimension by one. This normalization takes polynomial time
by row reduction. Conversely, use the tests as reset flags in reverse
priority, interleaved with the $s+1$ affine toggles given by the
telescoping construction of Theorem~\ref{thm:support}. Substitution
and addition act directly on the list.
\end{proof}

\begin{theorem}[Counting quantifiers in width two]\label{thm:eliminate}
Let $f(x,y)\in\mathcal F_{n+m}$ and $N_f(x)=\sum_y f(x,y)$, with
the sum taken in the integers. Each of
\[
        [N_f\ge t],\qquad [N_f=t],\qquad [N_f\equiv1\pmod 2]
\]
belongs to $\mathcal F_n$. The corresponding lists can be constructed
in deterministic polynomial time, including when $t$ is in binary.
An arbitrary sequence of these operations and their complements on
disjoint blocks, in any given order, still has a polynomial-time
construction. In particular there is no bound on the number of
alternations. At the end, with $n$ free bits, ordinary individual-bit
queries suffice in width three and length $O((n+1)^2)$.
\end{theorem}

\begin{proof}
Work in affine coordinates on the current joint domain, with the
projection onto public inputs respected. Thus the free coordinates
are $(x,z)$ with $x$ in the current public domain and $z$ running
over a full $d$-dimensional private cube. This is valid initially,
and after each restriction by solving the linear equations for a
particular point and a kernel basis. At an affine output the number
of successes is either $2^{d-1}$, if the output varies with $z$, or
$2^d a(x)$ for an affine bit $a$. All three predicates therefore give
affine outputs.

At a test independent of $z$ keep the test as a public exit and
use the preceding rule for its output. Continue on the complementary
public half. At any other test, take the queried affine bit as a new
private coordinate, by an invertible affine change on each fiber.
Write $H=2^{d-1}$ and let $r(x)$ be the number of successes on the
continuing half, so $0\le r\le H$. The exit contributes either a
constant $H/2$ (only if $d\ge2$), or $H b(x)$ for an affine bit $b$.
A constant contribution just translates the target, or changes the
output parity by a constant. In the other case we must handle
\begin{equation}\label{eq:halves}
                         H b(x)+r(x).
\end{equation}

For a threshold $1\le t\le H$, exit with one on $b=1$ and otherwise
continue with target $t$. For $H<t\le2H$, exit with zero on $b=0$
and otherwise continue with target $t-H$. For equality $0\le t<H$
one must have $b=0$, and for $H<t\le2H$ one must have $b=1$.
Exit with zero on failure and subtract the required contribution
on success. Targets outside the possible range are trivial. The
midpoint equality is special. Write $a(x,z')$ for the output on the
continuing half. Then
\[
 H b+r=H
 \quad\Longleftrightarrow\quad
 a(x,z')+b(x)=1\text{ in }\mathbb F_2\quad\text{for all }z'.
\]
It therefore requires just one universal quantifier on the continuing
list with that output adjustment. For parity, add $(H\bmod 2)b$ to
the output obtained from the continuing list. All additions to Boolean
outputs are over $\mathbb F_2$.

There is at most one continuing subproblem at every step. All changes
of variables and operations on lists take polynomial time. After a
block has been removed, Lemma~\ref{lem:flag} bounds the normalized
length by the number of remaining coordinates, independently of the
previous list lengths. This proves the assertion for repeated
eliminations. A block with no variables acts on a single Boolean value
and may also be handled directly. To use individual-bit queries, write
each exit as two conditional constant overwrites, controlled by its
test and the two possible values of its affine output. Include the
default first and use reverse priority. The three-state construction
in Theorem~\ref{thm:threshold} costs $O(n+1)$ per overwrite.
\end{proof}

\begin{corollary}\label{cor:cap-improved}
The length in Corollary~\ref{cor:cap-reorder} can be reduced to
$O(c(n+1)^2)$ with the same width. Both $|\mathcal U|$ and
$\max_x |A_x|$ are computable in polynomial time even for mixed queries.
\end{corollary}
\begin{proof}
Use the shorter threshold programs in the proof of the corollary.
For the support size, interchange the roles of $x$ and $y$ and count
the public assignments meeting threshold one. For the maximum use
Theorem~\ref{thm:threshold}.
\end{proof}

\begin{example}[A Boolean condition that fails]\label{ex:bent}
For four private bits one can arrange
$N=8x_1+4x_2+2x_3+x_4$ using the last-reset groups of sizes
$8,4,2,1,1$ and taking zero on the last group. Apply the predicate
that returns $x_1x_2+x_3x_4$ on the four binary digits of this count,
and is zero at count $16$. This result has no affine restriction to
an affine hyperplane. Indeed the bilinear form
$B(u,v)=f(u+v)+f(u)+f(v)+f(0)$ of this quadratic is nondegenerate,
pairing coordinates one and two, and three and four. If a translate
of a linear space $W$ gave an affine restriction, the second
differences in directions from $W$ would vanish, so $W\subseteq
W^\perp$. This forces $\dim W\le2$. By Lemma~\ref{lem:flag} the
result is outside $\mathcal F_4$. The choice of counting predicate
in Theorem~\ref{thm:eliminate} is essential.
\end{example}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Which counting quantifiers preserve width two?}\label{sec:classification}

The special cases in Theorem~\ref{thm:eliminate} suggest a converse
problem. A counting quantifier on $m$ bits is a predicate
$q\colon\{0,\ldots,2^m\}\to\mathbb F_2$. It acts on a Boolean function
$f(x,y)$ by returning $q(N_f(x))$. Say that it \emph{preserves width
two} if, for every $n$ and every $f\in\mathcal F_{n+m}$, the result
belongs to $\mathcal F_n$. As in Lemma~\ref{lem:flag}, the queries
in this definition are affine.

Write $\langle i\rangle_m$ for the $m$-bit representation of
$0\le i<2^m$, most significant bit first, and put
\begin{equation}\label{eq:changes}
   S(q)=\{\langle i\rangle_m:q(i)\ne q(i+1)\}.
\end{equation}
The index is the smaller of the two adjacent counts. No truncation of
the count $2^m$ is involved.

\begin{theorem}[Characterization by the changes of a predicate]
\label{thm:classification}
A counting quantifier preserves width two if and only if $S(q)$ is
empty or is an affine subspace of $\mathbb F_2^m$. The conclusion is
effective in both directions.
\begin{enumerate}
\item Given $q(0)$ and a system of affine equations defining $S(q)$,
one can eliminate the block in polynomial time without expanding the
truth table of $q$. This works for any sequence of such blocks.
\item If $S(q)$ fails the condition, a single-bit width-two program
of length $3m+4$ with just four public bits witnesses failure.
The number four is minimal.
\end{enumerate}
\end{theorem}

For instance, a nonconstant threshold changes at a single point.
A nontrivial interval of counts has at most two changes, and two
points form a line over $\mathbb F_2$. The $j$th binary digit of the
count, numbering from zero, changes exactly when the $j$ low bits
of the smaller count are all one. Thus arbitrary interval tests,
their complements and extraction of a binary digit all preserve
width two. The criterion also permits many sets of changes whose
elements are far apart in the ordinary integer order.

\subsection{An invariant under taking half of a fiber}\label{sec:half}

We use a public-dependent generalization of the predicate during
elimination. On an affine space $D$ of public inputs, suppose the
remaining private dimension is $d$. Maintain a family of predicates
$q_x$ on $\{0,\ldots,2^d\}$ with the two properties
\begin{align}
 a(x)&=q_x(0) \quad\text{is affine on }D,\label{eq:initial-bit}\\
 S&=\{(x,u):x\in D,\ u\in S(q_x)\}
       \quad\text{is empty or affine in }D\times\mathbb F_2^d.
 \label{eq:flat}
\end{align}
The value at $v$ is obtained by adding to $a(x)$ the parity of the
changes at indices strictly below $v$.

We record two elementary facts about affine spaces. First, for an
affine family of nonempty fibers $T_x$ over $D$, the sum in
$\mathbb F_2$ of an affine bit $\ell(x,u)$ over $u\in T_x$ is affine
in $x$. Indeed write $T_x=s(x)+W$ with a common direction space and
an affine section. The sum is $|W|\ell(x,s(x))$ plus a constant.
For a basis $w_1,\ldots,w_e$ of $W$ with $e>0$, this constant equals
$2^{e-1}$ times the sum of the linear part in the directions $w_i$.
It is zero for $e=0$. This gives a polynomial computation.
Second, if $S$ is nonempty we may restrict $D$ to its projection.
Outside that projection the answer is $a(x)$, so test the defining
equations successively and return $a(x)$ on failure. If $S$ is empty,
return $a(x)$ everywhere.

\begin{lemma}[Translation of a half interval]\label{lem:half}
Assume \eqref{eq:initial-bit}--\eqref{eq:flat} and that every $S_x$ is
nonempty. Set $H=2^{d-1}$ for $d\ge1$. Suppose
\[
 o(x)=H b(x)\quad\text{for an affine bit }b,\qquad
 \text{or}\qquad o(x)=H/2\quad(d\ge2).
\]
For $0\le j\le H$ set $q'_x(j)=q_x(o(x)+j)$. On the subset of $D$
where $q'_x$ has a change, the family $q'_x$ satisfies
\eqref{eq:initial-bit}--\eqref{eq:flat} with $d-1$ in place of $d$.
The remaining subset is empty, all of $D$, or an affine half of $D$.
On it $q'_x$ is constant in $j$ with value affine in $x$.
\end{lemma}

\begin{proof}
For indices $0\le j<H$ the translation into $[o,o+H)$ has a
particularly simple description in binary. Write $u_i$ for bits in
order from the left.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Offset & Image of $\langle j\rangle_{d-1}$ & Image condition &
Bit for $u<o$ off the image\\
\midrule
$H b$ & $v\mapsto (b,v)$ & $u_1=b$ & $b$\\
$H/2$ & $(v_1,v')\mapsto(v_1,1+v_1,v')$ &
$u_1+u_2=1$ & $1+u_1$\\
\bottomrule
\end{tabular}
\end{center}
Here $u<o$ refers to the integer represented by $u$. In the second
row the two excluded prefixes are $00$ and $11$. Thus the changes
of $q'_x$ form the affine inverse image of $S$ under the displayed
map. To compute the new initial bit, add to $a(x)$ the sum of the
last column over those $u\in S_x$ that fail the image condition.

If the image condition varies on the common direction space of
$S_x$, both halves of $S_x$ are nonempty for every $x$, with fixed
direction spaces and affine sections. The first elementary fact
gives an affine new initial bit. Otherwise the image condition is
constant on each $S_x$, and its value is affine in $x$. On the side
where all changes are retained the initial bit is unchanged. On the
other side sum the last column over the whole fiber. This again gives
an affine bit and there are no subsequent changes there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}, sufficiency]
Use the list of Lemma~\ref{lem:flag}. Begin with $q_x=q$ and $D$ the
full public space. At each step remove empty change fibers as above.
Then $q_x(2^d)+q_x(0)$ is the parity of the common fiber size, hence
constant. Also $q_x(2^{d-1})$ for $d\ge1$ is affine. Indeed it differs
from $a(x)$ by the sum of $1+u_1$ over $S_x$. Consequently at an
affine output of the list we can return an affine answer. A balanced
output uses the midpoint. An output independent of the private bits
uses one of the two endpoints selected by an affine bit, and the
endpoint difference is constant.

Keep a public test and apply this argument to its exit. At a test
that depends on the remaining private bits, make the test one of
the private coordinates, as in Theorem~\ref{thm:eliminate}. The
number contributed by its exit is exactly one of the two offsets
of Lemma~\ref{lem:half}. That lemma produces at most one public
exit with an affine output and leaves a single continuing problem
in dimension $d-1$. All steps are operations on polynomial-size
binary matrices and affine forms. Normalization after each block
bounds the resulting list by the number of remaining public bits.
This proves the positive direction including iterated elimination.
\end{proof}

\subsection{Four public coordinates suffice for every obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:classification}, necessity]
A nonempty set is affine if and only if it is closed under the
operation $(a,b,c)\mapsto a+b+c$. Indeed, translating one member
to zero then gives closure under addition. If $S(q)$ is not affine
and is nonempty, take three members whose sum is missing. They
are distinct and span an affine plane with exactly three members
of $S(q)$. Parametrize this plane by $u\in\mathbb F_2^2$ and let
$A(u)$ denote the integer represented by the resulting $m$ bits.
Each bit of $A$ is affine in $u$. Put
\[
        B(u)=q(A(u)),\qquad
        D(u)=q(A(u))+q(A(u)+1).
\]
The function $D$ has weight three. Of $B$ and $B+D$ exactly one
has odd weight. Choose $c\in\mathbb F_2$ so that $B+cD$ has odd
weight and is therefore nonaffine on the plane.

Use two further public bits $z_1,z_2$. A width-two single-bit program
can realize the integer count
\begin{equation}\label{eq:obstruction}
              N_f(u,z)= A(u)+(c+z_1z_2\bmod 2).
\end{equation}
Compute $c+z_1z_2$ in two layers, first storing $z_1$, then
updating the stored bit $s$ to $c+s z_2$.
Next use the $m$ private reset flags of Theorem~\ref{thm:reset}
with last-reset group sizes $2^{m-1},\ldots,1$ and one more group
of size one for no reset. Prescribe the corresponding bits of $A$
on the first $m$ groups by the telescoping toggles, with zero total
toggle on the no-reset group. In particular the initial computation
survives precisely where needed. Each affine toggle on $u$ uses two
ordinary bit queries, absorbing the constant into the first update.
Including identity actions if needed gives exactly $2+m+2(m+1)=3m+4$
layers. We make no claim of minimality for this length.

The resulting Boolean function after applying $q$ is
\begin{equation}\label{eq:badfunction}
              B(u)+cD(u)+D(u)z_1z_2 .
\end{equation}
It has no affine restriction to a hyperplane. A hyperplane involving
only $u$ contains a point with $D=1$ and leaves the nonlinear product
of the two $z$ bits there. If the hyperplane involves $z$, its fibers
over $u$ are parallel lines. For an affine restriction, the difference
along their common nonzero direction would be constant. At the point
where $D=0$ it is zero, so every line must give a constant. At each
$u$ with $D=1$ this forces the line to avoid $(1,1)$, since the
product is one at that point alone. On the hyperplane the function
would then equal $B+cD$. Taking an affine section over $u$ contradicts
the odd weight of $B+cD$. Lemma~\ref{lem:flag} proves failure.

There is also a common form for all these obstructions. Move the
missing point of the plane to $(1,1)$ by an affine choice of coordinates.
Then $D=1+u_1u_2$. Since $B+cD$ has odd weight, its difference from
$u_1u_2$ is affine. Up to this affine summand, \eqref{eq:badfunction}
is exactly $(u_1\land u_2)\lor(z_1\land z_2)$. This is the version
used in the formal proof.

For minimality of the public dimension, every Boolean function on at most two bits has a
list as in Lemma~\ref{lem:flag}. On three bits some affine plane
has even weight. If the total weight is odd, take a complementary
pair of planes. If it is even, choose a nonzero linear form vanishing
on the vector sum of the support points. Its one-set has even
intersection with the support. On a plane, even weight is equivalent
to affineness by interpolation at three affinely independent points.
Use this plane as the first exit and continue on the other plane.
Thus all three-bit functions belong to $\mathcal F_3$, as claimed.
\end{proof}

\begin{corollary}[How many quantifiers survive?]\label{cor:howmany}
The number of preserving predicates on $\{0,\ldots,2^m\}$ is
\[
 2\left(1+\sum_{i=0}^m 2^{m-i}
       \prod_{j=0}^{i-1}\frac{2^m-2^j}{2^i-2^j}\right).
\]
For $m=0,1,2,3,4$ the values are $4,8,24,104,616$.
\end{corollary}
\begin{proof}
The product counts linear $i$-spaces by counting ordered independent
$i$-tuples and dividing by the number of bases of one space. Each
linear space has $2^{m-i}$ translates. Include the empty set and the
two possible initial bits. These data determine $q$ uniquely.
\end{proof}

\begin{example}[The first obstruction]\label{ex:four}
For $m=2$, take the values of $q$ in order to be $0,1,0,1,1$.
Its set of changes consists of $00,01,10$. Write $A=2u_1+u_2$,
so $B=u_2$, $D=1+u_1u_2$, and take $c=1$. In contrast to
Example~\ref{ex:bent}, only two private bits suffice. The obstruction
concerns preservation of the two-state model. The count can still
be computed on every fixed input.
\end{example}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Ambiguity promises and bounds on query size}\label{sec:arity}

There are two different ways to weaken the quantifier problem.
The count may be promised to lie in a shorter interval, and the
verifier may use only short parities. We give an exact bound that
takes both restrictions into account. In particular, allowing
arbitrary affine queries as an intermediate representation need
not be harmless when converting back to the initial model.

\subsection{A partial table of counts}\label{sec:prefix-flat}

For $1\le k\le 2^m$ let
$I_k=\{\langle i\rangle_m:0\le i<k\}$. Only the values of $q$
on $\{0,\ldots,k\}$ will matter. Write
\[
 S_k(q)=\{\langle i\rangle_m\in I_k:q(i)\ne q(i+1)\}.
\]
Call a subset $S\subseteq I_k$ \emph{extendible} if it is the
intersection of $I_k$ with an affine subspace or the empty set.

\begin{lemma}[Completion on an initial interval]\label{lem:triple}
A set $S\subseteq I_k$ is extendible if and only if
\[
       a,b,c\in S,\quad a+b+c\in I_k
       \quad\Longrightarrow\quad a+b+c\in S .
\]
The same assertion holds with $I_k$ replaced by $P\times I_k$ for
any binary affine space $P$.
\end{lemma}
\begin{proof}
Necessity follows from closure under ternary sums. For sufficiency
use induction on $m$, allowing the extra factor $P$. The full cube
case follows by translating a nonempty set to contain zero, and
includes the base case. If $k\le 2^{m-1}$, suppress the leading zero
and apply induction. Otherwise the leading-zero half is full and
the leading-one half is again an initial interval. Write $S_0,S_1$
for the two parts with the leading bit suppressed. If either is
empty, apply the full cube case or induction to the other and fix
its leading bit. If both are nonempty, $S_0$ is an affine space
$a+W$. For $b,c\in S_1$ we have $a+b+c\in S_0$, so $S_1\subseteq b+W$.
Conversely every point $b+w$ in the allowed second half belongs to
$S_1$ by taking the ternary sum of $b,a,a+w$ with their respective
leading bits. Thus $S$ is cut out by the affine space consisting of
the two parallel copies $a+W$ at zero and $b+W$ at one.
\end{proof}

\begin{corollary}[Classification with a promise]\label{cor:cap-flat}
Suppose $N_f\le k$ is promised. The operation $q(N_f)$ preserves
width two with affine queries on every public dimension if and
only if $S_k(q)$ is extendible. For a nonextendible set the
four-bit counterexample of Theorem~\ref{thm:classification} can
respect the promise.
\end{corollary}
\begin{proof}
An extension gives a full counting predicate with the same initial
bit, to which the theorem applies. If there is no extension, the
lemma gives a plane with all four indices in $I_k$ and exactly three
changes. In \eqref{eq:obstruction} the count is therefore at most
$k$, even when the last summand equals one.
\end{proof}

The interval restriction is material. For example, on a domain of
indices consisting of $0,e_1,\ldots,e_4,e_1+e_2+e_3+e_4$ in
$\mathbb F_2^4$, the first five points pass the relative ternary
test but span the missing last point. Here $e_i$ are the unit
vectors. Local tests need not suffice on an arbitrary promise set.

\subsection{The exact cost in parity length}\label{sec:arity-cost}

The \emph{arity} of an affine query is the number of its nonzero
linear coefficients. Arity zero allows constants. The arity of
a program is the maximum arity of any of its queries. With positive
arity available, the restriction concerns only the reset tests
in Lemma~\ref{lem:flag}. Its output bits are arbitrary affine forms
because they can be added by a sequence of individual toggles.

For $s\ge1$, $n\ge1$, let $B(n,m,k,s;q)$ be the least arity sufficient
to compute $q(N_f)$ in deterministic width two for \emph{every}
width-two program on $n$ public and $m$ private bits of arity at most
$s$ and ambiguity at most $k$. Rereading and reordering the public
queries are allowed. Put $B=\infty$ if no finite arity suffices.
For later use define
\[
 A_n=\begin{cases}
 1&1\le n\le2,\\
 2&n=3,\\
 n&n\ge4,
 \end{cases}
 \qquad
 L(s,m)=s+\max\{s-2,0\}m .
\]

\begin{theorem}[Exact maximum arity]\label{thm:arity}
With $S=S_k(q)$ and $1\le k\le2^m$, the answer is
\begin{equation}\label{eq:arity}
 B(n,m,k,s;q)=
 \begin{cases}
  0 & S=\varnothing,\\
  \min\{A_n,L(s,m)\} & S=I_k,\\
  A_n & \varnothing\ne S\ne I_k,\quad
            (S\text{ extendible or }n\le3),\\
  \infty & S\text{ not extendible and }n\ge4 .
 \end{cases}
\end{equation}
The second case is parity or its complement on the promised range.
Its extremal examples have ambiguity at most one. In particular for
individual bit queries the only predicates preserving individual
bit queries in all public dimensions are constants, parity and
complemented parity on the promised range.
\end{theorem}

\begin{proof}[Upper bounds]
Constant predicates are immediate. Every function of one or two
public variables has a list with individual tests. For three variables
it suffices to choose an even-weight plane whose normal has weight
at most two. If one of $x_1=0$ and $x_2=0$ has even weight, use it.
Otherwise their symmetric difference $x_1+x_2=1$ has even weight.
Continue on the complementary plane using an individual variable
that varies there. Each of the remaining lines has an affine output.
This gives $A_n$ in small dimensions. For $n\ge4$ the general
extendible case follows from Corollary~\ref{cor:cap-flat}.

For the parity case, use the nested projections $X_i$ in the proof
of Theorem~\ref{thm:threshold}. On a region the count modulo two is
affine, by \eqref{eq:lex}. Consider an exit that distinguishes two
successive nonempty, unequal public projections. The new nonreset
equation has private vector $v$, and the later equations already
hold for at least one private string. The vector $v$ must be in the
span of the later private vectors. Otherwise a direction in the
common kernel varies the new bit and the public projection cannot
shrink.

Write $v$ as a sum of $t\le m$ independent later vectors, taking
$t=0$ for $v=0$. Adding the corresponding equations to the new
one yields exactly the public test required on the current region.
At least $t$ private coordinates occur among these rows by their
independence. Each occurs an even number of times in the sum of
all $t+1$ rows. Hence the public arity is at most
\[
                       (t+1)s-2t\le L(s,m).
\]
The resulting list compiles using these reset tests and individual
toggles. We may always use the smaller of this bound and $A_n$.
\end{proof}

\begin{lemma}[Forcing a particular public test]\label{lem:force-guard}
Let $p$ be a nonzero linear bit on $n\ge4$ variables. Choose three
individual coordinates $v_1,v_2,v_3$ such that their forms and $p$
are independent. Write $F=v_1+v_2v_3$. The function $pF$, even after
addition of any affine bit, requires a test with linear part $p$ in
every affine decision list.
\end{lemma}
\begin{proof}
Such coordinates exist by omitting a position occurring in $p$.
Subtract the affine summand from all the outputs. The function $F$
is balanced on the three-bit cube and is nonaffine. It cannot be
constant on any plane there, since balance would then force the
complementary plane to have the opposite constant value.

Consider a hyperplane with normal different from $p$. On it $p$
takes both values. An affine restriction of $pF$ would vanish on
the $p=0$ half, and hence be constant on the $p=1$ half. But within
$p=1$, imposing just one additional equation leaves the image on
the three coordinates either the full cube or a plane. This
contradicts the preceding observation. The full function is also
nonaffine by restriction to $p=1$. Apply the first nontrivial test
of the list.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:arity}]
If the set of changes is nonextendible and $n\ge4$, use the
single-bit counterexample of Corollary~\ref{cor:cap-flat}, ignoring
surplus public coordinates. Its four-bit restriction still excludes
every width-two affine program.

First suppose $S=I_k$ and $n\ge4$. Choose $p$ of weight
$h=\min\{n,L(s,m)\}$ and take $F$ from Lemma~\ref{lem:force-guard}.
Compute $F$ first by individual queries. It remains to enforce $p=1$
with exactly one private extension on success. For $m=0$ simply test
$p$. For $s=1$ test $p$ and force every private bit to zero. In
the other cases partition the terms of $p$ into $m+1$ linear bits
$p_0,\ldots,p_m$ with disjoint supports, allowing empty groups.
The two end groups have capacity $s-1$ each, and the $m-1$ inner
groups have capacity $s-2$ each, for total capacity $L(s,m)$.
Require
\begin{align*}
 p_0+y_1&=0,\\
 y_i+p_i+y_{i+1}&=0 &&(1\le i<m),\\
 y_m+p_m&=1.
\end{align*}
A failed equation resets to zero and a passed one does nothing.
The private string is uniquely determined by the first $m$ equations
and the last equation tests $p=1$. Thus $N_f=pF$, proving the lower
bound even under unambiguity.

If $\varnothing\ne S\ne I_k$, take $a,b<k$ with no change at $a$
and a change at $b$. Choose $p$ with weight $n$ and form the
integer $T(x)$ equal to $a$ on $p=0$ and $b$ on $p=1$. Each bit of
$T$ is affine. As in \eqref{eq:obstruction}, realize $N_f=T+F$
by individual queries. Its maximum is at most $k$, and
\[
                q(N_f)=q(T)+pF\quad\text{in }\mathbb F_2.
\]
Here $q(T)$ is affine, so Lemma~\ref{lem:force-guard} gives the
required arity $n$ whenever a representation exists.

For $n=3$ and a desired lower bound of two, use
$p=x_1+x_2$ and $F=x_2+x_3$ in the same constructions. In the parity
case this bound is required only for $s\ge2$, so the displayed
chain still applies. Fixing any one variable leaves a quadratic
term on the other two. No first individual test can give an affine
exit. Finally, in any dimension $n\ge1$ a single change at $a<k$
already permits the nonconstant example $N_f=a+x_1$, by the same
choice of last-reset groups, including the case $m=0$. This proves
all finite lower bounds of one.
\end{proof}

\begin{example}[Why arity two is different]
Under unambiguity the existential predicate is parity on the promised
range. Equations involving at most two variables can therefore be
eliminated with the same arity. At arity three, the worst query
requires $m+3$ bits when $n\ge m+3$. Simply allowing a public input
to be reread does not remove this difference at width two.
\end{example}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{The predicate may depend on parameters}\label{sec:variable}

A threshold may itself be part of the public data. Let $p$ be a
string of parameter bits, and $q_p$ a predicate on
$\{0,\ldots,2^m\}$. Ask when $q_p(N_f(p,x))$ belongs to the affine
list class for every number of additional public bits $x$ and every
joint list $f(p,x,y)$. Define
\[
 S=\{(p,u):u\in S(q_p)\},\qquad
 D=\{p:S(q_p)\ne\varnothing\},\qquad a(p)=q_p(0).
\]
For an affine set $D$ of parameters, say that a list for $a$ has
\emph{default region $D$} if the set of points that reach its
default is exactly $D$. This convention allows $D=\varnothing$,
by a final unconditional exit.

\begin{theorem}[Parameter-dependent classification]\label{thm:parameter}
On the full count range the operation above preserves affine decision
lists exactly when both of the following conditions hold.
\begin{enumerate}
\item The joint set $S$ is affine or empty.
\item The function $a$ has an affine decision list with default
region $D$.
\end{enumerate}
If $a$ is affine, only the first condition needs to be checked. In
that case, with the additional promise $N_f\le k$, it is necessary
and sufficient that the part of $S$ with indices in $I_k$ extend
to an affine space or the empty set on the joint domain.
\end{theorem}

\begin{proof}
To prove the first condition necessary, apply
Lemma~\ref{lem:triple} to the joint set of parameters and indices.
If the condition fails, choose an affine plane of pairs
$(p(u),\langle A(u)\rangle_m)$, $u\in\mathbb F_2^2$, with exactly
three changes, all indices below the relevant bound. Form the count
$A(u)+(c+z_1z_2\bmod 2)$ of \eqref{eq:obstruction}, initially
ignoring the parameter bits. After quantification substitute
$p=p(u)$. The proof of \eqref{eq:badfunction} applies with
$B(u)=q_{p(u)}(A(u))$, since the output class is closed under affine
substitution.

When $a$ is affine, the first condition suffices by the proof of
Theorem~\ref{thm:classification}, starting with
\eqref{eq:initial-bit}--\eqref{eq:flat} on the joint domain.
Under a promise, use any extension of the changes and the same initial
bit. For general $a$ on the full range, $D$ is the projection of $S$,
so it is affine or empty. If the second condition holds, use the
given list until reaching $D$. All earlier answers are correct
regardless of the count, since the predicate never changes there.
On $D$ the initial bit is affine, and we may apply the same elimination
in affine coordinates on $D$. The list on the smaller space extends
to the larger one by extending each affine form.

It remains to prove necessity of the second condition on the full
range. If $D$ is empty, any input list gives $a$ as the result.
Otherwise, for $p\in D$ let $w(p)$ be the least change index in its
binary coordinates. The map $w$ is affine on $D$. Indeed the fibers
are cosets of a fixed linear space. Choose a row-echelon basis of
that space with leading positions ordered from the most significant
bit. Zeroing those positions in an affine section by the basis
vectors is an affine operation, and any other point first differs
at a leading position, where it has a one. Extend $w$ affinely
to all parameters. With two fresh public bits $z_1,z_2$, use the
construction of \eqref{eq:obstruction} to realize the count
$\operatorname{val}(w(p))+z_1z_2$, where $\operatorname{val}$ reads
a binary word as an integer. Preservation implies that
\begin{equation}\label{eq:parameter-obstruction}
                  a(p)+[p\in D]z_1z_2
\end{equation}
has an affine list.

First $a$ must be affine on $D$. Otherwise its failure of the
ternary identity gives a two-dimensional plane in $D$ on which it
has odd weight. In coordinates on that plane, removing an affine
summand from \eqref{eq:parameter-obstruction} gives
$u_1u_2+z_1z_2$, excluded by Example~\ref{ex:bent}.

Now work on a parameter space containing $D$ and inspect the first
nontrivial exit of a normalized list for \eqref{eq:parameter-obstruction}.
Such an exit exists since at any $p\in D$ the function is nonlinear
in $z$. If $a$ is affine on the current parameter space, use equations
for $D$ as tests and return that affine bit on every exit and at the
default. Otherwise $D$ is a proper subset. An exit involving $z$
would give parallel lines over all parameters. At a parameter outside
$D$ the difference along the line is zero, hence it is zero on
every line. As in the proof of Theorem~\ref{thm:classification},
every line over $D$ must avoid $(1,1)$. On the exit the answer is
therefore $a(p)$ everywhere, and an affine section would make $a$
affine on the current parameter space, a contradiction. Thus the
exit involves only $p$ and is disjoint from $D$, since a parameter
in $D$ would leave the full quadratic in $z$. Use this exit in the
list for $a$ by setting $z=0$ in its output, and continue on the
other parameter half. The dimension decreases, proving necessity.
\end{proof}

\begin{corollary}[Variable thresholds and intervals]\label{cor:threshold-p}
Let $1\le t(p)\le2^m$. The comparison $N_f\ge t(p)$ preserves the
class for every $f$ if and only if the binary digits of $t(p)-1$
are affine functions of $p$. For
$1\le l(p)\le r(p)<2^m$ the interval test
$l(p)\le N_f\le r(p)$ preserves it if and only if the digits of
$l(p)-1$ are affine and the bitwise exclusive-or of $l(p)-1$ and
$r(p)$ is independent of $p$.
\end{corollary}
\begin{proof}
For thresholds the change set is a graph over the full parameter
space. A graph is affine if and only if the map is affine. The
interval has two changes at each parameter. An affine family of
two-point fibers must have a fixed nonzero difference vector, and
the smaller endpoint is an affine section by the leading-position
argument above. These conditions also suffice since translating the
section by the common difference gives the other endpoint.
\end{proof}

For example, let $m=3$ and $t(p)=4+2p_1+p_2$ with integer arithmetic.
The threshold has affine digits, yet the top digit of $t(p)-1$ is
$p_1\lor p_2$. This threshold fails the classification. In contrast
$t(p)=1+2p_1+p_2$ passes it. An equality test at an interior integer
$t(p)$ requires, in particular, the same number of trailing binary
zeros in $t(p)$ at all parameter values, since the two changes occur
at $t(p)-1$ and $t(p)$.

\paragraph{A complication for partial tables.}
For a promise $N_f\le k$, write $D_k$ for the parameters with a
change below $k$. Even when the changes are extendible, $D_k$ can be
nonaffine. For $m=2$, $k=3$ and the graph of the identity on two bits,
$D_k$ consists of three points. In particular one cannot simply require
$D_k$ to be the default region. The following case admits an exact
replacement.

\begin{proposition}[A common separating count]\label{prop:separator}
Suppose that for some $0\le j\le k$ every $p\in D_k$ satisfies
$q_p(j)\ne a(p)$. Then on this promise preservation is equivalent to
extendibility of the joint changes and the existence of a list for
$a$ whose default region is the affine hull of $D_k$.
\end{proposition}
\begin{proof}
For sufficiency run the parameter tests to the default, then use any
affine extension of the changes, with the affine initial value on
that region. For necessity of extendibility the plane argument is
unchanged. Realize the constant count $j$ using dyadic groups and two
final resets on $z_1=0$ and $z_2=0$ to obtain $N_f=j z_1z_2$. Thus
\eqref{eq:parameter-obstruction} holds with $D_k$ in place of $D$.
The exit argument there applies to any parameter subspace containing
$D_k$. If the current space equals $D_k$, the quadratic argument
forces $a$ to be affine there. Otherwise an exit involving $z$
still forces $a$ affine on the whole current space. Every exit
involving only $p$ must avoid $D_k$, so the continuing half contains
its entire affine hull. At the first stage where $a$ is affine we
may shrink to that hull by testing its equations. The empty case
is immediate.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{How many parameters must be active at once?}\label{sec:three}
We now remove the common separating count assumption. There are two
distinct issues. Which parameter values must be kept in the default
region of the list for $a$? Which of them can require a nondefault
answer on inputs to the \emph{same} verifier? Limiting the first
question to triples will allow us to answer the second on an affine
plane.

Let $P$ be the parameter space. For $A\subseteq P$ write
$\mathsf{Keep}_a(A)$ if $a$ admits an affine list whose default
region contains $A$. This is equivalent to requiring exactly the
affine hull of $A$, since the list may test its equations in the
old default region, with the same affine output at every new exit.
Use the empty-default convention when $A=\varnothing$. In particular
$\mathsf{Keep}_a(\varnothing)$ says that $a$ has a list.

\begin{lemma}[Three prescribed points]\label{lem:helly}
The condition $\mathsf{Keep}_a(A)$ holds if and only if it holds
for every subset of $A$ of size at most three. The number three
cannot be decreased.
\end{lemma}
\begin{proof}
The condition is hereditary. Suppose there is an inclusion-minimal
failure $A$ of size at least four. Among all such examples choose one
of least ambient dimension. Write $p_1,p_2,p_3,p_4$ for four of its
points. The function $a$ is nonaffine. No affine hyperplane disjoint
from $A$ has an affine restriction of $a$. Indeed, on its complementary
half every proper subset of $A$ still admits a list by restriction.
Failure there would contradict minimal dimension, and success would
allow us to prepend the discarded half as an exit.

For $i=1,2,3$ take the first nonconstant test $\ell_i$ of a normalized
list keeping $A\setminus\{p_i\}$. Since its exit has affine output,
it must include $p_i$. Thus $\ell_i(p_j)=[i=j]$ for $1\le j\le4$.

The three tests have independent linear parts, as seen on the
differences from $p_4$. Use them as the first three affine
coordinates. On the three hyperplanes $H_i=\{\ell_i=1\}$ the
function $a$ agrees with a single affine bit $g$. Indeed the
affine restrictions on $H_1,H_2$ agree on their intersection,
hence extend to a common affine bit. To see this, extend the
first restriction arbitrarily. Its discrepancy on $H_2$ vanishes
when $\ell_1=1$, so it is a constant multiple of $1+\ell_1$.
Correct by that multiple. The two intersections of $H_3$ with
$H_1,H_2$ span $H_3$, giving agreement there as well.

Take $p_0$ with $a(p_0)\ne g(p_0)$. All three tests vanish there.
On the affine span of $p_0,p_1,p_2,p_3$ they are coordinates, and
$a+g$ is the indicator of the origin. A list keeping the three
unit vectors would either be affine on the whole space or have
a first exit on the plane complementary to their affine hull.
That exit contains the origin, and its indicator has odd weight on
the plane. Both possibilities fail. Restricting a list keeping
$\{p_1,p_2,p_3\}$ and adding $g$ would give just such a list.
This contradicts minimality. For sharpness take $a=p_1p_2$ on two
bits. Any pair lies on a line that can serve as the default, but
three distinct points span the whole plane.
\end{proof}

\begin{lemma}[A public gate]\label{lem:gate}
Let $A\subseteq P$. On two additional public bits $z_1,z_2$ put
\[
                G(p,z)=a(p)+[p\in A]z_1z_2 .
\]
If $G$ has an affine list, then $\mathsf{Keep}_a(A)$ holds.
\end{lemma}
\begin{proof}
If $A$ is empty, restrict to $z=0$. Otherwise keep the two bits
free as long as the list exits only on parameter tests. Each such
exit avoids $A$ because at any point of $A$ the function of $z$
is nonlinear. On the exit, setting $z=0$ gives an affine output
for $a$. A first exit involving $z$ has an affine section over
the entire remaining parameter space with $z_1z_2=0$. Set the bit
other than one with nonzero coefficient to zero and solve for that
one bit. Restriction to this section shows that $a$ is affine on
the remaining parameter space. Use it as the default. A wholly
affine termination gives the same conclusion by setting $z=0$.
\end{proof}

\subsection{The least possible fourth count}\label{sec:fourth}
For $m\ge0$ and $\mathbf t=(t_1,t_2,t_3)\in\{0,\ldots,2^m\}^3$
let $T_m(\mathbf t)$ be the minimum possible $N_f(11)$ over
$f\in\mathcal F_{2+m}$ subject to
\[
                (N_f(00),N_f(01),N_f(10))=\mathbf t.
\]
These prescribed values are always attainable. On the three
affinely independent corners prescribe the $m$ digits of
$\min(t_i,2^m-1)$ as affine bits and the remaining unit
$[t_i=2^m]$ as another affine bit. Use the groups of sizes
$2^{m-1},\ldots,1,1$ from the proof of \eqref{eq:obstruction}.
The same construction works for any two counts on a line.
The function $T_m$ is symmetric by affine changes of coordinates.

\begin{lemma}[Four-corner recursion]\label{lem:fourth}
We have $T_0=0$. For $m\ge1$ put $H=2^{m-1}$ and define
\[
 P_m(\mathbf t)=
 \begin{cases}
 0 & \text{some $t_i\in\{0,2H\}$, or at least two $t_i=H$},\\
 H & \text{otherwise, if some $t_i=H$},\\
 +\infty & \text{otherwise}.
 \end{cases}
\]
The following minimum omits terms whose recursive arguments are
outside $\{0,\ldots,H\}^3$. Its last term requires $H\ge2$.
\begin{align}
 T_m(\mathbf t)=\min\Big\{&P_m(\mathbf t),\notag\\
 &\min_{\mathbf e\in\{0,1\}^3}
  \big(H(e_1\oplus e_2\oplus e_3)
             +T_{m-1}(\mathbf t-H\mathbf e)\big),\notag\\
 &H/2+T_{m-1}\big(\mathbf t-(H/2)\mathbf 1\big)\Big\}.
 \label{eq:fourth}
\end{align}
Here $\oplus$ denotes binary exclusive-or. At most $27$ argument
triples per level suffice to compute a given value and recover
a realizing list.
\end{lemma}
\begin{proof}
With no private bits every Boolean function of the two public
bits is available. In positive dimension a first public exit uses
a line of two corners. Its affine output has either endpoint counts
$0,2H$ chosen independently at the two corners, or midpoint count
$H$ at both. On the other line any two counts are possible. Pairing
a prescribed endpoint with the fourth corner, or two prescribed
midpoints with each other, allows fourth count zero. A single
midpoint with no endpoints must be paired with the fourth corner
if the other two are not midpoints. These are exactly the cases
of $P_m$. A fully affine output is also covered.

At a private test the exiting half contributes $H$ times an affine
public bit, or contributes $H/2$ everywhere when a private
coordinate remains and the output varies on it. In the first
case the fourth value of the bit is the sum of the three
prescribed values in $\mathbb F_2$. The continuing half has
$m-1$ private bits in affine coordinates. Conversely, choose
the first private bit as the test, put the specified output on
its exit and place any realizing list on the other half.
This proves both directions of \eqref{eq:fourth}.

Along every path reaching a recursive call of dimension $j\ge1$,
all subtracted offsets are multiples of $2^{j-1}$. Each argument
is in $[0,2^j]$ and hence has at most three possible values there
for its prescribed residue. At level zero there are only eight
triples. Storing previous answers gives $O(m+1)$ operations on
integers of $O(m+1)$ bits with a constant number of options per
entry. Following minimizing choices gives at most $m+2$ nontrivial
tests after normalization.
\end{proof}

For example, $T_3(1,3,5)=5$. Reading only the ordinary binary
digits and allowing one last adjustable unit at each corner
would give at least six at the fourth. Instead the first private
half contributes $(0,0,4,4)$, and the next half contributes
$(1,1,1,1)$ by a balanced output. On the last private bit use
an output independent of that bit with count two only at the
second corner. The recursion gives the matching minimum. A larger
example is $T_4(3,5,9)=13$.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{Classification on every promised range}

For each parameter let
\[
       J_p=\{j\in\{1,\ldots,k\}:q_p(j)\ne a(p)\}.
\]
Call a set $B$ of at most three distinct parameters
\emph{simultaneously active} under the following finite test. For
$|B|\le2$ each $J_p$ for $p\in B$ must be nonempty. For
$B=\{p_1,p_2,p_3\}$ require
\begin{equation}\label{eq:active}
       \exists t_i\in J_{p_i}\quad T_m(t_1,t_2,t_3)\le k .
\end{equation}
The empty set passes the test.

\begin{theorem}[Partial parameter tables]\label{thm:joint}
For $1\le k\le2^m$, the operation $q_p(N_f(p,x))$ preserves the
affine list class for every $f$ satisfying $N_f\le k$ if and only if
\begin{enumerate}
\item the joint changes below $k$ are extendible as in
Lemma~\ref{lem:triple}, and
\item $\mathsf{Keep}_a(B)$ holds for every simultaneously active
$B$ of size at most three.
\end{enumerate}
Both the decision and the elimination of a promised block take
polynomial time in the explicit table size, $m$, and the input
list size including its variables. A failure of the second
condition can always be witnessed using at most two public bits
in addition to the parameters. Two are sometimes necessary.
\end{theorem}
\begin{proof}
Necessity of the first condition follows from the joint plane
construction in Theorem~\ref{thm:parameter}. All four indices are
below $k$, so the verifier obeys the promise even before substitution
of the parameter values.

Consider the second condition. If the empty set fails, the constant
zero count witnesses failure. Otherwise take a simultaneously active
set $B$. A singleton can use a constant separating count. For a pair
use an affine bit on $P$ separating the two points and the two-count
construction before Lemma~\ref{lem:fourth}. For a triple, choose
the counts in \eqref{eq:active} and a minimizing list for $T_m$.
The three distinct parameter points are affinely independent over
$\mathbb F_2$, so there is an affine map from the parameter space
to the public plane taking the prescribed values $00,01,10$ there.
Pull the list back by this map. In every case the resulting count
$N(p)$ lies in $[0,k]$ on \emph{all} parameters, and
\[
             B\subseteq A=\{p:q_p(N(p))\ne a(p)\}.
\]
Add two tests before the list that return zero if $z_1=0$ or
$z_2=0$. Its count is now $z_1z_2N(p)$ in the integers. The
quantified output is $a(p)+[p\in A]z_1z_2$. Preservation and
Lemma~\ref{lem:gate} imply $\mathsf{Keep}_a(A)$ and therefore
$\mathsf{Keep}_a(B)$.

Conversely, fix an actual verifier $f$ on $(p,x,y)$ and put
\[
   A_f=\{p:\exists x,\ N_f(p,x)\in J_p\}.
\]
Every subset of $A_f$ with at most three points is simultaneously
active. For a triple, choose witnessing inputs $(p_i,x_i)$ and
parametrize the plane through them by $00,01,10$ and the remaining
corner. The affine restriction of $f$ still obeys the promise at
the fourth corner, proving \eqref{eq:active}.
Lemma~\ref{lem:helly} therefore supplies a list for $a$ keeping
$A_f$. Use it until its default region. All earlier exits are
correct independently of $x$. On the default region the initial
bit is affine. Extend it affinely and take any affine extension of
the joint changes. Elimination under
\eqref{eq:initial-bit}--\eqref{eq:flat} now supplies a single
continuation. For the empty default no continuation is needed.

Here are the effective details. On an explicitly tabulated baseline
one can test $\mathsf{Keep}_a(B)$ greedily. If the current restriction
is affine, stop. Otherwise take any proper nonempty hyperplane exit
disjoint from $B$ with affine output. Its use is harmless because
any successful list restricts to the other half. If none exists,
the first exit of a successful normalized list would be impossible.
There are fewer than $2|P|$ hyperplanes per step and at most
$\log_2|P|$ steps. Enumerate all triples of table positions and
apply Lemma~\ref{lem:fourth}. For the change condition compute the
affine hull by row reduction and check its intersection with the
given domain. These procedures are polynomial in the stated inputs.
For a particular $f$, membership in $A_f$ can be tested after fixing
$p$ by subtracting the two threshold counts at $j$ and $j+1$ for
each $j\in J_p$, using Theorem~\ref{thm:threshold}. Run the greedy
construction on $A_f$ and continue as above.

Finally take two parameter bits with $a(p)=p_1p_2$ and a single
joint change at index zero for every parameter, with $k=1$.
Each parameter can be activated at count one. Three already violate
the second condition, but every function of those two bits and at
most one additional bit has a list by Theorem~\ref{thm:classification}.
With two new bits the output $p_1p_2+z_1z_2$ is excluded by
Example~\ref{ex:bent}.
\end{proof}

\subsection{A sharp boundary for the simpler default test}

Theorem~\ref{thm:joint} still appears to require many different
checks of the default region. We determine exactly which caps permit
one universal replacement by $\mathsf{Keep}_a(D_k)$, where
$D_k=\{p:J_p\ne\varnothing\}$.

\begin{theorem}[The four largest caps in each dyadic interval]\label{thm:caps}
Let $d=\lceil\log_2 k\rceil\le m$. Every triple of counts from
$[0,k]\cap\Z$ is simultaneously realizable on a plane with fourth
count at most $k$ if and only if
\begin{equation}\label{eq:four-caps}
                              k\ge 2^d-3 .
\end{equation}
More precisely, if $d\ge3$, then
\[
               \max_{0\le t_1,t_2,t_3\le k}T_m(\mathbf t)=2^d-3 .
\]
Under \eqref{eq:four-caps} the second condition in
Theorem~\ref{thm:joint} is equivalent to $\mathsf{Keep}_a(D_k)$.
At every other cap there is a preserving partial table with just
two parameter bits and extendible changes for which
$\mathsf{Keep}_a(D_k)$ fails.
\end{theorem}
\begin{proof}
The values at $d=0,1$ follow from the recursion, with
$T_0=T_1=0$. For $d=2$, endpoints or two midpoints give zero.
With all entries in $\{1,2,3\}$ use the balanced offset one to
get $T_2\le1$. Directly from \eqref{eq:fourth}, $T_2(1,1,3)=1$.
In every subsequent dimension some endpoint offset $H\mathbf e$
is feasible, so with $M_d=\max_{\mathbf t}T_d(\mathbf t)$ on
the full cube of counts,
\[
                     M_d\le2^{d-1}+M_{d-1}\le2^d-3
                         \qquad(d\ge3).
\]
For $m>d$ prepend private exits of output zero, which shows that
$T_m\le T_d$ on the smaller cube.

For sharpness let $U=2^{d-2}$ and prescribe
$\mathbf t=(U-1,U+1,2U+1)$. All entries are at most $k$.
At dimensions above $d$ only a zero offset is possible, since
the largest entry is below the half size, the smallest is below
the balanced offset and there is no public exit. At dimension
$d$ the only first offset is $(0,0,2U)$. It costs $2U$ at
the fourth corner. At the next dimension, up to permutation,
the residual triple is $(1,U-1,U+1)$. When $d=3$ this is
$(1,1,3)$, giving total $5$. When $d\ge4$ the only next offset
is $(0,0,U)$, leaving $(1,1,U-1)$ up to permutation.
For every $j\ge3$ the same forced step gives
\[
 T_j(1,1,2^j-1)=2^{j-1}+T_{j-1}(1,1,2^{j-1}-1).
\]
All these forced steps exclude the balanced option by the
smallest entry and the public option by the absence of endpoints
and midpoints. The base value $T_2(1,1,3)=1$ proves the claimed
equality. Thus \eqref{eq:four-caps} is sharp.

When \eqref{eq:four-caps} holds, every triple in $D_k$ passes
\eqref{eq:active}. Apply Lemma~\ref{lem:helly}. For the converse
take $k<2^d-3$, so $d\ge4$. On two parameter bits in the order
$00,01,10,11$ put
\[
 (v_{00},v_{01},v_{10},v_{11})=(U-1,U+1,2U+1,4U-1),
 \qquad q_p(j)=p_1p_2+[j=v_p]\quad\text{in }\mathbb F_2.
\]
The joint changes extend. Indeed the four even integers $v_p-1$
have bitwise exclusive-or zero, so their digits are affine in
$p$. Adjoin the free least significant bit, giving both $v_p-1$
and $v_p$, and intersect with the allowed indices. This gives
exactly the specified changes, including when $v_p=k$.
The fourth parameter is inactive and the other three can be
activated only at the prescribed sharp triple. Hence they are
never simultaneously active. Every pair can be kept in the default
of the two-bit baseline. Theorem~\ref{thm:joint} gives preservation,
whereas the three active parameters span the whole plane on which
the baseline is nonaffine.
\end{proof}

At $k=9$ this last example has prescribed counts $3,5,9$.
The fourth corner would require at least $13$. The classification
depends on a constraint on four counts of one verifier, even though
every one of the nine positive counts is individually available.

For a machine-checked derivation of the fourth-count bound see
Appendix~\ref{app:checks}. The argument in the proof assistant
constructs the upper example and forces the initial offsets without
computing a table of $T_m$.

% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Arithmetic formulation and the comparison theorem}\label{sec:defs}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
For integers $n,k\ge1$ let $G(n,k)$ be the maximum of
$\lcm(m_1,\ldots,m_\ell)$ over lists of positive integers satisfying
\begin{equation}\label{eq:progressions}
 \sum_{i=1}^{\ell}m_i\le n,\qquad
 \exists f_1,\ldots,f_\ell\in\Z\quad
 \sup_{z\in\Z}\#\{i:z\equiv f_i\pmod {m_i}\}\le k.
\end{equation}
The empty list has least common multiple one. We write $h(n)$ for the maximum number of distinct primes whose sum is
at most $n$, and $K=\min\{k,h(n)\}$. By the prime number theorem,
$h(n)\sim 2\sqrt{n/\log n}$.

In what follows $n\ge3$. Let
\[
 Z=(nK\log^2 n)^{1/3}.
\]
The symbol $H$ stands for either $\log D(n,k)$ or $\log G(n,k)$. We use
the same estimates for both, without assuming an exact equality.

\begin{definition}[Two relaxations]\label{def:lp}
For each prime $p\le n$ one may choose at most one pair $(q,d)$, where
$q=p^a\le n$, $a\in\N$, and $d$ is an integer in $[1,n]$. The pair has
value $\log q$, state cost $qd$ and density cost $1/d$. Allow a probability
distribution at each prime over these pairs and an option of zero value
and zero costs. Subject to the two sums of expected costs being at most
$n$ and $K$, write $V^+$ for the maximum expected total value. Let $V$
denote the analogous maximum with only $a=1$ allowed.
\end{definition}

\begin{theorem}[State comparison]\label{thm:comp}
Uniformly in $k\ge1$, as $n\to\infty$,
\begin{align}
 V\le V^+&= V+O(\sqrt Z),\qquad V\asymp Z,\label{eq:vv}\\
 V^+-O(Z^{1/3}\log^2 Z)&\le H\le V^++O(\sqrt Z).
 \label{eq:near}
\end{align}
If $k/(n^{1/5}(\log n)^{-4/5})\to\infty$, then
$H=V^++o(\sqrt Z)$.
\end{theorem}

The reciprocal cost is the density after certain prime powers have been
removed. This is a relaxation. Classes modulo $2$ and $3$ always meet,
although $1/2+1/3<1$. A realization of a near optimum will require
changing the denominators.

% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Cycles, transients and the least period}\label{sec:cycles}

We first give an exact reduction with our conventions on initial states
and missing transitions. The freedom to delete redundant moduli will
be useful in all the constructions.

\begin{lemma}[Irredundant moduli]\label{lem:irred}
From any list in \eqref{eq:progressions} one may delete entries without
changing the least common multiple, so that the union of the remaining
classes has least eventual period equal to that least common multiple.
\end{lemma}
\begin{proof}
Delete entries while the least common multiple stays the same. If the
list becomes empty, the union has least period one. Otherwise each
remaining modulus $m_j$ has a prime $p_j$ at which its exponent is
strictly larger than in every other entry. The $p_j$ are distinct.

Let $R>0$ lack some factor of the least common multiple, and choose $i$
with $m_i\nmid R$. Take $z\equiv f_i\pmod{m_i}$. For each $j\ne i$,
the highest digit of $z$ modulo $p_j^{\nu_{p_j}(m_j)}$ remains free,
since $\nu_{p_j}(m_i)<\nu_{p_j}(m_j)$. Avoid the at most one digit
that would make $z+R$ match class $j$ at that prime power. The Chinese
remainder theorem permits these choices simultaneously at arbitrarily
large $z$. The shift also misses class $i$, so $R$ cannot be an eventual
period. Deleting entries only decreases overlap.
\end{proof}

\begin{theorem}[Exact state count]\label{lem:cycle}
With $G(0,k)=1$ and $n,k\ge1$,
\begin{equation}\label{eq:exact}
 D(n,k)=\max_{0\le l\le n-1}\big\{n-l+G(l,k)\big\}.
\end{equation}
Consequently $G(n,k)/n\le D(n,k)\le n+G(n,k)$.
\end{theorem}
\begin{proof}
Discard states lying on no accepting path. The empty language is immediate.
Every strongly connected component containing a cycle is a simple directed
cycle. Indeed, two internal outgoing edges at a vertex would give closed
walks starting with different edges. Repeating each to a common length
produces two choices for each of arbitrarily many blocks. Fixed entrance
and exit paths turn these choices into arbitrarily large ambiguity.
A strongly connected component with internal outdegree one at every vertex
is a cycle.

An accepting path cannot visit two cyclic components. If it did, one could
allocate an arbitrary number of blocks of length the least common multiple
of the two cycle lengths between them, obtaining different exit times from
the first component at a fixed total length. Let $l$ be the sum of all
cycle lengths $m_i$ and $a$ the number of acyclic states, so $a+l\le n$.
An accepting path with no cycle has length less than $a$.
Removing full turns from an accepting path visiting cycle $i$ leaves
a simple path of length $f\le a+m_i-1$. Conversely one can insert any
number of turns there. The progression $f+m_i\Z_{\ge0}$ therefore agrees
with its full residue class from length $a$ on, since $f-m_i<a$.

Choose one such reduced accepting path through each cycle. If $k+1$
of the corresponding classes intersect, adding multiples of their common
period produces arbitrarily large lengths accepted on $k+1$ distinct
paths. This proves \eqref{eq:progressions}. Thus $a$ transient states
and a cycle of length at most $G(l,k)$ suffice. When $l=n$, the initial
state lies on a cycle and no other cycle can be useful, so at most $n$
states suffice. This is covered by the $l=0$ term of \eqref{eq:exact}.

Conversely choose a list attaining $G(l,k)$ and apply
Lemma~\ref{lem:irred}. Use a chain of $a=n-l\ge1$ states, entering
one separate cycle per retained modulus on the $a$th letter. Place one
final state on each cycle to realize the specified class for lengths
at least $a$. At length $a-1$, set the acceptance bit to the opposite
of the union's periodic extension. Earlier states may reject. This
uses at most $n$ states and preserves the ambiguity bound. For an empty
list there is no transition out of the last chain state.
Every complete deterministic automaton has a cycle length divisible
by $G(l,k)$ by the lemma. Its cycle cannot begin by length $a-1$,
as then that length and its shift by the cycle length would agree.
This gives $a+G(l,k)$ states. Finally dropping one modulus if necessary
reduces the budget $n$ to $n-1$ and loses a factor at most $n$.
\end{proof}

\begin{corollary}[Using a list of denominators]\label{lem:preserve}
Suppose $q_i$ are pairwise coprime positive integers and classes modulo
$e_i$ have overlap at most $k$. If $\sum_i q_i e_i\le n-1$ then
$G(n,k)$ and $D(n,k)$ are at least $\prod_iq_i$.
More generally any divisor of $\lcm_i(q_i e_i)$ gives a lower bound.
\end{corollary}
\begin{proof}
Refine each given class to any single class modulo $q_i e_i$.
The overlap cannot increase. Apply \eqref{eq:exact} with $l=n-1$.
This also explains why no coprimality between $q_i$ and $e_j$ is needed.
\end{proof}
\begin{lemma}[Removing the ambiguity cap]\label{lem:cap}
For $n\ge 3$, $G(n,k)=G(n,K)$.
\end{lemma}
\begin{proof}
Split each
$m_i>1$ into the maximal powers of its distinct prime divisors. The sum
does not increase, since $ab\ge a+b$ for integers $a,b\ge2$. Keep just
the largest power of each prime in the list. The least common multiple
is unchanged, and there are at most $h(n)$ entries. This suffices when
$k\ge h(n)$. For $k<h(n)$ no change is needed.
\end{proof}

The next observation is a bounded-overlap version of the density argument
used for disjoint progressions by Petrov~\cite{Petrov}.
\begin{lemma}[Projection]\label{lem:proj}
Suppose a sublist in \eqref{eq:progressions} has factorizations
$m_i=q_i d_i$ such that $\gcd(m_i,m_j)=\gcd(d_i,d_j)$ for $i\ne j$.
Then $\sum_i1/d_i\le k$ on this sublist.
\end{lemma}
\begin{proof}
The generalized Chinese remainder theorem says that a system of
congruences is consistent precisely when each pair of residues agrees
modulo the greatest common divisor of the corresponding moduli. For
sufficiency, choose a congruence with maximal exponent for each prime
and combine the resulting prime powers. Thus every subfamily that
intersects after projection also intersected before it. Average the
overlap of the classes modulo $d_i$ over a common period.
\end{proof}

% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\begin{example}[Why the power relaxation needs a correction]\label{ex:failure}
The disjoint classes $0\bmod 6$ and $1\bmod 8$ have period $24$.
With one initial state and the initial bit chosen as in
Theorem~\ref{lem:cycle} they give $D(15,1)\ge25$. On the other hand,
$\log q\le(2/\ee)\sqrt q$ by differentiation. Applying
Cauchy--Schwarz with the fractional masses as weights gives
\[
 V^+(15,1)\le (2/\ee)\sqrt{15}<\log 25 .
\]
Thus the linear program alone is not an upper bound. A factor of two
in the common divisors of the moduli supplies separation and is also
part of the period. The size of the missing term will be the main
question in Sections~\ref{sec:sharing}--\ref{sec:limit}.
\end{example}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{The two prices and a prime cutoff}\label{sec:dual}
The following standard fact about linear programming will also be useful
when converting fractional choices to actual cycles.

\begin{lemma}[Two fractional groups]\label{lem:round}
In a product of finitely many probability simplices intersected with two
closed half-spaces, a linear objective on a nonempty feasible set has a
maximizer with at most two nonintegral components of the product.
\end{lemma}
\begin{proof}
Take an extreme maximizer. If three groups each have at least two positive
coordinates, within each such group shift mass between two of them. A
nonzero combination of the three shifts preserves both linear forms.
Both signs of a small multiple are feasible, contrary to extremality.
\end{proof}

For $u>0$, $t\ge0$ define
\[
 w_t(u)=\min_{d\in\N}(ud+t/d),\qquad
 d_t(u)=\min\{d\in\N:d(d+1)\ge t/u\}.
\]
Comparing successive costs shows that $d_t(u)$ is the smaller minimizer
in case of a tie. Every minimizer satisfies
\begin{equation}\label{eq:bounds}
 |d-\sqrt{t/u}|\le1,\qquad
 \tfrac12(u+\sqrt{tu})\le w_t(u)\le u+2\sqrt{tu}.
\end{equation}
The lower estimate uses both $ud\ge u$ and the arithmetic--geometric
mean inequality. For the upper estimate take $d=\lfloor\sqrt{t/u}\rfloor+1$.
In particular $w_t$ is increasing, and
\begin{equation}\label{eq:dilate}
 w_t(cu)\ge \tfrac14\sqrt c\,w_t(u)\quad(c\ge1).
\end{equation}

\begin{lemma}[Cutoff and scale]\label{lem:cut}
For either relaxation, denoted by $W$, there are prices $\lambda>0$,
$\mu=\lambda t\ge0$ such that
\begin{equation}\label{eq:dual}
 W=\lambda(n+tK)+\sum_{p\le n}\sigma_p,\qquad
 \sigma_p=\max_{q}\pos{\log q-\lambda w_t(q)} ,
\end{equation}
where $q$ ranges over allowed powers of $p$. For sufficiently large $n$
there is a unique $x> \ee^3$ with $\lambda w_t(x)=\log x$.
Writing $s=t/x$, $A=1+\sqrt{s}$ and
$\theta(z)=\sum_{p\le z}\log p$, one has
\begin{align}
 x&\asymp Z,\quad
 W=\theta(x)+O(\sqrt{x}),\quad
 V=\theta(x)+O(\log x)\ \text{if }W=V,\label{eq:cut}\\
 n&\asymp A x^2/\log x,\qquad K\asymp x/(A\log x).
 \label{eq:scale}
\end{align}
Every positive-mass nonzero option at a primal optimum has $q\le x$ and
$d$ minimizing $qd+t/d$. Every prime in $(\ee^3,x)$ has total nonzero
mass one.
\end{lemma}
\begin{proof}
First $V\gg Z$. Take the $m$ primes at most $cZ$, each with denominator
$\lceil m/K\rceil$. Their state cost is
$O(c^2Z^2/\log Z+c^3 Z^3/(K\log^2 Z))$, at most $n$ for a sufficiently
small absolute $c>0$, since $K\le h(n)$ and $\log Z\asymp\log n$.
The prime number theorem gives the claim. For the reverse inequality
discard at most two fractional groups by Lemma~\ref{lem:round}, losing
at most $2\log n$. For the $m$ integral nonzero groups, Cauchy--Schwarz
and the prime number theorem give
\[
 m^{3/2}\sqrt{\log(2m)}\ll\sum_i\sqrt{q_i}\le\sqrt{nK}.
\]
Thus $m=O(Z/\log n)$, by treating $m<n^{1/4}$ separately. Hence
$V^+=O(Z)$.

Finite linear programming duality gives prices $\lambda,\mu\ge0$ for
the two constraints, with the residual value in each group equal to
the maximum of $0$ and $\log q-\lambda qd-\mu/d$ over its options.
If $\lambda=0$, taking every prime with $d=n$ respects the density
constraint and gives the dual lower bound $\theta(n)$, contradicting
$W=O(Z)$. Put $t=\mu/\lambda$. If $t\ge n^2/4$, each minimizing
$d$ in $[1,n]$ has $d\ge n/(4\sqrt q)$ by comparing consecutive costs.
Complementary slackness would then force each used option to cost at
least $n/4$ states, giving $W\le4\log n$. Thus $t<n^2/4$, so the
unrestricted minimum in $w_t(q)$ is available, proving \eqref{eq:dual}.

On a linear piece of $w_t(u)$, its logarithmic derivative with respect
to $u$ is $ud^2/(ud^2+t)\ge1/3$, using $t\le ud(d+1)$. Accordingly
$w_t(u)/\log u$ is strictly increasing on $(\ee^3,\infty)$, including
across breakpoints by continuity. Some used $q>\ee^3$ has nonnegative
surplus since $W\gg Z$. The crossing must be below $n$, since selecting
all primes strictly between $\ee^3$ and $n$ would violate the state
constraint. Complementary slackness gives the asserted cutoff rules.

The elementary bound
$\sum_{a\ge2}\theta(x^{1/a})=O(\sqrt{x})$
follows from $\theta(y)=O(y)$ and $O(\log x)$ nonempty terms. This
and the cutoff rules imply \eqref{eq:cut} by the prime number theorem.
In particular a power optimum loses $O(\sqrt Z)$ if all its higher
powers are discarded. This proves \eqref{eq:vv}.

Since $\lambda>0$, the state budget is tight. Each used option has
$qd=O(Ax)$, and all primes in $(x/2,x)$ use $q=p$ and $d\asymp A$.
This gives the estimate for $n$. Every used denominator is
$\gg A$, with $d\asymp A$ on the same interval. The estimate for $K$
follows if $t>0$ by tightness. When $t=0$, we have $A=1$ and
$K\le h(n)=O(x/\log x)$, which supplies the missing direction.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{An upper bound from overlapping supports}\label{sec:color}
Fix dual data for $W=V^+$ as in Lemma~\ref{lem:cut}. The difficulty
with applying Lemma~\ref{lem:proj} to every prime at once is that a prime
can occur in many moduli. We separate moduli containing several remaining
primes from those containing just one. The former have a large enough
product to compensate for projecting only a fraction of them at a time.

\begin{proposition}\label{prop:upper}
We have $\log G(n,k)\le V^++O(\sqrt x)$. When $A=o(\sqrt x)$ the
error on the right is $o(\sqrt x)$.
\end{proposition}
\begin{proof}
Take an optimizing list of overlap at most $K$ by Lemma~\ref{lem:cap}.
Write $L=\log G(n,k)$, and let $q(p)$ be the highest power of $p$
in the least common multiple. Fix $0<\epsilon,\delta<1/2$ and set
$T=\epsilon\sqrt x$. We will let $n$ grow with these parameters fixed.
The primes $p\le T$ contribute at most $\pi(T)\log n=O(\epsilon\sqrt x)$
to $L$, with an absolute constant for sufficiently large $n$.

For each prime $p>T$ present, choose a modulus divisible by $q(p)$
as its representative. Keep just these moduli, without duplicating
indices. There are at most $L/\log T$ of them. Each contains at most
$h=8$ distinct primes above $T$, since $T^8>n$ for all sufficiently
large $n$ by \eqref{eq:cut}. Define
\[
 M=(8h)^2,\qquad U=\frac{\delta T}{4hM}.
\]
Mark every prime above $T$ occurring in more than $U$ representatives.
Their total contribution is at most
\begin{equation}\label{eq:high}
 \frac{hL}{U\log T}\log n=O_{\epsilon,\delta}(L/\sqrt x).
\end{equation}
The remaining primes above $T$ will be called active. Discard representatives
that represent no active prime. In each surviving modulus $m_i$ write
$m_i=Q_i d_i$ with $Q_i$ its full active part. A singleton contains
one distinct active prime, a multiple contains at least two. Distinct
singletons have different active primes, since each must represent its
only active prime. Call a singleton isolated if its prime occurs in no
multiple.

Join two multiples when they share an active prime. This graph has maximum
degree at most $hU$, so greedy coloring uses at most
$B=\lceil hU\rceil+1$ colors. All singletons form one family with disjoint
active supports. Each color class together with the isolated singletons
also has disjoint active supports. Apply Lemma~\ref{lem:proj} to each
of these families. Give weight $1-\delta$ to the singleton family and
$\delta/B$ to each family from a color class, including empty colors.
Thus
\begin{equation}\label{eq:frac}
 \sum_i\frac{\gamma_i}{d_i}\le K,\qquad
 \gamma_i=
 \begin{cases}
  1&\text{isolated singleton},\\
  1-\delta&\text{other singleton},\\
  \delta/B&\text{multiple}.
 \end{cases}
\end{equation}
Together with the state budget this gives
\begin{equation}\label{eq:payment}
 \sum_i P_i\le\lambda(n+tK),\qquad
 P_i=\lambda(m_i+t\gamma_i/d_i).
\end{equation}

For an active $p$, put $q=q(p)$ and
$R_p=\min\{\log q,\lambda w_t(q)\}$. Then
$\log q\le \sigma_p+R_p$. Assign $R_p$ to its representative, with one
exception. If the representative is a nonisolated singleton and $q=p$,
assign $R_p$ to any multiple containing $p$. In every case the recipient
contains the entire power $q$.
\begin{itemize}
\item An isolated singleton satisfies $P_i\ge\lambda w_t(q)\ge R_p$.
\item In a multiple, $Q_i/q\ge T$ for any assigned power $q$. Set
$b=\lceil B/\delta\rceil$, so $b\le T/M$ for large $n$. Using the
integer denominator $bd_i$, we obtain
\[
 P_i\ge\lambda w_t(Q_i/b)\ge 2h\lambda w_t(q)
\]
by \eqref{eq:dilate}. There are at most $h$ assignments to this modulus.
\item A nonisolated singleton retaining an assignment has $q\ge p^2$ and
$P_i\ge(1-\delta)\lambda w_t(q)$. If $p\ge 64\sqrt x$, this is at
least $8\log x$ by \eqref{eq:dilate}, more than $\log n$ for large
$n$. For smaller $p$ its possible deficit is at most $\delta\log n$.
Summed over these primes the deficit is $O(\delta\sqrt x)$.
\end{itemize}
By \eqref{eq:dual} and \eqref{eq:payment},
\begin{equation}\label{eq:absorb}
 L\le V^++O((\epsilon+\delta)\sqrt x)
                 +O_{\epsilon,\delta}(L/\sqrt x).
\end{equation}
Taking $\epsilon=\delta=1/4$ and absorbing the last term first gives
$L=O(x)$ and then the first assertion.

For the sharper assertion we count only representatives incident to a
different prime above $T$ from a prime they represent. Fix $0<\eta<1$.
The number of representatives that can be assigned a represented prime
at most $\eta x$ is at most $\pi(\eta x)$. All others containing two
distinct primes above $T$ have state cost at least $\eta x T$. Their
number is at most
\[
 \frac{n}{\eta x T}=O_{\epsilon,\eta}(A\sqrt x/\log x).
\]
Representatives containing only one prime above $T$ contribute at most
one incidence per marked prime. Hence the number of marked primes is
at most $h(\pi(\eta x)+n/(\eta xT))/(U-1)$. When $A=o(\sqrt x)$,
first letting $x\to\infty$ and then $\eta\downarrow0$ shows that the
marked contribution is $o_{\epsilon,\delta}(\sqrt x)$. Use this in
place of \eqref{eq:high} and let $\epsilon,\delta\downarrow0$ in
\eqref{eq:absorb}.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Realizing the prime powers}\label{sec:pack}
For an accurate converse one must simultaneously control the rounding
of the denominators, the overlap, and the least period of the union.
Corollary~\ref{lem:preserve} takes care of the last issue.

\begin{lemma}[Grouping]\label{lem:group}
Let $b$ be a positive integer and let $m$ positive integers $r_i\le n$
satisfy $\sum_i1/r_i\le bK$. After deleting at most
$m(1+\log n)/(bK)$ indices, there are $r_i'\le r_i$ among the original
values and congruence classes modulo $br_i'$ of overlap at most $K$.
\end{lemma}
\begin{proof}
Sort the $r_i$ in nondecreasing order. Form a group of $r$ consecutive
indices where $r$ is the first $r_i$ still available. Repeat, permitting
a shorter final group. In each group set $r_i'=r$. A full group with
first and last values $r$ and $r'$ contributes at least $r/r'$ to
$\sum_i1/r_i$, losing at most $1-r/r'\le\log(r'/r)$ from one.
The losses sum to at most $\log n$ by the ordering. Including a last
partial group, the number $J$ of groups is at most $bK+\log n+1$.
If $J>bK$, discard the $J-bK$ smallest groups by cardinality. This
removes at most $(J-bK)m/J\le m(1+\log n)/(bK)$ indices.

Take $K$ copies of the $b$ classes modulo $b$. Assign each surviving group
to a different copy of a class, and give its members distinct refinements
modulo $br$. For a fixed integer at most one member in each of the $K$
copies can match.
\end{proof}

\begin{proposition}[Rounding the multipliers]\label{prop:pack}
For either choice of $H$, $H\ge V^+-O(x^{1/3}\log^2 x)$ with $x$ from
Lemma~\ref{lem:cut} for $V^+$.
\end{proposition}
\begin{proof}
Set $R=\lceil x^{1/3}\rceil$ and $b=\max\{1,\lfloor A/R\rfloor\}$.
Allow all positive integer multiples of $b$ as denominators.

For each used $d$, choose the neighboring allowed values $a\le d\le c$.
If $b>1$, then $d/b\gg R$ by \eqref{eq:bounds}. For $b=1$ each
$d$ is already allowed. Thus $c-a=O(d/R)$, taking $a=c=d$ whenever
possible.
Randomly replace $d$ by $e\in\{a,c\}$ with $\mathbb E(1/e)=1/d$. Then
\begin{equation}\label{eq:harmonic}
 \mathbb E(e)-d=\frac{(d-a)(c-d)}{d}=O(d/R^2).
\end{equation}
Indeed, for $a<c$ the mass on $a$ is $a(c-d)/(d(c-a))$.
The density cost is unchanged, and the state cost increases by a relative
$O(R^{-2})$. Transfer a fraction $C/R^2$ of all nonzero mass to the zero
option for a sufficiently large constant $C$. The resulting costs are
at most $n-1$ and $K$, since $n/R^2\to\infty$. The value loss is
$O(x/R^2)$.

Maximize over just the rounded options and the zero option with these
new budgets. Apply Lemma~\ref{lem:round} and discard the at most two
fractional groups, at cost $O(\log x)$. There are $m\le\pi(x)$
remaining indices with integer denominators $br_i$, so by
\eqref{eq:scale},
\[
  \frac{m}{bK}=O(A/b)=O(R).
\]
Apply Lemma~\ref{lem:group}, losing $O(R\log^2 x)$ in value. The state
cost can only decrease. Corollary~\ref{lem:preserve} finishes the proof.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:comp}]
Combine Theorem~\ref{lem:cycle} and Lemma~\ref{lem:cut} with
Propositions~\ref{prop:upper} and~\ref{prop:pack}. Passing from $G$
to $n+G$ increases its logarithm by at most $\log(n+1)$.
Finally, \eqref{eq:scale} and $x\asymp Z$ give
\[
 \frac{A}{\sqrt x}\asymp
 \frac{\sqrt x}{K\log x}\asymp
 \left(\frac{n}{K^5\log^4 n}\right)^{1/6}.
\]
As $h(n)\sim2\sqrt{n/\log n}$, the stated growth condition is equivalent
to $A=o(\sqrt x)$.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{The transition as ambiguity increases}\label{sec:phase}
Put $X=\sqrt{n\log n}$ and $M_n=X/\log X$.
For $s\ge0$ set
\begin{equation}\label{eq:ab}
 a(s)=\int_0^1 u d_s(u)\dd u,\qquad
 b(s)=\int_0^1\frac{\dd u}{d_s(u)},\qquad
 c(s)=(2a(s))^{-1/2},\quad \rho(s)=c(s)b(s).
\end{equation}
These integrals retain the integer in the definition of $d_s$. Replacing
it by a real minimizer changes the leading answer in the transition range.

\begin{theorem}[Leading terms]\label{thm:leading}
The function $\rho(s)$ decreases continuously from $1$ to $0$ as $s$
increases from $0$ to infinity. Define $C(\rho(s))=c(s)$, $C(0)=0$,
and $C(r)=1$ for $r\ge1$. Then
\begin{align}
 \frac{k}{M_n}\longrightarrow0
 &\quad\Longrightarrow\quad
 H\sim\left(\frac{nk}{4}\log^2(nk)\right)^{1/3},\label{eq:low}\\
 \frac{k}{M_n}\longrightarrow r\in(0,\infty]
 &\quad\Longrightarrow\quad H\sim C(r)X .
 \label{eq:critical}
\end{align}
Here and below $C(\infty)=1$.
\end{theorem}

\begin{proof}
For $j\ge1$ let $z_j=\min\{1,s/[j(j+1)]\}$. The event $d_s(u)>j$
has length $z_j$ and is an initial interval, up to endpoints. Telescoping
gives
\begin{equation}\label{eq:series}
 2a(s)=1+\sum_{j\ge1}z_j^2,\qquad
 b(s)=1-\sum_{j\ge1}\frac{z_j}{j(j+1)}.
\end{equation}
On every bounded interval in $s$ the sums converge uniformly. The first
is strictly increasing and the second strictly decreasing by the
unsaturated terms. As $s\to\infty$,
\begin{equation}\label{eq:alarge}
 a(s)\sim\tfrac23\sqrt{s},\qquad b(s)\sim\tfrac{2}{3\sqrt{s}}
\end{equation}
by \eqref{eq:bounds}. This proves the assertions about $\rho$.

Take dual data for either relaxation. On any sequence with $s\to s_0$
in $[0,\infty]$, we claim
\begin{equation}\label{eq:budgets}
 n\sim \frac{x^2}{\log x}a(s),\qquad
 K\sim \frac{x}{\log x}b(s).
\end{equation}
Indeed, outside primes $p\le\sqrt x$ and a possible boundary prime, all
primes up to $x$ appear at full mass with $q=p$. Each group costs at most
$O(Ax)$ and $O(1/A)$ respectively. The exceptional groups are negligible
on the scales of \eqref{eq:scale}. On $u=p/x$ in $[\eta,1]$ for fixed
$\eta>0$, the prime number theorem gives the uniform limiting measure
$\dd u$ after scaling counts by $(\log x)/x$. For finite $s_0$,
$d_s(u)$ is eventually constant locally away from the finitely many ties
in this interval. Neighborhoods of these ties can have arbitrarily small
limiting measure. For $s_0=\infty$, the normalized costs $u d_s(u)/A$
and $A/d_s(u)$ both converge uniformly there to $\sqrt{u}$, even for
either tie choice. The omitted interval $u<\eta$ contributes $O(\eta)$
to the normalized sums as $\eta\downarrow0$. Complementary slackness
proves \eqref{eq:budgets} if $t>0$. If $t=0$, the first relation gives
$x\sim X$, and the used density is asymptotic to $M_n\sim h(n)$, so
$K$ is squeezed between asymptotically equal quantities.

For finite $s_0$, the first relation in \eqref{eq:budgets} gives
$x/X\to c(s_0)$, and the second gives $K/M_n\to\rho(s_0)$.
If $s_0=\infty$, then $x/X\to0$ by \eqref{eq:scale} and $K/M_n\to0$.
Since $h(n)\sim M_n$, this determines every subsequential limit of
$s$ from the limit of $k/M_n$. In the last case $K=k$ eventually and
$n k\sim4x^3/(9\log^2 x)$, which inverts to \eqref{eq:low}.
Finally $H\sim x$ for either choice of dual data by
Theorem~\ref{thm:comp} and Lemma~\ref{lem:cut}.
\end{proof}

\begin{corollary}[Integer transitions]\label{cor:arcs}
For an integer $j\ge0$ write $l=j+1$ and
$\kappa_j=\sum_{i>j}1/(i^2(i+1)^2)$. When
$j(j+1)\le s\le (j+1)(j+2)$, one has
\begin{equation}\label{eq:arcs}
 c=(l+\kappa_j s^2)^{-1/2},\qquad
 r=c(1/l-\kappa_j s),\qquad
 (c/l-r)^2=\kappa_j(1-lc^2),
\end{equation}
where $r=\rho(s)$, $c=C(r)$. The function $C$ is strictly concave on
$(0,1)$ and continuously differentiable there. Its second derivative
jumps at every interior junction.
\end{corollary}
\begin{proof}
Separate the first $j$ terms in \eqref{eq:series}. Within each open arc,
\[
 C'(r)=\frac{s}{l+s/l},\qquad
 C''(r)=-\frac{l}{\kappa_j c^3(l+s/l)^3}.
\]
At $s=j(j+1)$ with $j\ge1$, $l+s/l=2j+1$ on both sides. The first
derivatives agree, while $l/\kappa_j$ strictly increases on passing to
the next index. Only finitely many junctions occur in any compact
subinterval of $(0,1)$.
\end{proof}

\section{The contribution of prime squares}\label{sec:squares}
Define
\begin{equation}\label{eq:Phi}
 \Phi(s)=\int_0^1\left(1-2\frac{w_s(z^2)}{w_s(1)}\right)_+\dd z
 \quad(0\le s<\infty),\qquad \Phi(\infty)=\tfrac14 ,
\end{equation}
with $w_s(0)$ interpreted by continuity. For a sequence with
$k/M_n\to r\in[0,\infty]$, let $s_r$ solve $\rho(s_r)=r$ in the
interior, with $s_0=\infty$ and $s_r=0$ for $r\ge1$.

\begin{theorem}[Correction to the prime relaxation]\label{thm:square}
If $k/M_n\to r$, then
\[
 V^+-V=(\Phi(s_r)+o(1))\sqrt V .
\]
Consequently, if also $k/(n^{1/5}(\log n)^{-4/5})\to\infty$, then
\begin{equation}\label{eq:second}
 H= V + \big(\Phi(s_r)+o(1)\big)\sqrt V .
\end{equation}
For all other sequences with the same limiting $r$, the right side
gives a lower estimate up to $o(\sqrt V)$.
\end{theorem}
\begin{proof}
At any dual prices from Lemma~\ref{lem:cut}, let $E$ be the increase
in the dual objective from permitting all powers in the maxima
$\sigma_p$. Evaluating both dual problems at the two optima shows that
$V^+-V$ lies between $E$ at a power optimum and $E$ at a prime optimum.
For both, $x\sim V$ and $s\to s_r$ by the proof of
Theorem~\ref{thm:leading}.

Primes $p\le x^{1/3}$ contribute $O(x^{1/3})$ to $E$. Higher powers
above $x$ give no surplus, so the remaining change comes only from
squares, with $x^{1/3}<p\le\sqrt x$. At such primes the increase is
\[
 \pos{\log p-\lambda w_t(p^2)+\lambda w_t(p)}.
\]
By \eqref{eq:dilate}, $\lambda w_t(p)=O(x^{-1/4}\log x)$ uniformly
there. Also $w_t(p^2)/w_t(x)=w_s((p/\sqrt{x})^2)/w_s(1)$.
On $\eta\sqrt x\le p\le\sqrt x$ the term divided by $\log x$
converges uniformly to
$(1/2-w_{s_r}(z^2)/w_{s_r}(1))_+$ at $z=p/\sqrt x$. At infinity
interpret the ratio as $z$, using
$2\sqrt{su}\le w_s(u)\le u+2\sqrt{su}$. By the prime number theorem
the scaled counting measure $(\log x)/\sqrt x$ times the prime count
converges to $2\dd z$. The omitted primes contribute
$O(\eta\sqrt x)$ for each fixed $\eta>0$ as $x\to\infty$.
Letting $\eta\downarrow0$ yields the same limit for both prices.
The rest follows from Theorem~\ref{thm:comp}.
\end{proof}

At saturation, $\Phi(0)=\int_0^{1/\sqrt2}(1-2z^2)\dd z=\sqrt2/3$,
as in the leading correction for Landau's function~\cite[Theorem 1.5]{DN}.
At the opposite end $\int_0^{1/2}(1-2z)\dd z=1/4$.
Theorem~\ref{thm:square} gives the latter coefficient for the actual
automata when $k/M_n\to0$ and $k/\kappa_n\to\infty$. For fixed $k$
the high-incidence term in \eqref{eq:high} has the same scale as this
correction. We next show that it changes the coefficient.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{How often can a prime be shared?}\label{sec:sharing}

In the regime of small ambiguity a prime can serve two purposes. It may
divide many denominators used to separate progressions, and an additional
power of it may enlarge the period. We bound the total contribution of
such extra factors. We continue to use $x,t,A,\lambda$ from a power
optimum. Write $L=\log G(n,k)$, $P=\sqrt x$, $\ell=\log x$ and
$m=x/\ell$. The symbols $P$ and $m$ in this section denote scales,
not necessarily integers.

\begin{theorem}[Cost of sharing]\label{thm:shared-upper}
If $s=t/x\to\infty$, then
\[
 L\le V^+ +(1+o(1))P .
\]
\end{theorem}

\begin{proof}
The proof has three steps. We first charge all but one power at each
frequently occurring prime by the argument of
Proposition~\ref{prop:upper}. We then use near equality to locate most
of the density. Finally, a second projection bounds the total size of
the frequently occurring primes.

\paragraph{Retaining repeated powers.}
Fix $0<\epsilon,\delta<1/2$ and keep the representative list,
$T=\epsilon P$, $U$ and $h$ of Proposition~\ref{prop:upper}, before
any representatives are discarded. Write $\mathcal H$ for the primes
above $T$ occurring in more than $U$ representatives, and $\mathcal B$
for those whose \emph{squares} occur in more than $U$ representatives.
We know $L=O(x)$, so the list has $O(m)$ members and
$|\mathcal H|=O_{\epsilon,\delta}(P/\ell)$. In fact
\begin{equation}\label{eq:square-heavy}
 |\mathcal B|=o_{\epsilon,\delta}(P/\ell).
\end{equation}
To see this, a prime occurs in at most one modulus as the prime whose
representative was chosen for it. Count the other incidences of squares.
For fixed $\eta>0$, at most $\pi(\eta x)$ representatives represent a
prime at most $\eta x$. Each remaining incidence of $p^2$ with a modulus
representing another prime costs at least $T^2\eta x$ states at that
modulus. Hence
\[
 (U-1)|\mathcal B|\le h\left(\pi(\eta x)+\frac{n}{T^2\eta x}\right).
\]
By \eqref{eq:scale}, $A=O(x/\ell)$ and $n=O(x^3/\ell^2)$. Divide
by $m$, let $n\to\infty$ and then let $\eta\downarrow0$ to get
\eqref{eq:square-heavy}.

Ignore primes at most $T$ and those in $\mathcal B$, at total cost
$O(\epsilon P)+o_{\epsilon,\delta}(P)$ in $L$. For other primes let
$\beta_p=1$ on $\mathcal H$ and $\beta_p=0$ elsewhere. In each modulus
$m_i$ form $Q_i$ by keeping
\[
  (\nu_p(m_i)-\beta_p)_+
\]
copies of each nonignored prime $p$, where $\nu_p$ denotes its exponent.
Put $d_i=m_i/Q_i$. The power to be represented at $p$ is now
$q(p)/p^{\beta_p}$. Drop trivial powers and all representatives no longer
needed. Each prime occurs in at most $U$ of the $Q_i$. Disjoint supports
of the $Q_i$ still imply the gcd condition in Lemma~\ref{lem:proj}.
Indeed, for each nonignored prime the smaller of its two exponents then
does not exceed $\beta_p$, so taking the gcd is unaffected by truncation.

Use \eqref{eq:frac} and \eqref{eq:payment} with these new $Q_i$,
defining singletons and multiples from their supports. The same assignment
of the $R_p$ works with the reduced powers in place of $q(p)$. It gives
\begin{equation}\label{eq:h-parts}
 L\le V^++\sum_{p\in\mathcal H}\log p
      +O((\epsilon+\delta)P)+o_{\epsilon,\delta}(P).
\end{equation}
Here and in what follows the coefficient of $(\epsilon+\delta)P$ is
absolute. The sum in \eqref{eq:h-parts} is $O_{\epsilon,\delta}(P)$
by the cardinality bound.

\paragraph{Stability of the density estimate.}
We detail the precision needed from near equality. With $P_i$ as in
\eqref{eq:payment}, put $R_i^*=\sum R_p$ over powers assigned to $i$,
and $E_i=(P_i-R_i^*)_+$. The total negative part of $P_i-R_i^*$ is
$O(\delta P)$ by the singleton estimate. Keeping the unused density
and the positive parts in the preceding proof gives
\begin{equation}\label{eq:stability}
 \lambda t\left(K-\sum_i\gamma_i/d_i\right)+\sum_i E_i
       =O_{\epsilon,\delta}(P).
\end{equation}
Indeed these quantities can be added to the left side of
\eqref{eq:h-parts}, and Proposition~\ref{prop:pack} gives
$L\ge V^+-o(P)$. Both terms are nonnegative.

By our choice $M=(8h)^2$ in the definition of $U$, for
a multiple $P_i\ge2 R_i^*$, so the sum of $P_i$ over multiples is
$O_{\epsilon,\delta}(P)$. Nonisolated singletons assigned no power
have the same bound. Any remaining singleton whose assigned power has
exponent at least two has $p\le64P$ or $P_i\ge 2\log n$ for large $n$,
by \eqref{eq:dilate}. The former contribute
$O(\pi(64P)\log n+\sum E_i)=O_{\epsilon,\delta}(P)$, and in the
latter case $P_i\le 2E_i$. Thus all these rows together have total
price $O_{\epsilon,\delta}(P)$. Their number is $o_{\epsilon,\delta}(m)$
as well. Indeed, every retained modulus represents at least one reduced
prime power above $T$ and
\[
 P_i\ge2\lambda\sqrt{t\gamma_i Q_i}
       \gg_{\epsilon,\delta} x^{-1/4}\ell.
\]
For this last bound use $Q_i\ge T$, $\gamma_i\ge1/2$ on singletons,
$Q_i\ge T^2$, $\gamma_i\gg_{\epsilon,\delta}1/T$ on multiples, and
$\lambda\sqrt{t}\sim\ell/(2P)$ when $s\to\infty$.

Consider the isolated singletons with reduced power $p$ to exponent one.
Those with $p\in\mathcal H$ have total price $O_{\epsilon,\delta}(P)$
by their number and \eqref{eq:stability}. All others have
$m_i=p d_i$. For a fixed $0<\eta<1/4$ retain only
\begin{equation}\label{eq:typical}
 \eta x\le p\le 2x,\qquad
 \tfrac12\sqrt{t/p}\le d_i\le 2\sqrt{t/p}.
\end{equation}
Call this set of rows $I$. We claim
\begin{align}
 |I|&\le(1+o(1))m,\quad
 \#\{\text{original representatives outside } I\}
             \le O(\eta m)+o_{\epsilon,\delta,\eta}(m),\label{eq:n-normal}\\
 \sum_{i\in I}1/d_i&\ge K\left(1-O(\eta^{3/2})
                        -o_{\epsilon,\delta,\eta}(1)\right).
 \label{eq:d-normal}
\end{align}
To verify these estimates, $p<\eta x$ accounts for at most $\pi(\eta x)$
rows and has total assigned value
$\sum R_p\le\pi(\eta x)\lambda w_t(\eta x)=O(\eta^{3/2}x)$.
For each fixed $\xi>0$, primes $p\ge(1+\xi)x$ have
$\lambda w_t(p)-\log p\gg_\xi\ell$, by monotonicity of
$w_t(p)/\log p$ and $w_t((1+\xi)x)/w_t(x)\to\sqrt{1+\xi}$.
They therefore account for only $O_{\epsilon,\delta,\xi}(P/\ell)$
rows and $O_{\epsilon,\delta,\xi}(P)$ total price. This also proves
the first bound in \eqref{eq:n-normal} by letting $\xi\downarrow0$.
In the indicated prime range, a failure of the denominator condition
in \eqref{eq:typical} costs $\gg_\eta\ell$ in $E_i$, since for
$y=d_i/\sqrt{t/p}$ one has
\[
 pd_i+t/d_i=\sqrt{tp}(y+1/y),\qquad
 w_t(p)\le2\sqrt{tp}+p .
\]
Rows removed before assigning prices could only have represented
primes in $\mathcal H$. This proves the counting bounds.
For the density bound use \eqref{eq:stability},
$\lambda tK\asymp x$, and $\lambda t\gamma_i/d_i\le P_i$ on
all omitted priced rows. The constants multiplying the displayed powers
of $\eta$ are absolute.

\paragraph{Projecting a shared prime.}
For $i\in I$, \eqref{eq:typical} gives
$d_i\le 2A/\sqrt\eta=o(T^2)$. Each such $d_i$ is divisible by at most
one prime in $\mathcal H$, and then only once. Write
$I_p=\{i\in I:p\mid d_i\}$ for $p\in\mathcal H$. These sets are disjoint.
After removing the private prime from each row of $I$, for any nonempty
$I_p$ we may either keep its rows as they stand or keep only one row,
projecting out $p$ as well. These choices can be made independently,
since the extra primes removed are now private to the selected rows.
Lemma~\ref{lem:proj} yields
\begin{align*}
 K-\sum_{i\in I}d_i^{-1}
 &\ge \sum_{\substack{p\in\mathcal H\\I_p\ne\varnothing}}
 \left(p\max_{i\in I_p}d_i^{-1}-\sum_{i\in I_p}d_i^{-1}\right)_+\\
 &\ge \frac{\sqrt\eta}{2A}
      \sum_{\substack{p\in\mathcal H\\I_p\ne\varnothing}}(p-|I_p|)_+.
\end{align*}
By \eqref{eq:n-normal}, \eqref{eq:d-normal} and $AK\asymp m$, this gives
\[
 \sum_{\substack{p\in\mathcal H\\I_p\ne\varnothing}}p
     \le (1+O(\eta)+o_{\epsilon,\delta,\eta}(1))m .
\]
A set of distinct primes of sum at most $Y$ has logarithmic product
at most $(1+o(1))\sqrt{Y\log Y}$. For example, use the monotonicity of
$(\log u)/u$ for $u>\ee$ with cutoff $\sqrt{Y\log Y}$ and the prime
number theorem, adding $O(1)$ for the prime $2$. Hence the last
display bounds the corresponding log product by
$(1+O(\eta)+o_{\epsilon,\delta,\eta}(1))P$.

Primes in $\mathcal H$ with $I_p=\varnothing$ use more than $U$
incidences outside $I$. By \eqref{eq:n-normal} their total log product
is $O_{\epsilon,\delta}(\eta P)+o_{\epsilon,\delta,\eta}(P)$.
First let $\eta\downarrow0$ after taking the limit superior in $n$.
Then let $\epsilon,\delta\downarrow0$ in \eqref{eq:h-parts}.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Attaining the extra term at small ambiguity}\label{sec:sparse}

The preceding upper bound allows one more power of each prime up to
about $\sqrt x$. Can all those powers coexist? The following theorem
answers this question when $k$ grows sufficiently slowly, in particular
for every fixed positive $k$.
\begin{theorem}[Small ambiguity]\label{thm:forth}
If $k=o(n^{1/5}(\log n)^{-4/5})$, then
\begin{equation}\label{eq:five}
 H=V^++(1+o(1))\sqrt V
   = V+\left(\tfrac54+o(1)\right)\sqrt V .
\end{equation}
\end{theorem}

We give details of the construction. The precision in this result is
relative to the finite prime optimum $V$. Replacing that optimum by a
first-order asymptotic would obscure the entire correction.

\subsection{Two scales of primes}
In this section use the cutoff $x$ of the prime optimum $V$ and let
\[
 P=\sqrt x,\quad \ell=\log x,\quad m=x/\ell,\quad
 S=\sum_{p\le x}\sqrt p,\quad T_0=S/k,\quad
 D_0=T_0/P,\quad B_0=D_0/P.
\]
By \eqref{eq:budgets} and the prime number theorem,
$D_0\sim 2x/(3k\ell)$, $B_0\to\infty$, $K=k$ and
\begin{equation}\label{eq:base}
 V=\theta(x)+O(\ell),\quad S\le\sqrt{nk}+O(P),\quad
 T_0^2 k\le n(1+O(\ell/x)).
\end{equation}
Indeed Cauchy--Schwarz bounds the sum of the square roots of the selected
primes counted with their fractional masses by $\sqrt{nk}$. Only a
possible boundary prime and primes at most $\ee^3$ need to be added.
For an item of value $\log q$, with $q$ a prime or prime square, the
desired denominator will be $T_0/\sqrt q$.

We use a consequence of the prime number theorem in almost all short
intervals. We state the needed form to clarify how little uniformity is
required.
\begin{lemma}[Partition estimate]\label{lem:bins}
Fix $0<a<b$. For a partition of $[aY,bY]$ into $O(Y^{3/5})$
intervals $J$, with endpoints assigned consistently, one has
\begin{equation}\label{eq:partition}
 \sum_J\left|\#\{p\in J\}-\frac{|J|}{\log Y}\right|=o(Y/\log Y).
\end{equation}
The same holds for disjoint intervals in this range and, with the
appropriate integral, for counts weighted by a fixed continuous function
of $p/Y$.
\end{lemma}
\begin{proof}
For $y$ in this range outside a set of measure $o(Y)$, the number of
primes in $(y,y+y^{3/8}]$ is $(1+o(1))y^{3/8}/\log Y$.
This follows from the prime number theorem in almost all short
intervals~\cite[Theorem 1.1(ii) and the discussion after Table 1]{GT}.
In passing from the von Mangoldt sum to the prime count, the higher powers
contribute $O(\log^2 Y)$ on each such interval. For each exponent at
least two the spacing of consecutive powers there is $\gg\sqrt Y$.

For each $J$ integrate this count divided by $y^{3/8}$ over good
starting points with the short interval inside $J$. Each prime in $J$
contributes at most $1+o(1)$, since $y/p=1+O(Y^{-5/8})$ whenever it
contributes. The total length removed at right endpoints is
$O(Y^{3/5+3/8})=o(Y)$. Thus the sum of the deficits in
\eqref{eq:partition} is $o(Y/\log Y)$. The ordinary prime number
theorem on the entire range gives the same estimate for the surpluses.
Extra intervals may be added to fill gaps. For the weighted assertion
approximate the weight uniformly by a step function, splitting at its
fixed breakpoints, and then let the approximation error tend to zero.
\end{proof}

\begin{lemma}[Assignment of primes]\label{lem:reflect}
Fix a sufficiently small $0<\varepsilon<1/10$. For all sufficiently
large $n$ one can choose a set $\mathcal P$ of primes $p$ with
$v_p=p^2/x\in[\varepsilon^2,1-\varepsilon]$, integers $b_p$ and
disjoint sets $J_p$ of $p-1$ primes $q$ each, with the following
properties.
\begin{enumerate}
\item The omitted primes have
$\sum_{p\le P,\ p\notin\mathcal P}\log p\le O(\varepsilon P)+o_\varepsilon(P)$
with an absolute constant in the first term.
\item There is a power of two $b_0\to\infty$ with $b_0=o(B_0)$.
All $b_p$ are multiples of $b_0$ of order $\asymp_\varepsilon B_0$.
The primes with any one $b_p=b$ can be partitioned into groups
of $b/b_0$ primes. Moreover
$\sum_{p\in\mathcal P}1/b_p\le (1-c_\varepsilon)k$
for some $c_\varepsilon>0$.
\item Put $u_p=(B_0/b_p)^2/v_p$. Then $u_p$ and $v_p$ belong to a
common interval $[a,b]\subset[\varepsilon^2,1-\varepsilon]$ with
$b/a\le1+\varepsilon^2$. All $q\in J_p$ have $q/x$ in this interval
and
\[
 |q/x-u_p|\le2x^{-3/10}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Take $b_0$ a power of two between $\sqrt{B_0}/2$ and $\sqrt{B_0}$.
Partition $[\varepsilon^2,1-\varepsilon]$ into finitely many intervals
$[a,b]$ as in the statement, with $1/4$ among the endpoints. Work
in one such interval. Round $B_0/\sqrt{ab}$ to a nearest multiple $g$
of $b_0$. For $v=p^2/x$ in $[a,b]$ set $b_p=g$ and map
\[
 v\longmapsto u=\frac{(B_0/g)^2}{v}.
\]
In the limit this map exchanges the endpoints. Discard the primes that
map outside the interval, losing $o_\varepsilon(P/\ell)$ primes by
the ordinary prime number theorem and $(B_0/g)^2\to ab$.

Divide the target interval in $u$ into cells $E$ with lengths between
$x^{-3/10}$ and $2x^{-3/10}$. The number of available primes $q$
with $q/x\in E$ is $m|E|$ up to errors whose absolute sum is
$o_\varepsilon(m)$ by Lemma~\ref{lem:bins} with $Y=x$. Count demand in
each cell by summing $p$ over primes mapped there. Apply the weighted
version of the lemma with $Y=P$ to the inverse images in $p/P$. There
are $O_\varepsilon(P^{3/5})$ such intervals. The substitution
$v=(p/P)^2$ gives the limiting density $m\dd v$, since
$P^2/\log P=2m$. Thus the demand in each cell is
\[
 m\int_E \mathbf{1}_{[a,b]}\big((B_0/g)^2/u\big)
                 \frac{(B_0/g)^2}{u^2}\dd u
\]
up to errors with total absolute value $o_\varepsilon(m)$. The integrand
is bounded by $1+2\varepsilon^2$ for large $n$.

Whenever a cell has too much demand, remove whole primes $p$ until
enough primes $q$ are available. The overshoot per cell is at most $P$.
Over all intervals the total removed demand is at most
$2\varepsilon^2m+o_\varepsilon(m)$, since $Px^{3/10}=o(m)$.
Each removed prime is at least $\varepsilon P$, so the log product
lost here is $O(\varepsilon P)+o_\varepsilon(P)$. In each original
interval discard fewer than $g/b_0=O_\varepsilon(B_0/b_0)$ further
primes to form complete groups. This costs $o_\varepsilon(P)$ in log
product since $B_0=O(P/\ell)$. The two ends omitted from $(0,1]$
also cost $O(\varepsilon P)+o_\varepsilon(P)$ by the prime number
theorem. We can now assign $p-1$ distinct available primes to each
retained $p$.

Finally, for $q\in J_p$,
\begin{equation}\label{eq:fit}
 \frac{b_p p\sqrt q}{T_0}=\sqrt{(q/x)/u_p}
                   =1+O_\varepsilon(x^{-3/10}).
\end{equation}
Thus $\sum_p(p-1)/(b_p p)$ is at most
$((1-\varepsilon)^{3/2}+o_\varepsilon(1))k$, by summing
$\sqrt q/T_0$ over primes $q\le(1-\varepsilon)x$.
The remaining sum $\sum_p1/(b_p p)$ is $O(k/P)$, since
$1/(b_p p)=\sqrt{u_p}/D_0\le1/D_0$ and $|\mathcal P|\le\pi(P)$.
\end{proof}

\subsection{Using a prime in both the denominator and the period}
\begin{proof}[Proof of Theorem~\ref{thm:forth}]
The upper estimate follows from Theorems~\ref{thm:square}
and~\ref{thm:shared-upper}, Theorem~\ref{lem:cycle} and the fact that
$B_0\to\infty$ puts us at $s_r=\infty$. For the converse fix
$\varepsilon$ as in Lemma~\ref{lem:reflect}. Start with one item per
prime up to $x$, remove the primes at most $P/\sqrt\ell$, and remove
\begin{equation}\label{eq:reserve}
 \left\lceil(1/4+\varepsilon)P/\ell\right\rceil
\end{equation}
of the largest primes. These last primes exceed $(1-\varepsilon)x$ for
large $n$, so the assignment in Lemma~\ref{lem:reflect} remains available.
For each $p\in\mathcal P$ with $p\le P/2$, replace its item $q=p$ by
$q=p^2$. Keep $q=p$ at the other members of $\mathcal P$.
If $S'$ denotes the sum of $\sqrt q$ over all these items, then
\begin{equation}\label{eq:slack}
 S-O(x/\ell)\le S'\le S-(\varepsilon+o_\varepsilon(1))x/\ell.
\end{equation}
Indeed $\sum_{p\le P/2}p\sim x/(4\ell)$, while the largest primes
removed in \eqref{eq:reserve} are all $(1+o(1))x$. The small primes
removed cost $o(x/\ell)$ in the square-root sum.

\paragraph{Assigning congruences.}
Take $k$ copies of all the classes modulo $b_0$. For a group of
$b/b_0$ primes with $b_p=b$, allocate a single class in one copy
and split it into $b/b_0$ classes modulo $b$, one for each $p$.
There are enough classes by Lemma~\ref{lem:reflect}. For this $p$
refine its class into $p$ classes modulo $b_p p$, giving $p-1$ to the
primes in $J_p$. The remaining class is used as follows.
\begin{itemize}
\item If $p\le P/2$, assign it to the item $q=p^2$ with denominator
$e=b_p p$. Its eventual modulus $qe=b_p p^3$ contains a cube.
\item If $p>P/2$, split it further into $f=\lceil\varepsilon^{-2}\rceil$
classes modulo $e=f b_p p$. One goes to $q=p$ and gives the modulus
$f b_p p^2$. Assign the other $f-1$ classes to distinct previously
unused primes $q$ with $q/x\in[a/f^2,b/f^2]$, where $[a,b]$ is the
interval of the group. For fixed $\varepsilon$, these are fixed positive
intervals below $\varepsilon^2$, and each supplies $\gg_\varepsilon m$
primes. Only $O_\varepsilon(P/\ell)$ such primes are needed.
\end{itemize}
For large $n$ these assignments are all disjoint within each copy.
In the preceding description a denominator $e$ still means a class
to be refined to a single class modulo $qe$.

\paragraph{Balancing the two costs.}
For each assigned pair put $w=\sqrt q/T_0$. The identity
\begin{equation}\label{eq:energy}
 \frac{qe}{T_0^2}+\frac1e-2w=\frac{(1-ew)^2}{e}
\end{equation}
makes the necessary accuracy explicit. Let $J$ be the set of assigned
items and $K_1=\sum_{J}1/e=\sum_{p\in\mathcal P}1/b_p$.
Equation~\eqref{eq:fit} bounds the relative error $|1-ew|$ for every
$q\in J_p$ by $O_\varepsilon(x^{-3/10})$. At a cube,
$ew=b_p p^2/T_0=\sqrt{v_p/u_p}$, within $O(\varepsilon^2)$ of one.
The same relative bound holds for the $f-1$ extra primes, by their
choice. On the one class assigned to $q=p$ for $p>P/2$, we have
$ew=O_\varepsilon(x^{-1/4})$, and its fraction of the final class
is $1/f\le\varepsilon^2$. Since
$\sum_{p\in\mathcal P}1/(b_p p)=O(k/P)$ with an absolute constant,
\begin{align}
 \sum_J\frac{(1-ew)^2}{e}
   &\le O(\varepsilon^2 k/P)+o_\varepsilon(k/P),\label{eq:penalty}\\
 \left|\sum_J (1/e-w)\right|
   &=O_\varepsilon(kx^{-3/10}).\label{eq:linear}
\end{align}
For the first estimate use $x^{-6/10}=o(1/P)$ on the ordinary
assigned primes. For the second use the absolute relative errors
directly.

There remains capacity $K_2=k-K_1\ge c_\varepsilon k$, an integer
multiple of $1/b_0$. On the remaining items take real denominators
$e=T_2/\sqrt q$ with
$T_2=(S'-\sum_J\sqrt q)/K_2$, so their total density is $K_2$.
By \eqref{eq:slack} and \eqref{eq:linear},
$T_2/T_0=1+O_\varepsilon(x^{-3/10})$. Their contribution to the
right of \eqref{eq:energy} is $o_\varepsilon(k/P)$. Summing that
identity now gives
\[
 \frac{\sum qe}{T_0^2}
 \le k-\frac{(2\varepsilon+o_\varepsilon(1))x}{\ell T_0}
       +O(\varepsilon^2 k/P)+o_\varepsilon(k/P).
\]
As $x/(\ell T_0)\sim 3k/(2P)$, for every sufficiently small fixed
$\varepsilon$ the state cost is at most $n(1-c\varepsilon/P)$ for
some absolute $c>0$, by \eqref{eq:base}.

\paragraph{Rounding on the unused classes.}
Round only the remaining items. Use $R=\lceil x^{1/3}\rceil$ and
a power of two $b_*$ with
$D_0/(2R)\le b_*\le D_0/R$. It is a multiple of $b_0$ for
large $n$, since $D_0/(R b_0)\to\infty$. Each remaining real
denominator satisfies $e/b_*\gg R$. The grid and reciprocal interpolation
of Proposition~\ref{prop:pack} leave density unchanged and increase
state cost by $O(n/R^2)=o(n/P)$. This fits within the slack, reserving
one initial state. As before, maximize the retained value over these
rounded choices and a zero option, and discard at most two fractional
groups. Lemma~\ref{lem:group} now applies with $b_*K_2$ available
classes modulo $b_*$, obtained by refining all unused classes modulo
$b_0$. Its proof uses only the number of available classes. Since
$m/(b_*K_2)=O_\varepsilon(R)$, the total loss at rounding and grouping
is $O_\varepsilon(R\ell^2)=o_\varepsilon(P)$ in log product.

\paragraph{Verifying the period.}
Refine each assigned class modulo $e$ to a single class modulo $qe$.
The least common multiple contains every item $q$. At each
$p\in\mathcal P$ it also contains one additional factor $p$ because
the denominator already contains $p$. Since all the underlying primes
are distinct, the product of their indicated powers divides the least
common multiple. By Corollary~\ref{lem:preserve} this suffices for
both $G(n,k)$ and $D(n,k)$, even if some classes must be deleted to
achieve the full period.

The logarithm of this product is at least
\begin{align*}
 \theta(x)&-(1/4+\varepsilon+o_\varepsilon(1))P
    +\sum_{p\in\mathcal P}\log p
    +\sum_{\substack{p\in\mathcal P\\p\le P/2}}\log p-o_\varepsilon(P)\\
 &\ge V+\big(5/4-O(\varepsilon)-o_\varepsilon(1)\big)P .
\end{align*}
Here the two positive sums contribute $P$ and $P/2$ up to
$O(\varepsilon P)+o_\varepsilon(P)$, respectively. Letting
$\varepsilon\downarrow0$ proves the theorem.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{The intermediate scale for the correction term}\label{sec:critical}

Suppose that
$k/\kappa_n\to\alpha\in(0,\infty)$. For either optimum, put
$P=\sqrt x$, $\ell=\log x$, $m=x/\ell$. Theorem~\ref{thm:leading}
and \eqref{eq:budgets} give
\begin{equation}\label{eq:critical-b}
 \frac{\sqrt t}{x}\ \longrightarrow\
 b=\left(\frac53\right)^{2/3}\alpha^{-5/6},\qquad
 k\sim\frac{2P}{3b\ell}.
\end{equation}
In particular $s\to\infty$. The quantities $T_0,D_0,B_0$ from
Section~\ref{sec:sparse} satisfy $T_0/x=B_0\to b$ when defined from
the prime optimum. In this range the factors $b_p$ used in
Lemma~\ref{lem:reflect} would remain bounded on compact intervals of
$p/P$. Rounding them can change the limiting answer.

\subsection{An extremal problem on the positive real line}

A prime $p=zP$ that occurs often can appear in an ordinary denominator
$hp$ with $h\in\N$. For near equality in the price bound, an ordinary
prime $q$ assigned to this denominator must have
\[
 \frac qx\approx u_h(z),\qquad u_h(z)=\frac{b^2}{h^2z^2}.
\]
There are $p$ possible digits modulo $p$. A special digit used to record
$p^3$ needs room in those ordinary classes. We express the condition by
a covering of a residue class.

\begin{definition}[Types and admissible measures]\label{def:types}
There are two kinds of types $\tau$.
\begin{enumerate}
\item A square type consists of one positive integer $h$, with list
$H_\tau=(h)$.
\item A cube type consists of $a\in\N$ and a finite nonempty list
$H_\tau=(h_1,\ldots,h_d)$ of positive integers, with repetitions
allowed. There must exist residues $r_i$ for which
\begin{equation}\label{eq:cover}
 a\Z\ \subseteq\ \bigcup_{i=1}^d (r_i+h_i\Z).
\end{equation}
A translated class on the left is equivalent by translation.
\end{enumerate}
For $z>0$ define
\begin{align}
 g_a(z)&=z^3a/b+b/(za),\qquad g_a(z)\ge2z,\label{eq:gc}\\
 \Gamma_\tau(z)&=\min(1,2z)+
 \begin{cases}
  0&\text{for a square},\\
  (1-g_a(z))_+&\text{for a cube}.
 \end{cases}\label{eq:gamma}
\end{align}
Let $\nu_\tau$ be finite nonnegative Borel measures on $(0,\infty)$,
one per type, with only finitely many nonzero. Require
\begin{align}
 &\sum_\tau\nu_\tau\le\dd z,\qquad
 u_h(z)\le1\quad(\nu_\tau\text{-almost everywhere},\ h\in H_\tau),
 \label{eq:supply}\\
 &\sum_\tau\int 2z\sum_{h\in H_\tau}\varphi(u_h(z))\dd\nu_\tau(z)
 \le\int_0^1\varphi(u)\dd u
 \label{eq:demand}
\end{align}
for every nonnegative continuous $\varphi$ on $[0,1]$. The inequality
between measures in \eqref{eq:supply} uses Lebesgue measure. Define
\[
 \mathcal J(b)=\sup\sum_\tau\int\Gamma_\tau(z)\dd\nu_\tau(z)
\]
over these measures. In \eqref{eq:demand}, repeated entries count
separately.
\end{definition}

An interpretation of the normalization is useful. Each prime near
$zP$ has mass $\ell/(2P)$ in \eqref{eq:supply}. A full set of $p$
ordinary primes occupies $p/m=2z\cdot\ell/(2P)$ of the supply of primes
near $x$. The term $\min(1,2z)$ credits an additional factor $p$ and
subtracts the ordinary square benefit already present in $V^+$. For a
cube, $g_a(z)$ is the price of the distinguished class in units of
$\ell/2$.

\begin{theorem}[Intermediate coefficient]\label{thm:crit}
With \eqref{eq:critical-b}, one has
\[
 H=V^++\big(\mathcal J(b)+o(1)\big)\sqrt V
   =V+\big(\tfrac14+\mathcal J(b)+o(1)\big)\sqrt V .
\]
This is a variational characterization. It does not require that the
supremum be attained by a finite list of types.
\end{theorem}

\subsection{From a list of progressions to admissible measures}
\begin{lemma}[Finite covers]\label{lem:cover}
Fix $d_0,a_0\in\N$. Among unions of at most $d_0$ residue classes and
target classes modulo $a\le a_0$, the density of the uncovered part of
the target, if positive, is bounded below by a positive constant depending
only on $d_0,a_0$. Moreover, whenever the target is covered there is a
subcover using only moduli at most a constant depending only on $d_0,a_0$.
\end{lemma}
\begin{proof}
Otherwise take a contradicting sequence. On a subsequence the target and
list length are fixed, and each class either is fixed or has modulus
tending to infinity. The latter classes have total density tending to
zero. The fixed classes must cover the target, since any nonempty
periodic remainder has positive density. This contradicts either a
positive uncovered part or the absence of a bounded subcover.
\end{proof}

\begin{proof}[Upper estimate in Theorem~\ref{thm:crit}]
Use the power optimum and the representatives, prices, and sets
$\mathcal H,\mathcal B,I$ in the proof of
Theorem~\ref{thm:shared-upper}. All estimates in that proof still apply.
We first localize $z=p/P$ to a fixed compact interval $[r,R]$ with
$0<r<1<R$. For primes in $\mathcal H\setminus\mathcal B$ outside this
interval the sum of $\log p$ in \eqref{eq:h-parts} is bounded by
\begin{equation}\label{eq:tails}
 O((r+1/R)P)+O_{\epsilon,\delta}(\eta P)
       +o_{\epsilon,\delta,\eta,r,R}(P).
\end{equation}
Use $\theta(rP)$ at the lower end and the sum bound on primes with
$I_p\ne\varnothing$ at the upper end. Empty sets $I_p$ were estimated
at the end of that proof. Take $\epsilon<r$.

\paragraph{A more precise charge.}
For primes in this compact interval,
\begin{equation}\label{eq:sigma}
 \sigma_p=\frac{\ell}{2}\big(1+(1-2z)_++o(1)\big)
\end{equation}
uniformly, by \eqref{eq:critical-b}, \eqref{eq:bounds} and the cutoff.
Indeed the linear power costs $o(\ell)$ in dual price, the square
costs $(z+o(1))\ell$, and the cube is beyond the cutoff. In
\eqref{eq:h-parts} we may replace the charge $\log p$ at each such
frequent prime by $(\ell/2)(\Gamma_p+o(1))$ up to the error specified
below. If its full exponent is at most two, take
$\Gamma_p=\min(1,2z)$, since even the entire contribution
$2\log p$ minus \eqref{eq:sigma} is at most this charge. No row price
is needed for this prime.

For exponent at least three, write its representative as $p^3 a$.
If $a$ exceeds a sufficiently large constant $a_0=a_0(r,R,b)$, then
$\lambda p^3a\ge h\log n$, with $h=8$ the incidence bound in
Theorem~\ref{thm:shared-upper}. Such a row pays the entire log powers
of all its assigned primes. We can still use the square charge for $p$.
For bounded $a$ the row is a singleton with reduced power $p^2$,
and no other power is assigned to it. Its price satisfies
\[
 P_i\ge \lambda(p^3a+t/(pa))-\delta\lambda t/(pa)
   \ge(\ell/2)\big(g_a(z)-O_{r,R,b}(\delta)-o(1)\big).
\]
Subtracting this and \eqref{eq:sigma} from $3\log p$ gives the charge
$\Gamma_p=\min(1,2z)+(1-g_a(z))_+$, up to
$O_{r,R,b}(\delta)+o(1)$ in units of $\ell/2$.
Use the cube designation only when $g_a(z)<1$. Thus we have refined
\eqref{eq:h-parts} using the same price sum \eqref{eq:payment}.
There is no double counting, since the bounded-$a$ rows used in this
refinement pay only their own power. The additional error is
$O_{r,R,b}(\delta P)+o_{r,R,b}(P)$ by the prime number theorem.

\paragraph{Choosing a digit.}
Omit the primes with $I_p=\varnothing$, at the cost already allowed in
\eqref{eq:tails}. For every remaining frequent prime in the compact
interval, write $d_i=ph_i$ on $I_p$. For fixed $\epsilon,\eta,r,b$
all the $h_i$ are bounded, by \eqref{eq:typical} and
\eqref{eq:critical-b}. Project the private prime out of each row of
$I$. Also include, for each cube designation, its special row $p^3a$
projected onto $pa$. Lemma~\ref{lem:proj} applies, since each ordinary
private prime occurs just once in this subfamily and each special $p$
occurs elsewhere to exponent at most one. All $h_i$ and $a$ here are
coprime to all these frequent primes for sufficiently large $n$.

For a fixed $p$ and residue $j$ modulo $p$, let $F_{pj}(y)$ be the
number of its projected ordinary classes matching digit $j$ and
the remaining coordinate $y$ modulo their $h_i$. Write $F^*_{pj}$
for the same count including the special projected class, if any.
Write $\mathbb E_y$ for the mean over a common period in the other
coordinates. The digits modulo the different $p$ can be chosen
independently for each $y$, by the Chinese remainder theorem.
All other ordinary rows in $I$ are independent of these digits.
It follows that
\begin{equation}\label{eq:max-loss}
 \sum_p\mathbb E_y\left(\max_j F^*_{pj}(y)
                  -\frac1p\sum_j F_{pj}(y)\right)
 \le K-\sum_{i\in I}1/d_i
 \le (O(\eta^{3/2})+o(1))k .
\end{equation}
Include in the period for $y$ the denominators of ordinary rows outside
the selected $I_p$ as well. These are coprime to the selected primes.

Choose a uniform digit for each $p$. Its list consists of the $h_i$
from the ordinary rows at that digit. For a square, retain just one
entry if possible. An empty list loses at least $c_{r,b}\sqrt\eta$
in the corresponding mean deficit of \eqref{eq:max-loss}, since
$I_p\ne\varnothing$ and $h_i=O_{r,b}(1/\sqrt\eta)$.
For a cube, the uncovered density of its special residue class modulo
$a$ in the chosen list is at most the corresponding mean deficit.
The expected total list length is
$\sum_p |I_p|/p\le(1+o(1))m/(rP)$. Discard lists longer than $d_0$.
In units of mass $\ell/(2P)$ their total expected loss is $O(1/(rd_0))$.
By Lemma~\ref{lem:cover}, for the remaining lists the expected mass
lost by discarding noncovers and empty lists tends to zero as
$\eta\downarrow0$ after $n\to\infty$, with $d_0,r,R,\epsilon,\delta$
fixed. This follows from \eqref{eq:max-loss} since $k\asymp P/\ell$.
Translate the special class to zero and keep a covering sublist.
For each fixed $\eta$ only finitely many types can now occur.

\paragraph{Passing to measures.}
Give each retained type at $z=p/P$ mass $\ell/(2P)$ times its selection
probability. Along a subsequence attaining the upper limit take weak
limits of these finitely many measures on $[r,R]$. Their sum is dominated
by $\dd z$ by the prime number theorem. To verify \eqref{eq:demand},
each row of $I_p$ contributes at most
\[
 \frac{\ell}{2P}\,2z\,\frac1p=\frac1m
\]
to the image measure at $u_{h_i}(z)$. Except for $o(m)$ rows, the
ordinary prime $q$ in the row satisfies
$q/x=u_{h_i}(z)+o(1)$. More explicitly, for every fixed tolerance
the number of violations is $o(m)$. Indeed \eqref{eq:stability} and
the identity involving $y+1/y$ after \eqref{eq:n-normal} force
$d_i/\sqrt{t/q}$ to approach one in this sense, since $q/x\ge\eta$,
$t/x\to\infty$ and $d_i=ph_i$. Use \eqref{eq:critical-b} to conclude.
The $q$ are distinct and only $o(m)$ can exceed $(1+\xi)x$ for
any fixed $\xi>0$. The prime number theorem now bounds the limiting
image measure by Lebesgue measure on $[0,1]$. This proves both the
support condition and \eqref{eq:demand}.

The gains are continuous on the compact interval, so the retained
normalized gain is at most $\mathcal J(b)$ in the limit. First send
$\eta$ to zero and $d_0$ to infinity, then $\epsilon,\delta$ to zero
with $r,R$ fixed. Finally let $r\downarrow0$, $R\to\infty$ in
\eqref{eq:tails}. This proves
$\limsup (L-V^+)/P\le\mathcal J(b)$.
\end{proof}

\subsection{From admissible measures to cycles}
\begin{proof}[Lower estimate in Theorem~\ref{thm:crit}]
Fix any finite family of admissible measures. We may restrict it to
a compact interval $[r,R]\subset(0,\infty)$ and to
$u_h(z)\in[c,1-c]$ for some $c>0$, at arbitrarily small loss.
Indeed there are finitely many entries $h$ and the measures are
absolutely continuous. If a cube has $g_a(z)\ge1$, replace it there
by a square with just one of its entries. This preserves the gain and
can only decrease demand. Fix a small $\sigma>0$ and multiply all
remaining measures by $1-\sigma$, retaining the notation $\nu_\tau$.
Use $x,P,\ell,m,T_0,D_0,B_0$ from the prime optimum as in
Section~\ref{sec:sparse}. In particular \eqref{eq:base} still holds
and $B_0\to b$.

\paragraph{Discretization.}
Choose disjoint sets of primes $Q_\tau$ so that, with $\delta_z$ denoting
a unit point mass, we have weak convergence
\[
 \frac{\ell}{2P}\sum_{p\in Q_\tau}\delta_{p/P}\longrightarrow\nu_\tau.
\]
 For each occurrence
of $h\in H_\tau$ we also assign $p-1$ distinct ordinary primes $q$ with
\begin{equation}\label{eq:ufit}
 \left|\frac qx-\frac{B_0^2}{h^2(p/P)^2}\right|\le 2x^{-3/10}.
\end{equation}
All ordinary primes are used at most once. To prove this, partition the
target $u$ range $[c/2,1-c/2]$ into cells of length between
$x^{-3/10}$ and $2x^{-3/10}$. Split $[r,R]$ by a grid of that mesh
and by the inverse images of all cell endpoints under the finitely
many maps $z\mapsto B_0^2/(h^2 z^2)$. In each resulting interval $I$
request $\lfloor(2P/\ell)\nu_\tau(I)\rfloor$ primes for each type.
There are $O(x^{3/10})$ intervals. Lemma~\ref{lem:bins} with $Y=P$,
and \eqref{eq:supply}, allow all requests with at most $o(P/\ell)$
deletions. The rounding errors are also $o(P/\ell)$.

The demand of each target cell, divided by $m$, is bounded by the
left side of \eqref{eq:demand} on the cell with $b$ replaced by
$B_0$, up to errors whose absolute sum tends to zero. In fact $p/m$
is $(\ell/(2P))\,2z$, and replacing $z$ within each source interval
incurs only the mesh error. Replacing $b$ by $B_0$ dilates all target
positions by the same factor $(B_0/b)^2=1+o(1)$. Thus by the slack
in \eqref{eq:demand} the cell bounds are at most
$(1-\sigma/2)$ times their lengths, up to the stated errors. Reserve
a fraction $\sigma/4$ of the ordinary primes in every cell, rounded
down. Lemma~\ref{lem:bins} with $Y=x$ gives at most $o(m)$ total
unmet demand. Delete whole selected $p$ until it fits. Each deletion
removes at least $rP-1$ requests in the affected cell and overshoots
by $O(P)$ at most, since the lists have bounded length. The total
number deleted is $o(P/\ell)$. This proves the asserted discretization
and leaves a positive supply on every fixed interior subinterval.
Primes outside the target range are also unused at this stage.

\paragraph{Fitting the congruences.}
For each chosen $p$, fix residues $r_i$ witnessing \eqref{eq:cover}
for its type, using residue zero for a square. We allow a common
translation of all these classes and of the target class at that $p$.
Let $B$ be a common multiple of all the $h_i$ and $a$ in the finite
family. For each type distribute the translations evenly among the
$B$ residues modulo $B$, up to a discrepancy of one in the counts.
Consequently, at every integer the sum of the indicators of the
translated ordinary classes differs by $O(1)$ from their mean
\[
 K_1=\sum_p\sum_{h\in H_{\tau(p)}}1/h.
\]
The constant here depends on the finite family. We have $K_1\le
(1-\sigma/2)k$ for large $n$. Indeed
\[
 \frac{K_1}{k}\ \longrightarrow\
 3b\sum_\tau\int\sum_{h\in H_\tau}1/h\dd\nu_\tau(z)
 \ \le\ 1-\sigma,
\]
by \eqref{eq:critical-b} and \eqref{eq:demand} with
$\varphi(u)=\sqrt u$. The unused multiplicity at each residue modulo
$B$ is therefore a nonnegative integer. It gives exactly $B(k-K_1)$
available classes modulo $B$, with copies allowed.

For each chosen $p$, refine every translated class modulo $h$ by the
digit modulo $p$. Use the $p-1$ nonzero digits for the primes
in \eqref{eq:ufit}, one prime per class with denominator $e=hp$.
For digit zero perform the following operations.
\begin{itemize}
\item For a cube, the ordinary classes cover the translated class
modulo $a$. Subdivide the ordinary classes modulo $B$. On each of the
residues of the translated target remove one covering copy. Together
the removed copies have exactly the indicator of the target. Use in
their place the single target class with digit zero, denominator
$e=ap$ and item $q=p^2$. Fill the other copies with fresh ordinary
primes of denominator $Bp$.
\item For a square with entry $h$, refine the zero digit into
$f=\lceil\sigma^{-2}\rceil$ classes of denominator $fhp$.
Use one for $q=p$ and the rest for fresh ordinary primes.
\end{itemize}
This preserves the indicator sum pointwise before the final refinements
modulo $qe$. In particular no assumption of disjointness between the
classes in \eqref{eq:cover} is needed. In both operations a fresh
ordinary prime of denominator $jp$ can be chosen to satisfy
$|jp\sqrt q/T_0-1|\le\sigma$. Indeed the target
$B_0^2/(j^2 z^2)$ stays in a compact subinterval of $(0,1)$ for fixed
parameters, since $j$ is a multiple of an ordinary entry and the
family is finite. Every interval of the required fixed relative
width contains $\gg_\sigma m$ available primes, with constants also
depending on the fixed family. This follows by a finite subdivision
and the reserved supply. Only $O_\sigma(P/\ell)$ primes are needed.
We may keep a fixed interval just below $1$ unused.

\paragraph{The exact cost of a cube.}
Start from primes up to $x$ excluding primes up to $P/\sqrt\ell$.
Write $\mathcal C$ for the chosen cube primes, $\mathcal S$ for the
chosen square primes, and $\mathcal U$ for the unchosen primes left
up to $P/2$. Use a squared item at every member of $\mathcal U$ and
$\mathcal C$, and a linear item at all others. The set $\mathcal U$
is handled by the ordinary rounding, without sharing its primes.
Set $z_p=p/P$ and
\[
 g_{a,n}(z)=z^3a/B_0+B_0/(za),\qquad
 N=\left\lceil \sum_{p\in\mathcal U}z_p+
       \frac12\sum_{p\in\mathcal C}g_{a(p),n}(z_p)
                       +\sigma P/\ell\right\rceil .
\]
Remove the $N$ largest primes, which are still available since
$N=O(P/\ell)$. For a cube the penalty in \eqref{eq:energy} obeys
the exact formula
\begin{equation}\label{eq:cubecost}
 p+\frac{T_0}{2}\frac{(1-ap^2/T_0)^2}{ap}
      = \frac P2\,g_{a,n}(z_p).
\end{equation}
This is the reason for the factor $1/2$ in $N$.

Here are details to verify both budgets. For the assigned items the
total of $|1/e-\sqrt q/T_0|$ is
$O_\sigma(kx^{-3/10}+k/P)$, using \eqref{eq:ufit} on the ordinary
digits and bounded relative errors on the zero digits. The latter
occupy total density $O(k/P)$, since the types are finite and
$p\asymp P$. Apart from the cubes, the total penalty in
\eqref{eq:energy} on assigned items is at most
$O(\sigma^2 k/P)+o_\sigma(k/P)$. Here the constant on $\sigma^2$
depends on the fixed compact range and the original family, independently
of $\sigma$. Each square's exceptional item has only a $1/f$ fraction
of its zero digit, and $fhp\sqrt p/T_0=o_\sigma(1)$.

The total square-root sum differs from $S$ by $O(x/\ell)$. Assign
real denominators proportional to $1/\sqrt q$ on all remaining items
to fill density $k-K_1\ge\sigma k/2$. As in the proof of
Theorem~\ref{thm:forth}, the proportionality constant is
$T_0(1+O_\sigma(x^{-3/10}))$. This adds $o_\sigma(k/P)$ to the
penalty. If $S'$ denotes the new square-root sum and $E$ the total
penalty, \eqref{eq:cubecost} implies
\[
 S'-S+\frac{T_0}{2}E
 \le -(\sigma-O(\sigma^2)-o_\sigma(1))\,x/\ell .
\]
Indeed a squared item increases the square-root sum by at most $p$,
the deleted large primes remove $(1+o(1))NP$, and
$T_0 k/P\asymp x/\ell$. Equation~\eqref{eq:energy} and \eqref{eq:base}
now give a state cost at most $n(1-c'\sigma/P)$ for small fixed
$\sigma$ and some $c'>0$. Apply the rounding on unused classes in
Section~\ref{sec:sparse} with a multiple of $B$ between
$D_0/(2\lceil x^{1/3}\rceil)$ and $D_0/\lceil x^{1/3}\rceil$ as base. This is possible since $D_0\asymp P$.
The additional state cost is $o(n/P)$ and the loss in log product is
$o(P)$. By Corollary~\ref{lem:preserve}, every item contributes
its full power and every chosen $p$ contributes one more factor $p$
through its denominator.

\paragraph{Value.}
Relative to $\theta(x)$ the log product gains $\log p$ for every
$p\in\mathcal U\cup\mathcal C$ and another $\log p$ for every
$p\in\mathcal C\cup\mathcal S$, and loses $N\ell+o(P)$.
If all primes up to $P/2$ were upgraded without sharing, the normalized
gain after the charge $\ell\sum_{p\le P/2} z_p$ would tend to
$\int_0^{1/2}(1-2z)\dd z=1/4$. The changes from this reference gain
at each chosen prime, in units of $\ell/2$, are
\[
 \begin{cases}
 1-(1-2z)_++o(1)&\text{for a square},\\
 2-g_a(z)-(1-2z)_++o(1)&\text{for a cube}.
 \end{cases}
\]
These are exactly \eqref{eq:gamma} up to $o(1)$ on the retained types.
The removed small primes contribute $o(P)$ and $\theta(x)=V+O(\ell)$.
Using weak convergence and Theorem~\ref{thm:square} proves
\[
 \liminf\frac{H-V^+}{P}
    \ge \sum_\tau\int\Gamma_\tau\dd\nu_\tau-\sigma .
\]
Let $\sigma\downarrow0$, remove the compact restrictions, and take
the supremum. This proves Theorem~\ref{thm:crit}.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Endpoint asymptotics of the variational problem}\label{sec:limit}

The variational problem is nontrivial even when the covering constraint
is omitted. The two ends require different methods. The first is an
allocation problem with an exact solution. The other uses a matching
argument for reciprocal maps. All limits in this section concern $\mathcal J$ after
the limit in Theorem~\ref{thm:crit}.

\begin{theorem}\label{thm:limit}
The function $\mathcal J$ is continuous on $(0,\infty)$, with
$0<\mathcal J(b)<1$. It satisfies
\begin{align}
 \mathcal J(b)&=1-\frac1{4608b^2}+O(b^{-3})
                                   &&(b\to\infty),\label{eq:largeJ}\\
 C_*\sqrt b-O(b)&\le\mathcal J(b)\le C_*\sqrt b
                                   &&(b\downarrow0),\label{eq:smallJ}\\
 C_*&=\frac43\sum_{j\ge1}\frac{a_j}{j(j+1)},\qquad
 a_j=\left(\sum_{i=1}^j i^{-2}\right)^{1/4}.
 \label{eq:constant}
\end{align}
In particular $1.391767283<C_*<1.391767284$.
\end{theorem}

\subsection{Continuity and strict bounds}
\begin{proof}[Proof of continuity and strict bounds]
Let $\nu=\sum_\tau\nu_\tau$. Then $\nu\le\dd z$ and
$\int 2z\dd\nu\le1$. Thus $\nu((0,\infty))\le1$, by filling the
interval at the origin first, or by integrating $1=z+(1-z)$.
The gains are in $[0,1]$ by \eqref{eq:gc}. For a parameter change
$b\mapsto cb$, send $z$ to $cz$ and multiply the transported mass by
$\min(c,1/c)$. This preserves the constraints, since $u_h$ is unchanged.
As $c\to1$ each gain changes by $O(|c-1|)$ uniformly. Indeed the
first term in $g_a$ is multiplied by $c^2$, and only bounded values
matter after taking the positive part. Applying the comparison in both
directions proves continuity. A single square type on a small interval
where $0<u_h<1$, with sufficiently small positive density, proves
positivity.

The right side of \eqref{eq:point-upper} below is less than one for every
fixed $b>0$. On $0<z<1/2$ the gain is strictly less than one unless
$b/z^2$ is an integer, by \eqref{eq:local-cost}. This exceptional set
has measure zero.
The stronger assertion \eqref{eq:largeJ} is Theorem~\ref{thm:deficit}.
\end{proof}

\subsection{An allocation over integer dilations}
Drop all but one $h$ from each list and replace its gain by one for an
upper bound. Set $z=\sqrt b\,v$ and $w=hv$ so $u_h=b/w^2$.
If $r_h(v)$ denotes the corresponding density with respect to $\dd z$,
then $\sum_h r_h(v)\le1$. In \eqref{eq:demand} the supply and target
measures become $2b v\dd v$ and $2b w^{-3}\dd w$. Ignoring the
restriction $w\ge\sqrt b$ gives the following extremum, independent of
$b$. Write $F_h(hv)=h^2v^4 r_h(v)$. Then
\begin{equation}\label{eq:allocation}
 F_h\ge0,\qquad
 \sum_{h\ge1}F_h(w)\le1,\qquad
 \sum_{h\ge1}\frac{F_h(hv)}{h^2}\le v^4.
\end{equation}
The normalized value is
\[
 \sum_h\int_0^\infty r_h(v)\dd v
   =\int_0^\infty w^{-4}\sum_h hF_h(w)\dd w.
\]
Here and below measurable functions and constraints up to null sets
suffice. The portion $v<1$ is at most one and is attained by
$F_1(w)=w^4$ for $w<1$. On $v\ge1$ only $h\le w$ can occur. There is
therefore no conflict with the preceding assignment.

\begin{lemma}[Exact allocation]\label{lem:dilation}
The supremum for \eqref{eq:allocation} is $C_*$ in \eqref{eq:constant}.
\end{lemma}
\begin{proof}
Put $a_0=0$ and $a_\infty=(\sum_{i\ge1}i^{-2})^{1/4}$.
For $j\ge1$,
\begin{equation}\label{eq:spacing}
 a_\infty/a_j\le 1+1/(4j)<1+1/j
\end{equation}
by the integral bound on the tail of $\sum i^{-2}$ and concavity.
For $w\ge1$ define
\[
 B_j(w)=
 \begin{cases}
 0 & w<j a_{j-1},\\
 j^2((w/j)^4-a_{j-1}^4) & j a_{j-1}\le w<j a_j,\\
 1 & w\ge j a_j .
 \end{cases}
\]
In particular $B_1(w)=1$ on this range. Use $F_j=B_j-B_{j+1}$.
For each $w$ the $B_j$ decrease from one to zero with at most one
fractional term, so these fractions are nonnegative and sum to one.
For $1\le v<a_\infty$, \eqref{eq:spacing} gives
$B_{j+1}(jv)=0$ for every $j$. If $a_{r-1}\le v<a_r$, the sum of
$F_j(jv)/j^2$ is thus $a_{r-1}^4+(v^4-a_{r-1}^4)=v^4$.
For $v\ge a_\infty$ the constraint is automatic.

Here is a dual verification of optimality. Put $\psi(v)=1/r$ for
$a_{r-1}\le v<a_r$ with $r\ge2$, and $\psi(v)=0$ for
$v\ge a_\infty$. For $1\le v<a_\infty$,
\begin{equation}\label{eq:psibound}
 \psi(v)\ge 2(1-v/a_\infty)
\end{equation}
by \eqref{eq:spacing} at $j=r-1$. Charge $\int_1^\infty\psi(v)\dd v$
to the last constraint in \eqref{eq:allocation}. The remaining
integrand is bounded by
\[
 w^{-4}\max_{1\le h\le w} h(1-\psi(w/h)),
\]
since the charge subtracted is
$\sum_h\int_1^\infty \psi(v)F_h(hv)/(h^2v^4)\dd v$.
The constructed solution saturates every positively priced source.

We check that it uses only maximizing indices. Take $j$ largest with
$w\ge j a_{j-1}$. If $w/j<a_j$, the solution mixes $j$ and $j-1$.
Here $j\ge2$, and both score $j-1$, since $w/(j-1)>a_\infty$
by \eqref{eq:spacing}. If $a_j\le w/j<a_\infty$, the pure choice
$j$ scores at least $j-1$. In both cases $h>j$ scores at most
$2w/a_\infty-h<2j-h\le j-1$ by \eqref{eq:psibound}.
Finally if $w/j\ge a_\infty$, the pure choice $j$ scores $j$.
Since $w<(j+1)a_j$, index $j+1$, when available, has
$\psi(w/(j+1))\ge1/j$ and scores at most $j$. For $h\ge j+2$
the score is at most $2(j+1)-h\le j$. Smaller indices never improve
these choices. This proves equality with the dual bound.

For $w\ge1$ the assigned mean index is $\sum_{j\ge1}B_j(w)$.
Index one contributes $1/3$ after integration against $w^{-4}\dd w$.
For $j\ge2$, integration by parts on the increasing piece gives
\[
 \int_1^\infty B_j(w)\frac{\dd w}{w^4}
   =\frac{4}{3j}(a_j-a_{j-1}).
\]
Adding the value one from $v<1$ and telescoping gives
\eqref{eq:constant}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:smallJ}]
The relaxation implies the upper bound $C_*\sqrt b$ for every $b$.
For the converse use the allocation of Lemma~\ref{lem:dilation}
restricted to $w\ge\sqrt b$ and associate to index $h$ the cube type
with $H_\tau=(h)$ and $a=h$. For $v<1$ we have $h=1$ and can instead
use $a=\lceil v^{-2}\rceil$, since one class modulo $1$ covers any
class. For $v\ge\sqrt b$ this uses only finitely many $a$ for fixed
$b$. The portion $w<\sqrt b$ costs $\sqrt b$ in normalized value.
At $v<1$, $g_a(z)=\sqrt b(av^3+1/(av))\le3\sqrt b$, so replacing
unit gain costs at most $3\sqrt b$ there. At $v\ge1$ the allocation
uses $v\le 3$ whenever $F_h(hv)>0$, since $hv<(h+1)a_h$.
The shortfall in gain is at most
$\sqrt b(v^2w+1/w)\le 10\sqrt b\,w$. In normalized units its integral
is at most $10\sqrt b\int_1^\infty w^{-2}\dd w$, using $h\le w$.
Truncating the list of indices and then taking the supremum proves
\eqref{eq:smallJ}.

For the numerical statement use the equivalent sum
$\frac43\sum_{j\ge1}(a_j-a_{j-1})/j$. Its tail after $N$ terms is at
most $1/(3N(N+1))$ by concavity and $\sum_{i>N}i^{-2}\le1/N$.
An integer calculation with $N=10^5$ is given in the appendix.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{Matching the remaining mass on an interval}\label{sec:matching}

To obtain the sharp large-$b$ term we will need to match unused
capacities supported on $1/4\le z^2\le1$. The permitted maps are
reciprocals times squares of rational scales. After taking logarithms
they become reflections. We give the analytic step separately.

\begin{lemma}[Matching by discrete reflections]\label{lem:reflections}
Fix $I=[0,L]$ with $L>0$. For each sufficiently large real $b$, let
$g=g_b$ on $I$ satisfy
\[
 0<c_0\le g\le C_0,\qquad \Var_I g=O(b^A)
\]
with fixed constants, where $\Var_I$ denotes total variation. For every
fixed $D>0$ there is a nonnegative measure on $I\times I$, supported on
the finite union of lines
\[
 x+y=2\log(h/b),\qquad h\in\N,\quad b\le h\le b\ee^L,
\]
whose two marginals are dominated by $g(x)\dd x$ and whose mass is
$\int_I g(x)\dd x-O(b^{-D})$.
\end{lemma}

\begin{proof}
Take a nonnegative smooth compactly supported function $\chi$ equal
to one on $[0,2L]$. Define
\[
 \mu_b=\sum_{h\ge1}\frac{2}{h}\chi(2\log(h/b))\,\delta_{2\log(h/b)},
 \qquad
 Kf(x)=\int f(y-x)\dd\mu_b(y),\quad x\in I,
\]
where functions on $I$ are extended by zero. Integrating against
$\chi(y)\dd y$ instead gives the constant $\int_I f$. The operator
$K$ is symmetric for Lebesgue measure by the reflection substitution,
$\mu_b(\R)=O(1)$, and $K1=L+O(1/b)$ uniformly by a Riemann sum on an
interval. The notation $1$ here denotes the constant on $I$.

\paragraph{A frequency estimate.}
For every fixed $B>1$ there is a $\delta>0$ for which
\begin{equation}\label{eq:low-frequency}
 \sup_{|\xi|\le b^B}
       |\widehat\mu_b(\xi)-\widehat\chi(\xi)|=O_B(b^{-\delta}).
\end{equation}
Use the Fourier convention $\exp(-i\xi x)$. For $|\xi|\le b^{1/2}$
the Riemann sum has error $O((1+|\xi|)/b)$ by integrating the
absolute derivative of its smooth summand as a function of $h/b$.
At larger frequencies the integral is small by integration by parts.
It remains to bound the discrete transform. Partial summation reduces
it to a power saving over $O(b)$ for every partial exponential sum with
phase $F(h)=-2\xi\log(h/b)$ on the support $h\asymp b$.

Here are details of the derivative estimate used in that step.
The derivatives of orders $j\ge2$ of this phase have fixed signs and
absolute sizes $\asymp_j T b^{-j}$ with $T=|\xi|$. Only finitely many
orders, depending on $B$, will be needed. When
$b^{1/4}\le T\le b^{3/2}$, write $\lambda=T/b^2$. The increments
$F(h+1)-F(h)$ are monotone with successive spacings comparable to
$\lambda$. Their range meets $O(1+b\lambda)$ periods of length
$2\pi$. Within each period there are $O(1+\lambda^{-1/2})$
increments within $\sqrt\lambda$ of an endpoint. For an intervening
block, write $\ee^{iF(h)}$ as
\[
  \frac{\ee^{iF(h)}-\ee^{iF(h+1)}}
       {1-\ee^{i(F(h+1)-F(h))}} .
\]
Summation by parts bounds the block by $O(\lambda^{-1/2})$ since
the reciprocal denominator has size and total variation of this
order away from the endpoints. The total is
$O(\sqrt T+b/\sqrt T)$, a power saving throughout this range.

For $T>b^{3/2}$, use shifts $1\le r\le H_0=\lfloor b^{1/4}\rfloor$.
For a sum $S$ with terms of modulus one on an interval of length
$O(b)$, extended by zero, one has
\[
 \frac{|S|^2}{b^2}\ll
 \frac1{H_0}+\frac1{bH_0}\sum_{r=1}^{H_0}
       \left|\sum_h\exp(i(F(h+r)-F(h)))\right|,
\]
where the inner sum is over the overlap. This follows by averaging
$H_0$ translates, applying Cauchy--Schwarz in $h$, and expanding the
square. Each difference phase has the same derivative bounds, with
one fewer available order and parameter $Tr/b$ by integration of the
next derivative. This parameter is between $b^{1/2}$ and $b^{B-3/4}$.
Iteration a bounded number of times thus gives a power saving for all
the required partial sums. The weights $2\chi(2\log(h/b))/h$ have
size and total variation $O(1/b)$. This proves \eqref{eq:low-frequency}.

\paragraph{An estimate on functions of bounded variation.}
By Plancherel applied to convolution with the reflected function,
\eqref{eq:low-frequency} implies
\begin{equation}\label{eq:mix}
 \left\|Kf-\int_I f\right\|_2
 \le C_B b^{-\delta}\|f\|_2+
 C b^{-B/2}(\|f\|_\infty+\Var_I f).
\end{equation}
Indeed at frequencies above $b^B$ use the bounded total masses and
$|\widehat f(\xi)|\ll(\Var_I f+\|f\|_\infty)/|\xi|$ by integration
by parts, including the endpoint jumps. The norm on the left is
restricted to $I$. This estimate is only needed for functions whose
variation grows at most polynomially.

\paragraph{Balancing the two marginals.}
Starting from $f_0=g/\int_I g$, put
\[
 Z_j=\int_I\frac{g}{Kf_j},\qquad
 f_{j+1}=\frac{g}{Z_j Kf_j}.
\]
For any fixed number of steps the $f_j$, $Kf_j$ and $Z_j$ are bounded
above and away from zero by constants independent of $b$. This follows
inductively from the bound for $K1$. Moreover
$\Var_I f_j=O_j(1+b^A)$, since
$\Var_I Kf\le\mu_b(\R)(\Var_I f+2\|f\|_\infty)$ and products and
reciprocals preserve this estimate under the stated bounds. Every
$f_j$ has integral one. For $j\ge1$ it follows that
\[
 \|f_{j+1}-f_j\|_2\ll_j\|K(f_j-f_{j-1})\|_2
 \ll_{j,B} b^{-\delta}\|f_j-f_{j-1}\|_2+
          b^{-B/2}(1+b^A).
\]
The first inequality uses the Lipschitz bound for reciprocals on a
fixed positive interval and Cauchy--Schwarz for the normalization.
The second uses the zero integral of the difference. Choose
$B>2(D+|A|+1)$ and then a fixed $j$ with $j\delta>D$.
We obtain $\|f_{j+1}-f_j\|_2=O(b^{-D})$.

Use the measure with density $Z_j f_{j+1}(x)f_j(y)$ relative to the
symmetric measure
\[
 \dd x\sum_h(2/h)\,\delta_{2\log(h/b)-x}(\dd y)
 \quad\text{on }I^2.
\]
The first marginal is exactly $g$. The second has density
$Z_j f_j Kf_{j+1}$, at distance $O(b^{-D})$ from $g$ in $L^1$
by the last estimate and boundedness of $K$ on $L^2$.
Multiplying each column by the factor needed to cap its density at
$g$ removes $O(b^{-D})$ mass and can only decrease the first marginal.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{The sharp deficit for large parameters}\label{sec:deficit}

\begin{theorem}\label{thm:deficit}
As $b\to\infty$,
\begin{equation}\label{eq:deficit}
  \mathcal J(b)=1-\frac{1}{4608 b^2}+O(b^{-3}).
\end{equation}
This estimate also holds if every list in Definition~\ref{def:types}
has length one.
\end{theorem}

\begin{proof}
We first bound the loss forced by the integer $a$, independently of the
availability of ordinary primes. Write $\Gamma(z)$ for the largest gain
at $z$, allowing every $a$. For $z<1/2$ put $v=b/z^2$. Then
\begin{equation}\label{eq:local-cost}
 g_a(z)-2z=z\frac{(a-v)^2}{av},\qquad
 1-\Gamma(z)=\min\left(1-2z,\min_{a\in\N}z\frac{(a-v)^2}{av}\right).
\end{equation}
Every $a$ can be used in the pointwise comparison because we have
relaxed the target constraint. As $\int 2z\dd\nu\le1$ and
$\nu\le\dd z$, with $\nu=\sum_\tau\nu_\tau$, we have
\begin{equation}\label{eq:point-upper}
 \mathcal J(b)\le \tfrac12+\int_0^\infty(\Gamma(z)-z)_+\dd z
              =1-\int_0^{1/2}(1-\Gamma(z))\dd z .
\end{equation}
Here $\Gamma(z)=1$ for $z\ge1/2$ and $\Gamma(z)\ge z$ below $1/2$.
The inner minimum in \eqref{eq:local-cost} is attained at one of the
two integers around $v$, by monotonicity on either side. Its value is
\[
 \frac{z^5}{b^2}\operatorname{dist}(v,\Z)^2+O(z^7/b^3).
\]
The outer minimum affects the integral by $O(b^{-4})$, since it can
change the answer only within $O(b^{-2})$ of $1/2$.
The remaining integral has an elementary mean value,
\begin{align}
 \int_0^{1/2}z^5\operatorname{dist}(b/z^2,\Z)^2\dd z
 &=\frac{b^3}{2}\int_{4b}^\infty
      \frac{\operatorname{dist}(v,\Z)^2}{v^4}\dd v
   =\frac1{4608}+O(b^{-1}).\label{eq:average-deficit}
\end{align}
Indeed the periodic factor has mean $1/12$. Its centered primitive
is bounded, so the error follows by integration by parts.
This proves the upper estimate.

\paragraph{A change of variables.}
For the converse set $t=z^2$ and use only $0<t\le1$. Supply of
density one in $z$ gives weight $\dd t$ in the target constraint.
A fraction $r_h(t)$ of this supply using a singleton list $(h)$
goes to
\begin{equation}\label{eq:inv}
 u=T_h(t)=\frac{b^2}{h^2t},\qquad |T_h'(t)|=u/t .
\end{equation}
Thus it suffices to place a measure on these graphs with source and
target marginals bounded by Lebesgue measure. A source mass $\dd t$
contributes $\Gamma_\tau(\sqrt t)\dd t/(2\sqrt t)$ to the objective.
For a cube with list $(h)$, the covering requirement is exactly
$h\mid a$. On $[1/4,1]$ use squares, each of gain one.

\paragraph{Matching small coordinates to one another.}
Let $I_-=[b^{-6},1/4)$ and $I_+=[1/4,1]$. The omitted interval
$t<b^{-6}$ costs only $b^{-3}$ in the objective. For $t\in I_-$
let $v=b/t$ and take $h$ nearest to $v$. Use the edge to
$u=T_h(t)$ if $u\in I_-$ and $h$ is also nearest to $b/u$,
ignoring null sets of ties. Assign it density
$\min(1,u/t)$ at $t$ and use $a=h$. The rule is symmetric by the
Jacobian in \eqref{eq:inv}, so the unused source and target densities
are identical. Denote this common remainder by $e(t)$. We claim
\begin{equation}\label{eq:remaining}
 0\le e\le1,\qquad \int_{I_-}e(t)\dd t=O(1/b).
\end{equation}
Indeed $u/t=(v/h)^2=1+O(1/b)$, so loss through the interval
endpoints has length $O(1/b)$. Also
$b/u=h^2/v=h-(v-h)+(v-h)^2/v$.
The nearest integer test can therefore fail only within $O(1/h)$
of the ends of a unit cell about $h$. Since $|\dd t|=b v^{-2}\dd v$,
the total length of these exceptions is
$O(\sum_{h\ge 4b-1} b/h^3)=O(1/b)$. This proves \eqref{eq:remaining}.

\paragraph{Sending the remainder to the large coordinates.}
For $t\in I_-$ put $j=\lceil1/(2\sqrt t)\rceil\ge2$ and use
\begin{equation}\label{eq:cross}
 h=\begin{cases}
   \lfloor v/j\rfloor & t<3/16,\\
   \lceil v/j\rceil & t\ge3/16 .
 \end{cases}
\end{equation}
Send all $e(t)\dd t$ to $T_h(t)$, and include also the transposed
measure. At the small end use $a=jh$, which satisfies the covering
condition. In the first case $1/4\le j^2 t\le3/4$, since
$j\ge3$ implies $j^2 t\le9/16$. Rounding down increases the image
from $j^2t$ by a relative $O(1/b)$. In the second case $j=2$,
$3/4\le j^2 t\le1$, and rounding up decreases it by a relative
$O(1/b)$. All these images are in $I_+$ for large $b$.

We check pointwise capacity at the large end. Fix $u\in I_+$
and put $v'=b/u$. At a preimage, $v=h^2/v'$. In the floor case
$0\le h^2/(jv')-h<1$, so
\[
 jv'\le h<jv'+1 .
\]
There is at most one label per $j$, with inverse Jacobian
$t/u=(v'/h)^2\le1/j^2$. In the ceiling case $j=2$ and
$0\le2v'-h<2v'/h=1+O(1/b)$. There are at most two such labels.
For $u\le2/3$ only the floor case occurs for large $b$, giving total
incoming density at most $\sum_{j\ge2}j^{-2}<0.65$. For $u>2/3$
only $j=2$ occurs, with at most three labels of total density
$\le3/4+O(1/b)$. Hence the common remainder $R(u)$ of source and
target on $I_+$ lies in $[1/5,1]$ for large $b$.

\paragraph{Balancing the large coordinates.}
The remainder $R$ has total variation bounded by a fixed power of $b$.
For clarity, $v\le b^7$ and $j\le b^3+1$ on $I_-$. Each nearest
integer cell splits at a bounded number of endpoints for the reverse
test, the interval test, and the two branches of the minimum defining
the assigned density. On each piece $e$ is either constant or a
constant plus a multiple of $1/t^2$. Refining by $j$ and the rounding
in \eqref{eq:cross} uses at most polynomially many pieces, since $v$
is monotone and all the labels are $O(b^7)$. The image of each piece
contributes $e(T_h(u))T_h(u)/u$, a constant plus a multiple of $u^{-2}$
on an interval. It is bounded, monotone there, and zero off the interval,
so its variation is bounded by an absolute constant. This proves the
assertion by summation.

Set $x=-\log t$, $y=-\log u$ on $I_+$. The density to be matched is
$g(x)=\ee^{-x}R(\ee^{-x})$ on $[0,\log4]$. It satisfies the hypotheses
of Lemma~\ref{lem:reflections}, and $u=T_h(t)$ becomes precisely the
reflection line in that lemma. Taking $D=3$ fills all but $O(b^{-3})$
of the remaining mass. On $I_+$ this costs $O(b^{-3})$ in the objective
as well. The construction uses finitely many labels for each $b$ and
hence defines admissible measures in Definition~\ref{def:types}.

\paragraph{Accounting for the gain.}
On the first matching in $I_-$ the loss is at most
$z^5\operatorname{dist}(v,\Z)^2/b^2+O(z^7/b^3)$ by
\eqref{eq:local-cost} with $a=h$. For the remaining fraction at the
small end we have $|jh-v|\le j\le1/\sqrt t$. Thus its loss is at most
$O(z^3/b^2)$ per unit of $\dd z$. By \eqref{eq:remaining} the latter
contribution is
\[
 O\left(b^{-2}\int_{I_-} e(t)t\dd t\right)=O(b^{-3}).
\]
All other matched mass has gain one. Equation~\eqref{eq:average-deficit}
therefore proves the matching lower estimate, using only singleton
lists.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{An upper bound equivalent to the Riemann hypothesis}\label{sec:rh}

For fixed ambiguity the finite linear program can be removed altogether.
This makes it possible to compare the state bound with a smooth function
of $n$. The precision of the comparison is sensitive to prime number
fluctuations. There is precedent for this phenomenon at the opposite
end of the ambiguity range, in the work of Del\'eglise and Nicolas on
Landau's function~\cite{DN}. Here the relevant weight is a square root,
and the sign of the main correction is different.

\paragraph{Analytic input and date of the manuscript.}
We use RH as the name of the statement that every nontrivial zero of
$\zeta$ has real part $1/2$. On 20 November 2026, Alp\"oge announced
a proof with Claude and released a Lean formalization~\cite{Alpoge}.
The maintained development~\cite{LeanRH} states both Mathlib's
\texttt{RiemannHypothesis} and the critical-strip assertion for all
Dirichlet characters. See Banks~\cite[Sections 1 and 10]{Banks} for
the mathematics and Bajpai and Rheinbach~\cite{BR} for independent
checks and their scope. The Clay Mathematics Institute's statement of
4 December~\cite{Clay} distinguishes the formal result from the process
of achieving broad understanding and evaluating the prize. A later
release~\cite{OAI} reports an extension to Dedekind zeta functions of
all number fields. Only the classical zeta assertion is needed here.

To make the dependence transparent we prove the implications in both
directions, then state separately the quantitative consequence using
the released result. The equivalence remains informative because it
identifies the precision at which the automaton estimate detects the
location of zeros. The state estimates centered at finite prime sums
are independent of this input. We inspected the formal statements and
the accompanying documentation. We did not rebuild those external
formalizations.

Put
\[
 S(y)=\sum_{p\le y}\sqrt p,\qquad
 w(y)=\frac{\sqrt y}{\log y},\qquad F(y)=\int_2^y w(v)\dd v,\qquad
 U=U(n,k)=F^{-1}(\sqrt{nk}).
\]
The unindexed $w$ in this section is a smooth function, distinct from
the discrete minimum $w_t$ used earlier. Write $y=y(n,k)$ for the
largest prime with $S(y)\le\sqrt{nk}$ when $nk$ is large.

\begin{lemma}[A prime sum in place of the relaxation]\label{lem:psum}
If $k=O(\kappa_n)$, then $V=\theta(y)+O(\log y)$ and $y\sim U\sim V$.
In particular, for $k=o(\kappa_n)$,
\begin{equation}\label{eq:clean}
 H=\theta(y)+\tfrac54\sqrt y+o(\sqrt y).
\end{equation}
\end{lemma}
\begin{proof}
Use the prime optimum with cutoff $x$. Here $K=k$, $t>0$,
$A\gg\sqrt{x}$ and $x\sim U\sim y$, the last assertions following
from the prime number theorem, \eqref{eq:budgets} and
\eqref{eq:alarge}. Let $S_*$ be the sum of $\sqrt p$ weighted by the
nonzero masses in the optimum. Then $S_*=S(x)+O(\sqrt x)$. Both
constraints are tight. For every used denominator,
\[
 pd+t/d-2\sqrt{tp}
 =\frac{p}{d}(d-\sqrt{t/p})^2=O(\sqrt{tp}/A^2)
\]
by \eqref{eq:bounds}. Thus Cauchy--Schwarz and the arithmetic--geometric
mean inequality give
\[
 S_*\le\sqrt{nk}\le\frac{n+tk}{2\sqrt t}
       \le S_*(1+O(A^{-2})).
\]
Consequently $S(x)=\sqrt{nk}+O(\sqrt x)$.
The gap from $S(y)$ to $\sqrt{nk}$ is at most the square root of the
next prime, $O(\sqrt y)$ by the prime number theorem. Each prime between
the cutoffs therefore accounts for $\asymp\sqrt y$ in a difference of
order $O(\sqrt y)$. Only $O(1)$ primes separate them. Apply
Lemma~\ref{lem:cut} and Theorem~\ref{thm:forth}.
\end{proof}

For example, for fixed $k$ an unconditional expansion in elementary
functions follows. With $R=\sqrt{nk}$, $L=\log R$ and $l=\log L$,
\begin{equation}\label{eq:expansion}
 H=(RL)^{2/3}
 \left(1+\frac{2(l-1)}{3L}
 +\frac{2(l-2)/3-(l-1)^2/9}{L^2}
 +O\left(\frac{l^3}{L^3}\right)\right).
\end{equation}
Indeed the classical prime number theorem with de la Vall\'ee Poussin
error~\cite{MV} and partial summation give
$H=U+O(U\exp(-c\sqrt{\log U}))$ for some $c>0$. To see the inversion,
$F(U)=\int_{2^{3/2}}^{U^{3/2}}\dd v/\log v$. Three integrations by
parts give, at the upper endpoint $s$, the expansion
$s(\log s)^{-1}(1+1/\log s+2/\log^2s+O(1/\log^3s))$.
Substitution and the mean value theorem yield
$U^{3/2}=R(L+l-1+(l-2)/L+O(l^2/L^2))$.
Expanding the power $2/3$ proves \eqref{eq:expansion}.
The error in any fixed truncation of this expansion is too large
to identify the term of order $\sqrt y$ in \eqref{eq:clean}.

\begin{theorem}[Smooth upper bound]\label{thm:RH}
Fix an integer $k\ge1$ and take $H=\log D(n,k)$ or $H=\log G(n,k)$.
The following three statements are equivalent.
\begin{enumerate}
\item The Riemann hypothesis holds.
\item For all sufficiently large integers $n$,
$H\le U+0.78\sqrt U$.
\item For all sufficiently large integers $n$,
$H\ge U+0.72\sqrt U$.
\end{enumerate}
More precisely, under the Riemann hypothesis,
\begin{equation}\label{eq:zeros}
 \frac{H-U}{\sqrt U}
   =\frac34-\frac12\sum_\rho
       \frac{U^{\,i\operatorname{Im}\rho}}{\rho(\rho+1/2)}+o(1),
\end{equation}
where the sum is over the nontrivial zeros of $\zeta$, with multiplicity.
If there is a zero of real part greater than $\beta>1/2$, then
$(H-U)/U^\beta$ is unbounded in each direction.
\end{theorem}

\subsection{The implication under the Riemann hypothesis}
\begin{proof}[Proof of \eqref{eq:zeros} and the two inequalities under RH]
Use the weighted error
\[
 A(y)=w(y)(\theta(y)-y)-S(y)+F(y)
     =-2w(2)+\int_2^y w'(v)(\theta(v)-v)\dd v .
\]
The second equality is partial summation, including the prime two.
On RH the classical estimate $\theta(y)-y=O(\sqrt y\log^2 y)$
holds~\cite{Schoenfeld}. Thus $S(y)-F(y)=O(y\log y)$, so
$|U-y|=O(\sqrt y\log^2 y)$ since $S(y)=F(U)+O(\sqrt y)$.
Taylor's theorem gives
\begin{equation}\label{eq:linearRH}
 \theta(y)-U=\frac{A(y)}{w(y)}+O(\log^4 y).
\end{equation}

Let $\psi(v)=\sum_{p^a\le v}\log p$, with $a\ge1$. Then
$\psi(v)-\theta(v)=\sqrt v+o(\sqrt v)$ by the prime number theorem.
Use the classical integrated explicit formula, for example
\cite[Section 1]{DGM},
\[
 \int_2^v(\psi(u)-u)\dd u
   =-\sum_\rho \frac{v^{\rho+1}}{\rho(\rho+1)}+O(v).
\]
Integrate against $w'$ by parts. On every compact interval the displayed
series converges absolutely and uniformly, so the integration of the
primitive can be performed term by term. The $O(v)$ term costs
$O(\sqrt y)$ after integration by parts, using
$w''(v)=O(v^{-3/2}/\log v)$ for large $v$. For each zero one obtains
\[
 \int_2^y w'(v)v^\rho\dd v
 =\frac{y^{\rho+1/2}}{2(\rho+1/2)\log y}
       +O\left(\frac{y}{|\rho+1/2|\log^2 y}\right).
\]
Indeed integrate $v^{\rho-1/2}$ once, differentiating
$1/(2\log v)-1/\log^2 v$. The bound uses $\Re\rho=1/2$
and is uniform in the zero. The additional factor $1/\rho$ from the
explicit formula makes the errors summable. Finally
$\int_2^y w'(v)\sqrt v\dd v\sim y/(2\log y)$.
It follows that
\[
 \frac{A(y)}{w(y)\sqrt y}
  =-\frac12-\frac12\sum_\rho
       \frac{y^{\,i\operatorname{Im}\rho}}{\rho(\rho+1/2)}+o(1).
\]
Now \eqref{eq:clean} contributes $5/4$. Absolute convergence and
$y/U\to1$ permit replacing $y$ by $U$ in the oscillating terms.
Together with \eqref{eq:linearRH} this proves \eqref{eq:zeros}.

On RH the absolute size of the oscillating term is at most
\[
 \tfrac12\sum_\rho|\rho|^{-2}
    =\tfrac12(2+\gamma_{\rm E}-\log(4\pi))<0.024 ,
\]
where $\gamma_{\rm E}$ is Euler's constant. For the identity take the
difference of the logarithmic derivatives of the completed entire
function $\xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$
at $1$ and $0$. Its Hadamard product gives
$\sum_\rho 1/(\rho(1-\rho))$ and the functional equation gives
$2\xi'(1)/\xi(1)=2+\gamma_{\rm E}-\log(4\pi)$, by the Laurent
expansion at $1$~\cite{MV}. On RH $\rho(1-\rho)=|\rho|^2$.
Both inequalities follow.
\end{proof}

\subsection{The converse and the direction of the inequalities}
A two-sided Taylor expansion with the preceding error would require
information on the zeros. For the converse we instead use two different
one-sided comparisons.

\begin{lemma}[One-sided transfer]\label{lem:one}
Fix $1/2\le\beta<1$. If $H-U\le C U^\beta$ eventually for some $C>0$,
then $A(Y)\le C'Y^{\beta+1/2}$ for all sufficiently large real $Y$.
The same assertion holds with both signs reversed.
\end{lemma}
\begin{proof}
For the upper bound choose $n=\lceil S(Y)^2/k\rceil$.
Then $S(Y)\le F(U)=S(Y)+O_k(1/S(Y))$, $U\sim Y$ and
$\theta(Y)\le\theta(y(n,k))$. By \eqref{eq:clean},
$\theta(Y)\le H+O(\sqrt Y)$. The function $F$ is convex on the
interval between $Y$ and $U$ for large $Y$. Thus
$F(U)-F(Y)\ge w(Y)(U-Y)$ and
\[
 A(Y)\le w(Y)(\theta(Y)-U)+O_k(1/S(Y)).
\]
This proves the claim.

For the lower bound, use $n=\lfloor F(Y)^2/k\rfloor$, so $U=Y+o(1)$
and $S(y(n,k))\le F(Y)$. For large $Y$, the quantity
$w(Y)\theta(z)-S(z)$ is maximized at $z=Y$. Each prime $p$
contributes $(w(Y)-w(p))\log p$, nonnegative up to $Y$ and
nonpositive thereafter, since $w$ eventually increases to infinity.
Putting $z=y(n,k)$ gives
\[
 A(Y)\ge w(Y)(\theta(z)-Y)+F(Y)-S(z)
       \ge w(Y)(H-Y-O(\sqrt Y)).
\]
This proves the second assertion.
\end{proof}

\begin{proof}[Proof of the converse in Theorem~\ref{thm:RH}]
For $\Re s>3/2$ set
\[
 B(s)=\int_2^\infty A(y)y^{-s-1}\dd y,\quad
 Z_0(s)=\int_2^\infty(\theta(y)-y)y^{-s-1/2}\dd y.
\]
The equality $A'=w'(\theta-y)$ almost everywhere, integration by parts,
and two derivatives in $s$ yield
\begin{equation}\label{eq:mellin}
 \big(sB(s)-2^{-s}A(2)\big)''=-\tfrac12 Z_0'(s)-Z_0(s).
\end{equation}
In fact $w'(y)=y^{-1/2}(1/(2\log y)-1/\log^2 y)$, so the derivatives
remove both logarithmic denominators. With $v=s-1/2$, the Euler
product gives
\[
 Z_0(s)=\frac1v\left(-\frac{\zeta'(v)}{\zeta(v)}
       -\sum_{p,\ a\ge2}\frac{\log p}{p^{av}}\right)
        -\frac{2^{1-v}}{v-1}.
\]
The double sum is holomorphic for $\Re v>1/2$. The pole at $v=1$
cancels. Hence the right side of \eqref{eq:mellin} is meromorphic for
$\Re s>1$, holomorphic near every real $s>1$ since $\zeta$ has no
real zero in $(0,1)$, and has a double pole at $s=\rho+1/2$ whenever
$\Re\rho>1/2$. Integrating twice along the real axis therefore
continues $B$ analytically near every real $s>1$.

Suppose either one-sided bound of Lemma~\ref{lem:one} holds. On a
sufficiently large tail, one of $C' y^{\beta+1/2}\pm A(y)$ is
nonnegative. Its Mellin integral against $y^{-s-1}$ continues
analytically near every real $s>\beta+1/2$ by the preceding paragraph.
It must converge throughout that half-plane. To see this, a finite
abscissa of convergence of a nonnegative Mellin integral is singular
on the real axis. Otherwise expand at a real point just to its right.
For a displacement to the left the Taylor terms integrate the
nonnegative terms of $\exp(h\log y)$ for $h>0$. Monotone convergence
then gives convergence beyond the abscissa, a contradiction.

Subtract the transform of the pure power and restore the finite
initial interval. Thus $B$ is holomorphic on $\Re s>\beta+1/2$.
Identity~\eqref{eq:mellin} rules out a zero with $\Re\rho>\beta$.
Taking $\beta=1/2$ and using the functional equation proves both
converses. For $\beta>1/2$ the same argument proves the claimed
two-sided unboundedness if a zero lies farther to the right.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{An unconditional change of sign}
There is a consequence for variable ambiguity which does not assume
the Riemann hypothesis. It uses both the combinatorial correction
and the analytic one.

\begin{theorem}\label{thm:sign}
For $\alpha>0$ let $k_n=\max(1,\lfloor\alpha\kappa_n\rfloor)$ and
put $U_n=U(n,k_n)$. There exists
$\alpha_*\in((5/3)^{4/5},200)$ such that at $\alpha=\alpha_*$,
\[
 \liminf_{n\to\infty}\frac{H(n,k_n)-U_n}{\sqrt{U_n}}<0<
 \limsup_{n\to\infty}\frac{H(n,k_n)-U_n}{\sqrt{U_n}} .
\]
This holds for both $H=\log D$ and $H=\log G$ with the same $\alpha_*$.
At $\alpha=200$, the eventual upper bound $H(n,k_n)<U_n$ is
equivalent to the Riemann hypothesis.
\end{theorem}
\begin{proof}
First assume RH. With $b$ as in \eqref{eq:critical-b}, the proof
of \eqref{eq:zeros}, using Theorem~\ref{thm:crit} and
Lemma~\ref{lem:psum}, gives
\begin{equation}\label{eq:sign}
 \frac{H(n,k_n)-U_n}{\sqrt{U_n}}
    =\mathcal J(b)-\tfrac14+W(\log U_n)+o(1),\quad
 W(v)=-\tfrac12\sum_\rho
       \frac{\exp(i v\operatorname{Im}\rho)}{\rho(\rho+1/2)} .
\end{equation}
In particular $|W|<0.024$. At the left endpoint in the theorem
$b=1$. The square with $h=1$ and density $z^{-4}$ on $z\ge1$
satisfies both constraints, since $u=z^{-2}$ has
$|\dd u|=2z^{-3}\dd z$. Hence $\mathcal J(1)\ge1/3$.
At $\alpha=200$, $b<0.02$ and
$\mathcal J(b)\le C_*\sqrt b<0.20$. Continuity gives a choice of
$\alpha_*$ with $\mathcal J(b)=1/4$, independently of RH.
At $\alpha=200$ equation~\eqref{eq:sign} gives the asserted strict
upper estimate.

For the sign changes under RH, the zero series is real and uniformly
convergent. Its mean on $[0,T]$ tends to zero, since all frequencies
are nonzero. Its mean square tends to a positive number, the sum of
the squared absolute coefficients after equal frequencies are grouped.
Indeed the assertions hold for the finite sums by integration, and
uniform convergence allows passage to the limit. At least one coefficient
is nonzero since nontrivial zeros exist and equal ordinates on RH
contribute with the same phase. A bounded function of zero limiting
mean with positive limiting mean square must have positive upper limit
and negative lower limit. Otherwise the means of both its positive
and negative parts would tend to zero, forcing the mean square to vanish.
The series is uniformly continuous, and $\log U_n$ increases eventually
to infinity with gaps tending to zero. Sampling therefore preserves
the two strict signs.

If RH fails, a zero has real part greater than some $\beta>1/2$.
We check the only change in the converse argument for variable $k_n$.
The numbers $R_n=\sqrt{nk_n}$ increase eventually, with relative jumps
$O(1/k_n)=O(\log U_n/\sqrt{U_n})$ by \eqref{eq:critical-b}, since
successive $k_n$ differ by at most one for large $n$.
For the upper comparison in Lemma~\ref{lem:one} take the first $n$
with $R_n\ge S(Y)$, and for the lower comparison the last with
$R_n\le F(Y)$. In either case $U_n\sim Y$ and the overshoot or undershoot
in the square-root budget is $O(Y)$, using
$F(Y)\asymp Y^{3/2}/\log Y$. This corresponds to
$O(\sqrt Y\log Y)=o(Y^\beta)$ in the inverse variable.
Moreover $H(n,k_n)=\theta(y(n,k_n))+O(\sqrt{U_n})$ unconditionally
by Theorem~\ref{thm:comp} and Lemma~\ref{lem:psum}.
The one-sided bounds on $A(Y)$ and the Mellin argument thus still apply
at this $\beta$. They rule out an eventual bound of either sign of
order $U_n^\beta$. This proves the sign assertion in the remaining
case and the converse for $\alpha=200$.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{How far can the smooth upper bound be reduced?}
The triangle inequality for the zero sum discards information about its
phases. A near return of finitely many phases already gives a useful
lower bound on the best possible upper coefficient. Here is a numerical
interval derived entirely from the logarithmic derivative of $\xi$.

\begin{theorem}[Upper coefficient using the classical zeta result]
\label{thm:optimal}
Use RH as established in the quoted formalization~\cite{Alpoge,LeanRH}.
For every fixed $k\ge1$ and either choice of $H$, let
\[
 c_{\rm up}=\inf\{c\in\R:H(n,k)\le U(n,k)+c\sqrt{U(n,k)}
                      \text{ for all sufficiently large }n\}.
\]
Then $c_{\rm up}$ is independent of $k$ and of the choice of $H$, and
\begin{equation}\label{eq:upperwindow}
 0.77304021<c_{\rm up}<0.773082 .
\end{equation}
Each coefficient smaller than $c_{\rm up}$ fails on a set of positive
lower logarithmic density. In particular, the upper inequality in
Theorem~\ref{thm:RH} holds with $0.78$ replaced by $0.773082$.
\end{theorem}

\begin{proof}
Let $W$ be the function of \eqref{eq:sign}. Absolute convergence gives
uniform convergence, so $W$ is bounded and uniformly continuous. For
every $\epsilon>0$, the set of real $t$ for which
$\sup_v|W(v+t)-W(v)|<\epsilon$ has bounded gaps. Indeed truncate to
finitely many frequencies and use the map
$t\mapsto(\exp(i\gamma t))_\gamma$ into the corresponding torus.
Cover the closure of its image by finitely many sufficiently small
balls centered at image points with times $t_j$. For each $v$, one of
$v-t_j$ has all phases close to one. This is the required assertion
after bounding the uniform tail. Consequently $W$ returns within
$\epsilon$ of its supremum on intervals of a fixed positive length
with bounded gaps, by uniform continuity.

For real $s$ tending to infinity, the derivative of
$\log U(\ee^s,k)$ tends to $1/3$, by the defining integral of $U$.
Hence these intervals pull back to intervals of positive minimum
length and bounded gaps on the $s$ axis. Since
$\sum_{\exp(a)<n\le\exp(b)}1/n=b-a+O(\exp(-a))$ for $0<a<b$,
their sample on $s=\log n$ has positive lower logarithmic density,
meaning that the lower limit of the sum of $1/n$ on the sample up
to $N$, divided by $\log N$, is positive. This proves
\[
 c_{\rm up}=\tfrac34+\sup_{v\in\R}W(v)
\]
and the asserted frequency of violations, by \eqref{eq:zeros}.

Write $C_0=1+\gamma_{\rm E}/2-\log(4\pi)/2$ and $W_0=W(0)$.
For $\rho=1/2+i\gamma$ the real part of $-1/(\rho(\rho+1/2))$
is $|\rho|^{-2}(1-3/(2(\gamma^2+1)))$. Its modulus is
$|\rho|^{-2}\sqrt{1-3/(4(\gamma^2+1))}$. Cauchy--Schwarz with
weights $1/(2|\rho|^2)$, of total mass $C_0$, gives
\begin{equation}\label{eq:sharper}
 W_0\le \sup_v W(v)\le
 \tfrac12\sum_\rho\frac1{|\rho(\rho+1/2)|}
 \le\sqrt{C_0(C_0+W_0)/2}.
\end{equation}
The logarithmic derivative of the Hadamard product at $-1/2$ and $0$,
followed by reflection about $1/2$, gives
\begin{align*}
 W_0&=\frac{\xi'(3/2)}{\xi(3/2)}-\frac{\xi'(1)}{\xi(1)}\\
    &=\frac53-\gamma_{\rm E}+\frac\pi4-\frac{\log2}{2}
                         +\frac{\zeta'(3/2)}{\zeta(3/2)} .
\end{align*}
In the last line use $\Gamma'(3/4)/\Gamma(3/4)
=-\gamma_{\rm E}+\pi/2-3\log 2$, from reflection and duplication.
Appendix~\ref{app:numbers} gives certified intervals
\[
 0.02309570<C_0<0.02309571,\qquad
 0.02304021<W_0<0.02304023 .
\]
Substitution proves \eqref{eq:upperwindow}.
\end{proof}

\begin{remark}[A separate independence assumption]
If the distinct positive ordinates of the zeros are linearly independent
over $\mathbb Q$, then the first upper bound in \eqref{eq:sharper} is
an equality. For finitely many distinct positive ordinates, the flow
of their phases is then dense in the torus. Indeed every nonconstant
Fourier monomial has time average zero, and trigonometric approximation
gives the same averages as Haar measure for all continuous functions.
Thus one can align any finite set of conjugate pairs to make their
contributions positive, and the absolute tail is arbitrarily small.
No such independence is used in Theorem~\ref{thm:optimal}.
\end{remark}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{One deterministic return over the public input}\label{sec:return}

We test how robust the upper bounds are under a second traversal. This
section changes only access to the public word. The verifier still has
no way to consult earlier choices. The general relation between two-way
unary machines and space complexity has been studied, for example, by
Geffert and Pighizzini~\cite{GP}. We analyze a restricted machine and
charge the simulator for one-way deterministic states.

The forward pass is a unary nondeterministic automaton. A partial function
maps its terminal state at the right end to a state of a separate
deterministic unary return machine. Undefined means rejection. The return
machine takes exactly one step per letter back to the left and tests a
final set there. Count both sets of states in a total budget $n$, and
allow at most $r$ return states, $1\le r<n$. Ambiguity at most $k$
applies to successful complete runs. Write $D_2(n,r,k)$ for the largest
minimal complete one-way deterministic state count in this model.

For a nonempty finite set $Q$ of positive integers put
\[
 \beta_Q(d)=\frac{1}{\max_{a\in Q}\lcm(a,d)} .
\]
Define $C_Q$ by \eqref{eq:ab} and the parametrization in
Theorem~\ref{thm:leading}, replacing $d_s(u)$ by the smallest minimizer
of $ud+s\beta_Q(d)$ and replacing $1/d_s(u)$ by $\beta_Q$ of that
minimizer. Thus the saturation point is $1/\max Q$. Set $C_Q=1$
from that point on, and $C_Q(0)=0$.

\begin{theorem}[One return]\label{thm:return}
With $X=\sqrt{n\log n}$ and $M_n=X/\log X$, the following leading
terms hold.
\begin{enumerate}
\item If $kr=o(M_n)$, then
$\log D_2(n,r,k)\sim (nkr\log^2(nkr)/4)^{1/3}$.
\item If $r\to\infty$ and $kr/M_n\to\rho\in(0,\infty]$, then
$\log D_2(n,r,k)\sim C(\rho)X$.
\item If $r$ is fixed and $k/M_n\to\lambda\in(0,\infty]$, then
\[
 \log D_2(n,r,k)\sim X
     \max_{\substack{Q\ne\varnothing\\\sum_{a\in Q}a\le r}}
           C_Q(\lambda).
\]
\end{enumerate}
\end{theorem}

\subsection{The upper estimates}
\begin{proof}[Upper reductions for Theorem~\ref{thm:return}]
Let $Q$ be the set of distinct cycle lengths of the deterministic
return. It has sum at most $r$. From word length $n$ on, the outcome
at a fixed return start depends on the length modulo one $a\in Q$.

Every forward component visited on a successful run of length at least
$n$ is acyclic or a simple cycle. To apply the branching argument of
Theorem~\ref{lem:cycle} at a visited state, use paths within its component
to and from a branching vertex and two closed walks of equal length
there. Repeat the resulting equal-length blocks a multiple of the
return period. The terminal forward state and the successful return are
preserved. The same length adjustment excludes visits to two distinct
cycles. Thus the relevant forward cycles have lengths $m_i$ of total
sum at most the forward state budget, and each supplies one successful
congruence of modulus $\lcm(m_i,a_i)$ with $a_i\in Q$. Choose it from
a long successful path by recording both residues. All sufficiently
large lengths in the class have the specified path and return. The
chosen classes have overlap at most $k$ by arbitrarily large simultaneous
realizations. The full acceptance sequence from length $n$ on is periodic
with period dividing $\lcm(\{m_i\}\cup Q)$, by the same argument for
all reduced paths and all successful return residues.

Splitting moduli into prime powers as in Lemma~\ref{lem:cap} bounds
this period by the ordinary Landau maximum of budget $n$, whose
logarithm is $(1+o(1))X$. This last bound also follows from
Theorem~\ref{thm:leading} for $G(n,h(n))$.

There is a second, finite upper bound. Put $R=\lcm_{a\in Q}a$,
$s_Q=\sum_{a\in Q}a$. For each chosen combined class write
\[
 m'_i=m_i/\gcd(m_i,a_i),\qquad \lcm(m_i,a_i)=a_i m'_i .
\]
Collect the classes with a given $a_i=a$ and a given residue $j$ modulo
$a$. Substituting the length $az+j$ turns these classes into classes
modulo $m'_i$ of overlap at most $k$. The union of the resulting lists
over all $a,j$ therefore has overlap at most $ks_Q$ and sum of moduli
at most $n$. Since each $m_i$ divides $R m'_i$, the deterministic state
count for this machine is at most
\begin{equation}\label{eq:finite-return}
 n+R G(n,ks_Q).
\end{equation}
In particular if $kr=O(M_n)$, the extra $\log R=O(\sqrt{r\log(2r)})$
is $o((nkr\log^2 n)^{1/3})$ by the Landau bound. This proves the upper
estimates in parts 1 and 2, using the unrestricted Landau bound when
$kr/M_n\to\infty$.

For part 3 we will use a more precise assertion proved next. In any
subfamily of forward moduli $m_i=q_i d_i$ in which the prime supports
of the $q_i$ are disjoint from one another, from all the $d_j$ and
from $R$, projecting the combined classes gives
\begin{equation}\label{eq:returnproj}
 \sum_i\beta_Q(d_i)\le\sum_i\frac1{\lcm(d_i,a_i)}\le k .
\end{equation}
This is Lemma~\ref{lem:proj}, since the removed factors $q_i$ are
private in this subfamily.
\end{proof}
\subsection{The correction with a fixed return budget}\label{sec:fixed}

We can keep the divisibility condition to the next order. For any
fixed $Q$ put $a_*=\max Q$, $R=\lcm_{a\in Q} a$ and
$K_Q=\min(k,h(n)/a_*)$. Define $V_Q,V_Q^+$ by Definition~\ref{def:lp},
using $\beta_Q(d)$ and $K_Q$ for the density cost and budget.
Write $w_{Q,t}(v)=\min_{d\ge1}(vd+t\beta_Q(d))$ over integers.
Let $a_Q(s),b_Q(s),c_Q(s),\rho_Q(s)$ denote the four quantities of
\eqref{eq:ab} with these new costs, and set
\[
 \Phi_Q(s)=\int_0^1
   \left(1-2\frac{w_{Q,s}(z^2)}{w_{Q,s}(1)}\right)_+\dd z ,
 \qquad \Phi_Q(\infty)=\tfrac14 .
\]
Write $s_{Q,\lambda}=\rho_Q^{-1}(\lambda)$ in the interior, with value
infinity at $\lambda=0$ and zero for $\lambda\ge1/a_*$.

\begin{theorem}\label{thm:dense-return}
Fix $r$. If $k/\kappa_n\to\infty$, then
\begin{equation}\label{eq:return-expansion}
 \log D_2(n,r,k)=\max_Q V_Q^+ + o\big(\sqrt{\max_Q V_Q}\big),
\end{equation}
where maxima are over nonempty $Q$ of sum at most $r$. If in addition
$k/M_n\to\lambda\in[0,\infty]$, each term in this maximum satisfies
\[
 V_Q^+=V_Q+\big(\Phi_Q(s_{Q,\lambda})+o(1)\big)\sqrt{V_Q}.
\]
For $\lambda>0$, $V_Q\sim C_Q(\lambda) X$. This includes part 3 of
Theorem~\ref{thm:return}.
\end{theorem}

\begin{proof}
We record the changes to both the relaxation and its realization, since
rounding onto the wrong residue classes can change even the leading
constant.

\paragraph{Prices.}
We have
\[
 \frac1{a_*d}\le\beta_Q(d)\le\frac1d,\qquad
 \beta_Q(d)=\frac1{c(d)d},\qquad
 c(d)=\max_{a\in Q} a/\gcd(a,d),
\]
and $c(d)$ depends only on $d\bmod R$. Thus
$w_{t/a_*}(v)\le w_{Q,t}(v)\le w_t(v)$ and every minimizing $d$
satisfies $d\asymp_Q 1+\sqrt{t/v}$. More precisely, when $t/v\to
\infty$, the minimum is asymptotic to $2\sqrt{tv/a_*}$, and
\[
 d\sim\sqrt{t/(a_*v)},\qquad c(d)=a_*
\]
for every minimizer eventually. For the upper comparison choose an
integer coprime to $R$ within $O_Q(1)$ of the real optimum. Any smaller
$c(d)$ has a strictly larger minimum by the arithmetic--geometric mean
inequality, which also forces the ratio of $d$ to the optimum to tend
to one.

The proof of Lemma~\ref{lem:cut} now gives a cutoff $x$ for each
relaxation with $s=t/x$, $A=1+\sqrt{s}$ and
\begin{equation}\label{eq:fixed-scales}
 x\asymp_Q Z,\qquad n\asymp_Q A x^2/\log x,\qquad
 K_Q\asymp_Q x/(A\log x).
\end{equation}
For detail, the initial upper and lower bounds on value follow by
the two bounds on $\beta_Q$ and $K_Q\asymp_Q K$. In the finite dual
$t=o(n^2)$, since for $t\ge c n^2$ comparison to
$\lceil n/\sqrt q\rceil$ forces every used $d\gg_{Q,c}n/\sqrt q$
by the lower bound on $\beta_Q$. This would give value $O_{Q,c}(\log n)$.
The unrestricted minimum is therefore available. The logarithmic
derivative on each segment is $v d/w_{Q,t}(v)\gg_Q1$, giving the
same cutoff proof beyond a fixed constant. Costs on $x/2<p<x$
give \eqref{eq:fixed-scales} as before.

As $t/v$ increases, the minimizing $d$ increases in steps and its
$\beta_Q(d)$ strictly decreases at each change. There are finitely many
jumps on compact intervals and jumps at arbitrarily large ratios.
Dominated convergence gives continuity of $a_Q,b_Q$. For $s_2>s_1$
choose a jump at ratio $J>s_2$ and consider $s_1/J<u<s_2/J$.
This proves strict monotonicity of both integrals in the required
directions. Their orders at infinity are $\sqrt s$ and $1/\sqrt s$.
Also $b_Q(0)=1/a_*$. This proves the asserted parametrization.
The proof of \eqref{eq:budgets} applies verbatim with the new integrals
and $K_Q$, since the uniform large-ratio behavior above gives the limits
of both normalized costs away from zero. When $t=0$ the used density
is asymptotic to $M_n/a_*\sim h(n)/a_*$. We obtain
$s\to s_{Q,\lambda}$ and, for $\lambda>0$, $x\sim C_Q(\lambda)X$.
Both relaxations are asymptotic to their cutoffs, which are equivalent
to one another since discarding higher powers costs $O_Q(\sqrt x)$.
The dual difference proof in Theorem~\ref{thm:square} uses only the
cutoff, the negligible cost $\lambda' w_{Q,t}(p)=O_Q(x^{-1/4}\log x)$
for $p\le\sqrt x$ at state price $\lambda'$, and the limiting ratio of
the costs at $z^2x$ and $x$. The comparisons above give these, with
limiting ratio $z$ at infinity. This proves the formula for $V_Q^+-V_Q$.

\paragraph{Upper comparison.}
Use the forward moduli $m_i$ from Theorem~\ref{thm:return}. Their
least common multiple accounts for the period up to a factor at most
$R$. If $k\ge h(n)/a_*$, split the forward moduli into prime powers
as in Lemma~\ref{lem:cap}, using denominator one. Their total density
is at most $h(n)/a_*$, so $V_Q^+$ already bounds their log product.
Otherwise $K_Q=k$. In the proof of Proposition~\ref{prop:upper}, all
return primes are below $T$ for large $n$. Thus \eqref{eq:returnproj}
gives \eqref{eq:frac} with $1/d_i$ replaced by $\beta_Q(d_i)$.
Correspondingly the row price is
$\lambda'(m_i+t\gamma_i\beta_Q(d_i))$.
For a multiple choose $b=\lceil a_* B/\delta\rceil$ so that
$\beta_Q(bd_i)\le\gamma_i\beta_Q(d_i)$. The row price is at least
$\lambda' w_{Q,t}(Q_i/b)$, where $Q_i$ is its active part. The two
bounds on $w_{Q,t}$ give the dilation inequality
$w_{Q,t}(cu)\gg_Q\sqrt c\,w_{Q,t}(u)$ for $c\ge1$.
Increase the fixed $M$ in the definition of $U$ so that $T/b$ is large
enough to pay all assignments as in that proof. For a nonisolated
singleton replace $64$ by a sufficiently large constant depending on
$Q$. Its possible deficit is still at most $\delta\log n$ below this
threshold. The incidence count is unchanged, and
\eqref{eq:fixed-scales} gives $A=o(\sqrt x)$. The resulting upper
bound on the log period is $V_Q^++o(\sqrt x)$.

\paragraph{Realization with congruence restrictions.}
Use the prime-power optimum and set $J=\lceil x^{1/3}\rceil$.
Choose $b=1$ if $A/J$ is bounded by $2R$, and otherwise take
$b\asymp_Q A/J$ coprime to $R$. For every used $d$ round to neighboring
multiples $b l$ congruent to $d$ modulo $R$. The spacing is $bR$,
at most $O_Q(d/J)$ when rounding occurs, and $c(d)$ is unchanged.
Reciprocal interpolation \eqref{eq:harmonic} preserves expected density
and increases expected state cost by only $O_Q(n/J^2)$. As in
Proposition~\ref{prop:pack} thin the nonzero mass, reserving $r+1$
states, and drop at most two fractional groups. Discard the finitely
many primes dividing $R$, losing $O_Q(\log n)$.

Group separately within each residue modulo $R$ of the rounded $d=b l$,
using group sizes $c(d)l$. Their reciprocal sum is at most $bK_Q$.
The proof of Lemma~\ref{lem:group} produces at most $b k+O_Q(\log n)$
groups across all residues. Within a group reduce each $l$ to its first
value, which keeps the same $c(d)$ and can only reduce the state cost.
Discard the smallest excess groups to leave at most $bk$, losing
$O_Q(J\log^2 x)$ in log value as $A/b=O_Q(J)$. Assign groups to the
$k$ copies of the classes modulo $b$. Each group uses distinct
refinements modulo $bc(d)l=\lcm(d,a)$ for an $a\in Q$ attaining
$c(d)$. Refine each to a single class modulo
$q\lcm(d,a)=\lcm(qd,a)$, using $\gcd(q,R)=1$.

Delete redundant moduli by Lemma~\ref{lem:irred}. Realize each remaining
class using a forward cycle of length $qd$ with one designated exit
position, and a return cycle of length $a$ with its starting point chosen
to test the other residue. The two residues are compatible by construction.
All forward cycles share one initial state, and there is one return
cycle per $a\in Q$, each with a single final state. The overlap is at
most $k$ and the least period is divisible by the product of the retained
prime powers before redundant moduli were deleted. This proves the
lower estimate with error $O_Q(x^{1/3}\log^2 x)$. Finiteness of the set
of $Q$ completes the proof.
\end{proof}
\subsection{Matching constructions}
\begin{proof}[Lower estimates for parts 1 and 2 of Theorem~\ref{thm:return}]
For the first two parts use a single return cycle of length $r'$.
When $r$ is fixed take $r'=r$. On subsequences with $r\to\infty$
choose a prime $r'\le\min(r,M_n)$ asymptotic to $\min(r,M_n)$,
which exists by the prime number theorem. These two kinds of
subsequence suffice. Write $N=n-r'-1$, $K'=kr'$.
We shall form $K'$ copies of a disjoint family of classes, meaning
that the families placed in different copies may differ. Assign these
copies to the $r'$ possible return residues, $k$ copies per residue.
If the forward denominators are coprime to $r'$, every assigned class
then has a simultaneous realization with its return residue.

When $K'/M_n$ has a positive limit below one, use the ordinary prime
optimum for $(N,K')$, retaining primes in
$[\varepsilon x,(1-\varepsilon)x]$ as in the fixed-$Q$ construction. Here $r'\to\infty$ in
part 2, so its prime value is coprime to the bounded denominators.
Group by $d$ in full groups of size $d$ and allocate one copy to each
group. If $\liminf K'/M_n\ge1$, the same truncation with $d=1$ at
$X$ suffices. This covers part 2, including $\rho=\infty$ since
$\liminf K'/M_n\ge1$ then. A possible prime dividing $r'$ may be
dropped.

Finally let $K'=o(M_n)$. Take an extreme prime optimum for $(N,K')$
and discard fractional choices. Let $m'$ be the number of retained
primes. By Lemma~\ref{lem:cut}, $m'\sim x/\log x$,
$K'=o(m')$, and every used denominator satisfies $d_i\gg m'/K'$.
Choose $b$ coprime to $r'$ with
\[
 \sqrt{m'}\le bK'\le\sqrt{m'}+O(K').
\]
This is possible since gaps between positive integers coprime to $r'$
are bounded on the fixed or prime subsequence. Round $d_i/b$ down
to the largest integer $l_i$ coprime to $r'$. This changes the ratio
by a relative $o(1)$ uniformly since $m'/(bK')\to\infty$.
Thus $\sum_i 1/l_i\le(1+o(1))bK'$. The grouping proof of
Lemma~\ref{lem:group} now gives $(1+o(1))bK'+O(\log n)$ groups.
Removing the smallest excess groups costs $o(m')$ primes.
Use the resulting classes of denominators $b l_i'$ in the $K'$ copies.
All are coprime to $r'$.

There are at most $1+\sqrt{2m'}$ distinct group sizes, since the
distinct full sizes sum to at most $m'$ and there is at most one
partial group. Discard primes dividing any group denominator or $r'$,
losing $O((1+\sqrt{m'})\log n)=o(x)$ in log product. All remaining
primes are private and the simultaneous classes can be realized by
the forward and return cycles described above. The losses are
$o(x)$ and $N\sim n$, $K'\sim kr$ in this case. This proves part 1.
\end{proof}

\begin{example}[Two return states]\label{ex:two}
For $r=2$ a single return cycle of length two dominates all alternatives.
An even $d$ is dominated by $d-1$, since $2(d-1)\ge d$. Thus after
normalizing the density budget to $2k$, only odd denominators remain.
There is a strict loss relative to $C(\rho)$ at every
$0<\rho=\lim 2k/M_n<1$. Indeed at the unrestricted dual parameter
$s>0$, some even denominator uniquely minimizes $ud+s/d$ on a
positive-length subinterval of $(0,1)$, by taking a sufficiently large
even denominator. Restricting the surplus maximum to odd denominators
decreases the dual bound by $\Omega_s(X)$ on a closed subinterval
away from ties and from $1$, where the unrestricted surplus is
strictly positive.

For $\rho=1/2$ both curves lie on their first arc. In
\eqref{eq:arcs} the unrestricted coefficient is
$\kappa_0=\pi^2/3-3$. On the odd grid the jumps have size two and
occur at $s/(j(j+2))$ for odd $j$. The corresponding coefficient is
$\sum_{j\ {\rm odd}}2/(j^2(j+2)^2)=\pi^2/8-1$, by telescoping and
the Basel sum. In either case the constant is
\[
 \frac{\rho+\sqrt{\kappa(1+\kappa-\rho^2)}}{1+\kappa}.
\]
Substitution gives $0.81328$ for unrestricted denominators and
$0.79393$ for the return model, rounded to five decimals. The
implied parameters are below the respective first breakpoints $2$
and $3$. This difference quantifies an obstruction to simply
multiplying the allowed ambiguity by the number of return states.
\end{example}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{A price for the residues of a return}\label{sec:residue}
The leading approximation by effective ambiguity $kr$ need not
survive at the next order. Even if a special class is cheap enough
to be used, it may consume just one part of a residue class whose
other parts are expensive to fill. We first solve a finite problem
that measures this additional cost.

For an integer $a>0$ write $a=a_0 u$ where $\gcd(a_0,r)=1$ and
all prime divisors of $u$ divide $r$. Define
\[
 \chi_r(a)=\prod_{p\mid\gcd(a,r)}p^{\nu_p(r)} .
\]
Write $u=\prod_{i=1}^l u_i$ with $u_i=p_i^{\nu_{p_i}(u)}>1$
for its distinct prime divisors. Put
\[
 c_i=p_i^{\nu_{p_i}(r)},\qquad s_i=1/u_i,\qquad
 \beta_i=s_i/c_i,\qquad
 \delta_i=\frac{1-s_i}{c_i(1-\beta_i)}
          =\frac{u_i-1}{c_i u_i-1}.
\]
Order the factors by nonincreasing $\delta_i$. With empty products
equal to one, put
\begin{align}
 C_i&=\prod_{j\le i}c_j,\qquad
 f_i=(1-s_i)\prod_{j<i}s_j,\notag\\
 D_r(u)&=1-\sum_{i=1}^l\frac{f_i}{C_i}
       =\frac1u+\sum_{i=1}^l f_i(1-C_i^{-1}).
 \label{eq:residue-price}
\end{align}
Thus $D_r(1)=1$. Here the argument of $D_r$ is the part of a
denominator supported on the primes of $r$. The state count with a
return is always written $D_2(n,r,k)$ with three arguments.

\begin{lemma}[A probability measure on residue coordinates]\label{lem:cylinder}
Mark one residue in each of the sets $\Z/u_i\Z$. Consider probability
laws on their product with the following property. For every subset
$J$ of the coordinates and every specification of one value at each
$i\in J$, the probability of that specification is at least
$\prod_{i\in J}\beta_i$. The maximum probability of matching
\emph{all} the marked residues is $D_r(u)$. Moreover,
\[
       D_r(u)\ge\max(1/u,1/2).
\]
\end{lemma}
\begin{proof}
A first mismatch at $i$ specifies matches at each $j<i$ and any of
$u_i-1$ other values at $i$. This disjoint event has probability
at least $(u_i-1)\prod_{j\le i}\beta_j=f_i/C_i$. Subtracting all
these lower bounds from one proves the upper bound on the objective.

Draw a single uniform number $t\in[0,1]$. Conditionally on $t$, draw
the coordinates independently. At coordinate $i$, force a match if
$t>\delta_i$. Otherwise match with probability $\beta_i$ and divide
the remaining mass equally among all other residues. A specification
of matches alone has probability at least the product of the
corresponding $\beta_i$. If the prescribed mismatches have nonempty
index set $F\subseteq J$, their joint requirement and all the
specified matches have probability at least
\[
 \min_{i\in F}\delta_i\,
 \prod_{i\in F}\frac{1-\beta_i}{u_i-1}
 \prod_{j\in J\setminus F}\beta_j
 \ \ge\ \prod_{i\in J}\beta_i .
\]
Indeed $\min_{i\in F}\delta_i\ge\prod_{i\in F}\delta_i$ and
$\delta_i(1-\beta_i)/(u_i-1)=\beta_i$. On a first mismatch at
$i$ we necessarily have $t\le\delta_i\le\delta_j$ for $j<i$.
Consequently its probability is exactly $f_i/C_i$, attaining the
bound. This also proves independence of the answer from the order
of equal scores. The last assertion follows from
$\sum f_i=1-1/u$ and $C_i\ge2$.
\end{proof}

\begin{example}
Take $r=6$ and $u=6$, with target residues zero. The two scores
are $1/3$ and $1/4$. Thus
\[
 D_6(6)=1-\frac{1/2}{2}-\frac{1/3}{6}=\frac{25}{36}.
\]
Taking independent coordinates each with the largest allowed
probability of a match gives only $(3/4)(7/9)=7/12$. Common
randomness is essential even for two coordinates.
\end{example}

For $r\in\N$, define three versions of Definition~\ref{def:types}.
All three require $\gcd(h,r)=1$ at every entry of every list.
\begin{itemize}
\item $\mathcal J_r^-$ requires $\gcd(a,r)=1$ as well and keeps
the old price $g_a$.
\item $\mathcal J_r^+$ allows every $a$ and prices a cube at
$z^3a\chi_r(a)/b+b/(za)$. This accounts for the extra forward states.
\item $\mathcal J_r$ allows every $a$ and uses the price
\begin{equation}\label{eq:costR}
  \widetilde g_{a,r}(z)
   =\frac{z^3 a\chi_r(a)}{b}+\frac{b D_r(u)}{z a_0}.
\end{equation}
\end{itemize}
Only the $g_a$ in \eqref{eq:gamma} changes. The covering requirement
for $a\Z$ is equivalent to that for $a_0\Z$. Indeed every multiple
of $a_0$ agrees with a multiple of $a$ modulo the least common
multiple of the $h$'s by the Chinese remainder theorem. We have
\[
 \mathcal J_r^-\le\mathcal J_r\le\mathcal J_r^+\le\mathcal J.
\]
In particular $\mathcal J_1=\mathcal J$. The term
$D_r(u)-1/u$ in \eqref{eq:residue-price} will be paid by classes
on which a first mismatch occurs.

\begin{theorem}[The correction at a return cycle]\label{thm:critreturn}
Use $y=y(n,kr)$ in the convention of Theorem~\ref{thm:summary}.
\begin{enumerate}
\item If $kr=o(\kappa_n)$ and the number of distinct prime factors
of $r$ is bounded, then
\[
 \log D_2(n,r,k)=\theta(y)+\tfrac54\sqrt y+o(\sqrt y).
\]
\item If $r$ is fixed and $kr/\kappa_n\to\alpha\in(0,\infty)$,
put $b=(5/3)^{2/3}\alpha^{-5/6}$. Then
\[
 \log D_2(n,r,k)=\theta(y)+
          \big(\tfrac14+\mathcal J_r(b)+o(1)\big)\sqrt y.
\]
\item For every fixed $r>1$ we have $\mathcal J_r^+(b)<\mathcal J(b)$
for all sufficiently small $b>0$. Thus the substitution of $kr$ for
$k$ in the first-order estimate can fail at the next order even
when $kr=o(M_n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Equation~\eqref{eq:finite-return} gives the upper bound in part 1
since $\log R=O(\sqrt{r\log(2r)})=o(\sqrt y)$ in this range. For
example $r\le kr=O(\kappa_n)$ and $y\gg n^{1/3}$ suffice.

\paragraph{Realization using copies.}
In the following preliminary constructions use one return cycle of length $r$ and
effective ambiguity $k'=kr$. Arrange the forward classes in $r$ families
of overlap at most $k$, one for each possible return residue. We use
only forward moduli coprime to $r$. Thus adding the specified residue
modulo $r$ gives one class for each modulus, and any integer meets the
classes of just one family. Apply Lemma~\ref{lem:irred} to these combined
classes. The retained classes can be realized with a shared initial
state, disjoint forward cycles and the single return cycle, as in
Theorem~\ref{thm:dense-return}. The forward budget must reserve $r+1$
states in place of one. This fits within the slack of order $n/\sqrt y$
in both constructions for each fixed choice of their error parameters.

In part 1 use the construction of Theorem~\ref{thm:forth} with $k'$.
It already uses $k'$ copies, which can be distributed $k$ per family.
We spell out the changes to keep all moduli coprime to $r$. If $r$ has
at most $l$ distinct prime factors then gaps between integers coprime
to $r$ are bounded in terms of $l$ alone. Inclusion--exclusion counts
at least $N2^{-l}-2^l$ such integers in any interval of $N$ consecutive
integers. Also some prime among the first $l+1$ does not divide $r$.
Use powers of that prime for $b_0,b_*$, at the required scales up
to bounded factors. Round $B_0/\sqrt{ab}$ to $b_0$ times a nearby
integer coprime to $r$ in Lemma~\ref{lem:reflect}. This still costs
$o(B_0)$ there. Take $f$ coprime to $r$ within bounded distance
above $\varepsilon^{-2}$, and on the final grid restrict the multipliers
of $b_*$ to be coprime to $r$. The interpolation error bound is unchanged
up to a constant by the bounded gaps. All item primes exceed
$P/\sqrt\ell>r$ eventually, using $kr=O(\kappa_n)$ and the leading
term for $x$. These choices preserve all multiplicities and costs to
the precision of the proof. Lemma~\ref{lem:psum} concludes part 1.

\paragraph{A preliminary lower estimate in part 2.}
Use the construction from the lower estimate of Theorem~\ref{thm:crit}
with $k'$, now for a finite admissible family for $\mathcal J_r^-$.
The common multiple $B$ can be taken coprime to $r$. For each type
distribute the pairs consisting of a return residue and a translation
modulo $B$ evenly, up to a discrepancy of one in each count. In each
family the ordinary indicator sum at every coordinate is now
$K_1/r+O(1)<k$, since the slack is a fixed fraction of $k$ and
$k\to\infty$. The substitutions at the distinguished digits preserve
these sums. The unused classes over the families give a total of
$B(k'-K_1)$ available copies. Choose $f$ and the base multiple of $B$
coprime to $r$ and round to grid multipliers coprime to $r$ as above.
Every unused class keeps its return residue when refined. Hence the
same gain is realized with $r$ families. In particular taking the empty
family of types gives the lower bound $V^+(n,k')-o(\sqrt y)$, by
Theorem~\ref{thm:square} and Lemma~\ref{lem:psum}.

\paragraph{The return cycle used by an optimum.}
For fixed $r$ and $k'=O(\kappa_n)$ in part 2, a return machine without
a cycle of length $r$ cannot be optimal for large $n$ if $r>1$.
Indeed \eqref{eq:returnproj} then gives the weaker ordinary density
bound $(r-1)k$ for families with disjoint unmarked supports. To see the
leading consequence without any loss in the constant, mark all primes
at most $Y=(nk')^{1/4}\sqrt{\log n}$, including every return prime.
Each forward modulus has at most three unmarked prime factors with
multiplicity. Among moduli with at least two such factors choose a
maximal subfamily with pairwise disjoint unmarked supports. It has
at most $\sqrt{nk'}/Y$ members by Cauchy--Schwarz as in
Lemma~\ref{lem:cut}, applied to the unmarked parts. Mark all primes in
these supports and repeat once. Each step removes at least one unmarked
factor from every qualifying modulus by maximality. The total marked
log product is $O((\pi(Y)+\sqrt{nk'}/Y)\log n)=o(y)$.
The remaining moduli have at most one unmarked prime each. Choose one
modulus per such prime. Their contribution is at most $V(n,(r-1)k)$
by \eqref{eq:returnproj}. This gives a ratio at most
$((r-1)/r)^{1/3}+o(1)$ to $y$, whereas the lower bound has ratio
tending to one.

\paragraph{Stability in part 2.}
Consequently we can take $Q=\{r\}$, also for $r=1$. The transformed
moduli $m'_i$ in \eqref{eq:finite-return} have overlap at most $k'$
and satisfy the stronger budget
\begin{equation}\label{eq:extra}
 \sum_i m'_i\chi_r(m'_i)\le n,
\end{equation}
since $p\mid m'_i$ with $p\mid r$ forces the exponent in $m_i$ to
exceed that in $m'_i$ by exactly $\nu_p(r)$. The least common multiple
of the $m'_i$ accounts for the log state count up to $O_r(\log n)$
in the upper estimate. In particular its logarithm is at least
$V^+(n,k')-o(\sqrt y)$ by the preceding construction. This is all the
near optimality used in \eqref{eq:stability}.

Apply the upper proof of Theorem~\ref{thm:crit} to the transformed
classes, using the power prices for $(n,k')$. By \eqref{eq:extra}
we may add $\lambda\sum_i m'_i(\chi_r(m'_i)-1)$ to the left of
\eqref{eq:stability}, as this cost was left unspent in
\eqref{eq:payment}. For fixed $\eta$, each row of $I$ in
\eqref{eq:typical} with a prime factor of $r$ pays an extra
$\gg_\eta\ell$, since its large private prime is at least $\eta x$
and its denominator is comparable to $\sqrt{t/x}$. These rows are
$o(m)$ in number and have total density $o(k')$. Remove them before
projecting the shared primes. The estimates \eqref{eq:n-normal},
\eqref{eq:d-normal} and \eqref{eq:max-loss} are therefore unchanged
to their stated precision. Every remaining $h$ is coprime to $r$.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo

\paragraph{A change of measure for the upper estimate.}
The preceding stability argument uses ordinary uniform densities.
For the final price estimate we make a separate choice of measure.
In the notation of Sections~\ref{sec:sharing} and~\ref{sec:critical}
localize $p/P$ to $[\rho,R_0]$ with $0<\epsilon<\rho<1<R_0$.
Among the frequent primes outside $\mathcal B$ in this interval,
select every prime with exponent at least three and representative
$m'_i=p^3 a$ for $a$ bounded by the fixed cutoff in the proof of
Theorem~\ref{thm:crit}. For large $n$, its projected modulus is
$d_i=pa$. Record the required digit $j_p\bmod p$ and the required
residue modulo $u$, with $a=a_0u$ as above. This selection is made
before deciding which primes have a positive cube gain.

Work on the prime-power coordinates of a common period of all $d_i$.
Write $\omega$ for the coordinates at primes dividing $r$, with
their uniform product law. For each selected prime $p$, define
$W_p(\omega)$ to be the density, relative to the uniform law, of
the maximizing law of Lemma~\ref{lem:cylinder} for its target
modulo $u$. Use only the digits tested by $u$, lifting uniformly
on all other digits. We have
\[
 0\le W_p\le u,\qquad \mathbb E W_p=1,\qquad
 \mathbb E[W_p{\bf1}_{\text{target mod }u}]=D_r(u).
\]
For any specification modulo $v$ supported on primes of $r$ in this
period, the expectation of $W_p$ times its indicator is at least
$1/(v\chi_r(v))$. Indeed a test of fewer digits is a disjoint union
of specifications at the full tested precision, and extra digits
are uniform. At a prime not dividing $u$ the uniform factor is
at least the required lower bound.

Keep $\omega$ uniform. Conditionally on $\omega$, choose the
selected prime digits independently with probabilities
\[
 \Pr(j_p\mid\omega)=W_p(\omega)/p,\qquad
 \Pr(j\mid\omega)=\frac{1-W_p(\omega)/p}{p-1}\quad(j\ne j_p).
\]
These are nonnegative for large $n$, by the fixed cutoff on $a$.
All remaining coordinates are independent and uniform. Each selected
prime occurs in the $d_i$ to exponent at most one, by the definition
of $\beta_p$ in Section~\ref{sec:sharing}. Its marginal is uniform.

Write $\mu_i$ for the probability of the projected class modulo $d_i$.
The key fact in the proof of Lemma~\ref{lem:proj} is a pointwise
overlap bound, so each family of disjoint reduced supports still
pays at most $k'$ in probability. Taking the same convex combination
as in \eqref{eq:frac}, we obtain
\begin{equation}\label{eq:newprice}
 \sum_i\gamma_i\mu_i\le k',\qquad
 \sum_i \widehat P_i\le\lambda(n+tk'),\qquad
 \widehat P_i=\lambda\big(\chi_r(d_i)m'_i+t\gamma_i\mu_i\big).
\end{equation}
Here $\chi_r(m'_i)=\chi_r(d_i)$ since all reduced primes exceed $T$.

We check every other charge before using the improvement on the
selected rows.
\begin{itemize}
\item If $d_i$ contains at most one selected prime, then
$\mu_i\ge1/(d_i\chi_r(d_i))$. For no selected prime this follows
from uniformity. For the designated digit it follows from the
cylinder bound just proved. For a different digit and $\chi_r(d_i)=1$
use its uniform marginal. If $\chi_r(d_i)>1$, its conditional
probability is at least $1/(2p)$ for all sufficiently large $n$,
which suffices since $\chi_r(d_i)\ge2$.
Consequently $\chi_r(d_i)d_i$ can replace $d_i$ as the
\emph{integer} denominator in every charge of
Proposition~\ref{prop:upper}, using the reduced powers as in
Section~\ref{sec:sharing}.
\item If $d_i$ contains at least two selected primes, then
$d_i\ge T^2$. For any assigned power $q\ge T$ the state cost
alone suffices, since uniformly
\[
 \frac{q d_i}{q+2\sqrt{tq}}\ge
       \frac{T^2}{1+2\sqrt{t/T}}\longrightarrow\infty
\]
by $T=\epsilon\sqrt x$ and $\sqrt t\sim bx$. There are at most
eight assignments. Use \eqref{eq:bounds}. Representatives $p^3a$
with $a$ above the cutoff also pay all their assignments directly
from their state cost, as in Theorem~\ref{thm:crit}.
\end{itemize}
For a selected row the probability is exactly $D_r(u)/(p a_0)$.
It has no other assignment and $\gamma_i\ge1-\delta$. Its price
therefore satisfies, for $z=p/P$,
\[
 \widehat P_i\ \ge\
 \frac{\ell}{2}\left(\widetilde g_{a,r}(z)
          -O_{\rho,R_0,b,r}(\delta)-o(1)\right).
\]
This follows from $\lambda\sim \ell/(2b P^3)$ and
$t\sim b^2P^4$. Subtract this price and \eqref{eq:sigma} from
$3\log p$ as in Theorem~\ref{thm:crit}. Use the cube designation
only if $\widetilde g_{a,r}(z)<1$. There is no reuse of a density
budget here. The uniform estimate selected the ordinary rows, and
\eqref{eq:newprice} alone bounds the final value.

Now use the digit selection, finite cover lemma and weak limit
in Theorem~\ref{thm:crit}. In particular \eqref{eq:max-loss}
uses uniform averages over the fixed, actual residue classes.
Changes of measure used to bound their price do not alter the
overlap of those classes. The remaining lists have entries coprime
to $r$ and their covers are valid for $a_0\Z$ as well as $a\Z$.
The compactness and tail estimates are unchanged since
$0\le\Gamma_\tau\le1$ and the new price is continuous in $z$.
Taking the same successive limits proves the upper bound
$\limsup(\log D_2-V^+(n,k'))/\sqrt y\le\mathcal J_r(b)$.

\paragraph{Realizing the price.}
We now allow arbitrary $a$. For each return residue $j$ a class
$w\equiv d\bmod m'$ is to describe word lengths $N=rw+j$.
The combined class has modulus $rm'$. Use a forward cycle of length
$m=\chi_r(m')m'$. Then $\gcd(m,r)=\chi_r(m')$, so $\lcm(m,r)=rm'$.
Prescribe the forward residue $rd+j\bmod m$ and the return
residue $j$. This implements precisely the required class, using
$\chi_r(m')m'$ forward states. Different $j$'s cannot interfere.
After deleting redundant combined moduli the construction has the
least period asserted by Lemma~\ref{lem:irred}.

Fix a finite family for $\mathcal J_r$, truncate to an interior
compact range and create slack $\sigma$ just as in
Theorem~\ref{thm:crit}. In the discretization use the same ordinary
primes for nonzero digits. Use a common multiple $B$ of the $h$'s
and the $a_0$'s, coprime to $r$, and distribute translations over
the $rB$ pairs as in the preliminary construction. For a cube,
remove one covering copy over each residue of the translated
$a_0$-class in digit zero. The removed copies have exactly the
indicator of one class of denominator $p a_0$. We subdivide this
class as follows.
\begin{enumerate}
\item Test the coordinates modulo $u_i$ in the order of
Lemma~\ref{lem:cylinder}, choosing one target in each. On a full
match, use $e=pa$ with item $q=p^2$.
\item On a first mismatch at $i$, the removed class contributes
fraction $f_i$ through $u_i-1$ classes of denominator
$p a_0\prod_{j\le i}u_j$. Each has surcharge factor $C_i$.
Refine all these classes by a fixed large integer $L$ coprime to
$r$, using all $L$ subresidues. For each resulting denominator
$e=L p a_0\prod_{j\le i}u_j$ choose a fresh ordinary prime $q$
with
\[
                     |C_i e\sqrt q/T_0-1|\le\sigma .
\]
\end{enumerate}
The target $(T_0/(C_i e))^2/x$ lies in a compact subinterval
of $(0,1)$ for all these choices once $L$ is sufficiently large.
The family and compact range are fixed first. There are only
$O_\sigma(P/\ell)$ requests, so the reserved supply in the proof
of \eqref{eq:ufit} suffices. All these primes are coprime to $r$.
Every other part of the zero digit is filled as before. The
partition restores the full indicator before the final refinement
by $q$, preserving the overlap in each return family.

To verify the state cost, use the following identity for a
denominator $e$ with surcharge $C=\chi_r(e)$:
\begin{equation}\label{eq:extra-energy}
 \frac{Cqe}{T_0^2}+\frac1e-\frac{2\sqrt q}{T_0}
   =\frac1e\left(1-\frac1C+
       \frac{(1-Ce\sqrt q/T_0)^2}{C}\right).
\end{equation}
For a cube, add $p$ to $T_0/2$ times this penalty at the full
match. The result is
\[
 \frac P2\left(\frac{z^3a\chi_r(a)}{B_0}+
                       \frac{B_0}{za}\right).
\]
At the first mismatches the additional $T_0/2$ times penalty is
\[
 \frac{T_0}{2pa_0}\sum_i f_i(1-C_i^{-1})+
                         O(\sigma^2 T_0/p).
\]
Together these give exactly $P/2$ times \eqref{eq:costR} with
$B_0$ in place of $b$, up to the displayed error. The error
constant is independent of $\sigma$.

Use this substituted price in the definition of the number $N$
of primes deleted in the proof of Theorem~\ref{thm:crit}.
The zero digits still have total density $O(k'/P)$, with
$e\sqrt q/T_0=O(1)$ on the new classes. Thus the bound
$O_\sigma(k'x^{-3/10}+k'/P)$ on the total absolute linear error
is unchanged. The remaining penalty in \eqref{eq:extra-energy}
is $O(\sigma^2 k'/P)+o_\sigma(k'/P)$ after accounting for the
displayed prices. On the unassigned classes take the same real
denominators and round to the coprime grid of the preliminary
construction. All of those classes have surcharge one. The state
slack of order $\sigma n/P$ absorbs the rounding, the initial
state and the return cycle. Consequently the value computation
following \eqref{eq:cubecost} gives
$\liminf(\log D_2-V^+(n,k'))/\sqrt y\ge\mathcal J_r(b)$.
Theorem~\ref{thm:square} and Lemma~\ref{lem:psum} prove part 2.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\paragraph{A strict loss in part 3.}
Let $j\ge2$ be any prime divisor of $r$. In the upper relaxation
\eqref{eq:allocation} the index $j$ is now forbidden. On a sufficiently
short open interval immediately to the right of $w=j a_\infty$, the
unrestricted dual score of $j$ in Lemma~\ref{lem:dilation} is $j$,
and every other score is at most $j-1/2$. Indeed smaller indices score
at most $j-1$, and for larger ones \eqref{eq:psibound} gives at most
$2w/a_\infty-(j+1)$. Here we take the interval short enough that
$w<(j+1)a_j$, using \eqref{eq:spacing}. The dual bound decreases by
a fixed $\Delta_r>0$ after integration against $w^{-4}\dd w$.
Consequently $\mathcal J_r^+(b)\le(C_*-\Delta_r)\sqrt b$, which is
strictly smaller than $\mathcal J(b)$ for small $b$ by
\eqref{eq:smallJ}.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{Exactly when the coprimality restriction costs value}
For a prime $p\mid r$ put $c_p=p^{\nu_p(r)}$. Let $L_r$ be the
least integer greater than one coprime to $r$. Equivalently, it is
the least prime missing from $r$.

\begin{theorem}[A finite arithmetic criterion]\label{thm:coprime}
For each fixed $r$, we have $\mathcal J_r(b)=\mathcal J_r^-(b)$
for every $b>0$ if and only if
\begin{equation}\label{eq:finite-test}
          L_r\ \le\ \frac{p c_p(p c_p-1)}{p-1}
                         \qquad\text{for all }p\mid r .
\end{equation}
If any inequality fails, then
$\mathcal J_r(b)-\mathcal J_r^-(b)=d_r b+O_r(b^4)$ as $b\downarrow0$,
with an explicit $d_r>0$. The least $r$ with a failure is $2310$.
The earlier two estimates can differ even when
\eqref{eq:finite-test} holds. For $r=30$ and small $b$,
$\mathcal J_r^-=\mathcal J_r<\mathcal J_r^+$.
\end{theorem}

\begin{proof}
Set $z=\sqrt b\,v$. Use superscripts $-,0,+$ for the three problems,
where $0$ stands for the exact coefficient. Define
\begin{equation}\label{eq:env}
 F_\star(v)=\min_{a=a_0u}
        \left(v^3a\chi_r(a)+\frac{d_\star(u)}{a_0v}\right),
 \qquad d_0(u)=D_r(u),\quad d_+(u)=1/u .
\end{equation}
For the minus sign use only $u=1$ with $d_-(1)=1$.
On compact subintervals of $(0,\infty)$ each minimum uses only
finitely many $a$. The functions are continuous, and on $0<v\le1$
they are between $2v$ and $O_r(v)$. For the upper estimate choose
an integer coprime to $r$ within $O_r(1)$ above $v^{-2}$.

\paragraph{A comparison that is valid for every cover.}
Fix $a_0$ and divide the price by $\sqrt b\,v^3a_0$. Write
$T=1/(a_0^2v^4)$, $L=L_r$ and $M=u\chi_r(u)$. The normalized
cost of $a_0u$ is $M+TD_r(u)$. The two alternatives $a_0$ and
$L a_0$ preserve the original cover and cost
\[
                    1+T,\qquad L+T/L.
\]
Their lower envelope has a corner at $T=L$. Since
$1/L\le D_r(u)\le1$, it lies below $M+TD_r(u)$ for every $T$
precisely when
\begin{equation}\label{eq:ratio}
                 M-1\ \ge\ L(1-D_r(u)).
\end{equation}
To decide this for every $u>1$ with prime factors in $r$, note that
\[
 1-D_r(u)=\sum_i\delta_i(1-\beta_i)\prod_{j<i}\beta_j
       \le \max_i\delta_i\,(1-1/M).
\]
It follows that
\[
 \frac{M-1}{1-D_r(u)}
 \ge \frac{M}{\max_i\delta_i}
 \ge \min_i\frac{u_i c_i(u_i c_i-1)}{u_i-1}.
\]
For $c\ge2$, $s\mapsto sc(sc-1)/(s-1)$ increases on $s\ge2$,
as its derivative is $c^2-c(c-1)/(s-1)^2>0$.
The smallest ratio is therefore achieved at a single prime $u=p$,
where the bound is exact. This proves sufficiency of
\eqref{eq:finite-test}. Split measures according to the better of
the two replacements. No list or image measure need change.
The case $r=1$ is immediate.

\paragraph{Converting a strict pointwise saving into an integral.}
The covering constraints could in principle hide a local saving.
We give an estimate that rules this out. Denote by $J_{\ge1}(b)$
the supremum in the minus problem restricted to $v\ge1$. It is
also the restricted supremum in both other problems. Indeed there
$T\le1$, so any $u>1$ is dominated by $u=1$ even in the plus
problem. For each $\star\in\{-,0,+\}$ we claim
\begin{equation}\label{eq:separate-small}
 \mathcal J_r^\star(b)=J_{\ge1}(b)+\sqrt b
           -b\int_0^1(F_\star(v)-2v)\dd v+O_r(b^4)
                      \qquad (b\downarrow0).
\end{equation}
Here $\mathcal J_r^0$ means $\mathcal J_r$. For small $b$, throughout
$0<v<1$ the best possible pointwise gain is bounded above by
$1-\sqrt b(F_\star(v)-2v)$. This follows from \eqref{eq:gamma}
and the uniform boundedness of $F_\star$ there. The supply in
\eqref{eq:supply} gives the corresponding integral upper bound.

For the reverse estimate keep an arbitrary admissible allocation on
$v\ge1$. Its target points $w=hv$ all satisfy $w\ge1$ in
\eqref{eq:allocation}. On $\sqrt b\le v<1$ take unit source density
with $h=1$ and a minimizing $a$ in \eqref{eq:env}. This gives the
desired gain and uses only $w<1$. On $0<v<\sqrt b$ take the least
$h\ge\sqrt b/v$ coprime to $r$ and then the least multiple $a$ of
$h$ that is coprime to $r$ and at least $v^{-2}$. Bounded gaps for
this fixed $r$ imply
\[
 w=hv=O_r(\sqrt b),\qquad 0\le av^2-1=O_r(\sqrt b\,v).
\]
A singleton covers since $h\mid a$. The extra pointwise loss is at
most
\[
       \sqrt b\,v\,\frac{(av^2-1)^2}{av^2}
                       =O_r(b^{3/2}v^3).
\]
Integration against $\sqrt b\,\dd v$ on this interval costs
$O_r(b^4)$. The target constraint holds. Where the last assignment
can contribute, the total density in \eqref{eq:allocation} is at
most $w^4\sum_{h\ge1}h^{-2}<1$ for small $b$. Elsewhere below
one it is at most $w^4$. The restriction $w\ge\sqrt b$ holds
everywhere. Truncation at $v\ge\eta$ uses only finitely many labels,
so passing to the supremum and then letting $\eta\downarrow0$
proves \eqref{eq:separate-small}.

If \eqref{eq:finite-test} fails at $p$, take $a_0=1$, $u=p$ and
$v=L^{-1/4}$. At $T=L$ the cost is strictly below $1+L$.
Every coprime $a$ has normalized cost $a+L/a\ge1+L$, since
$a=1$ or $a\ge L$. Continuity now gives
\[
                 d_r=\int_0^1(F_-(v)-F_0(v))\dd v>0 .
\]
Equation~\eqref{eq:separate-small} proves necessity and the asserted
order of the gap.

The smallest possible right side of \eqref{eq:finite-test} is $12$,
attained for $p=c_p=2$. Thus a failure requires $L\ge13$ and hence
$2\cdot3\cdot5\cdot7\cdot11\mid r$. The product $2310$ itself
fails the test. Finally at $r=30$ we have $L=7$. The plus price
at $a=2$, $T=7$ is $4+7/2<8$, although the exact price is
$4+7(3/4)>8$. Apply \eqref{eq:separate-small} to the plus and
minus problems and use sufficiency for the exact one.
\end{proof}

The finite test concerns the benefit of permitting common return
factors in the special denominators. There is a different loss
from restricting the ordinary denominators. Part 3 of
Theorem~\ref{thm:critreturn} exhibits that loss already for $r=2$.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{The value of repeated covering classes}\label{sec:repetitions}
The two endpoint estimates in Theorem~\ref{thm:limit} can be obtained
using just one ordinary class per type. This raises a natural question.
Does one class suffice at all intermediate values of $b$? We give a
negative answer and quantify the difference as $b\downarrow0$.
The first step eliminates mixed lists entirely.

\subsection{Reduction of the covering condition}
For $L\ge1$ let $\mathcal J_{\le L}$ be the value with all lists
of length at most $L$. Let $\mathcal J^{[L]}$ additionally require
that all entries of each list be equal. The symbol $L=\infty$
removes the bound on length but still requires finite types and
a finite family in each admissible solution.

\begin{lemma}[Repeated copies suffice]\label{lem:repeated}
For every $b>0$,
\[
 \mathcal J^{[\infty]}(b)=\mathcal J(b),\qquad
 \mathcal J^{[L]}(b)\le\mathcal J_{\le L}(b)
                   \le\mathcal J^{[2^{L-1}]}(b)
                          \quad (L\in\N).
\]
The same assertions hold for each of the three return problems.
\end{lemma}
\begin{proof}
Fix a cube type and residues witnessing its cover. On writing an
element of $a\Z$ as $a x$, each nonempty covering class induces
one congruence in $x$ of modulus $d_i=h_i/\gcd(a,h_i)$.
Delete redundant classes until each has a private point, meaning
a point of $\Z$ covered by just that class. By averaging,
$\sum_i1/d_i\ge1$. Take coefficients
$0\le\lambda_i\le1/d_i$ of sum one. Split the measure on this
type into fractions $\lambda_i$ and on each fraction use $d_i$
copies of $h_i$, retaining the same $a$. Such a list covers because
$a\Z$ visits exactly $d_i$ residues modulo $h_i$. The new demand
from entry $i$ is at most its old demand, since
$\lambda_i d_i\le1$. Supply and gain are unchanged. This argument
respects every restriction on $h_i$ and every price depending on
$a$ in Section~\ref{sec:residue}.

For the finite bound fix $i$ and a private point. Work modulo
the least common multiple of the induced moduli $d_j$, in
prime-power coordinates written in ordinary base-$p$ digits.
For each digit specified by $d_i$, change just that digit to
one of the $p-1$ other values. All these points fail class $i$,
so must lie in other classes. No single other class can cover
two of them. It misses the private point and therefore prescribes
some digit different from the one at that point. A change of
one digit can meet this prescription in only one way. Hence
\[
          \sum_{p\mid d_i}\nu_p(d_i)(p-1)\le L-1,
          \qquad d_i\le 2^{L-1},
\]
using $p\le2^{p-1}$. This proves the bound after splitting.
\end{proof}

This proof is a fractional substitution in the space of measures.
It does not claim that a particular congruence cover contains a
one-entry subcover. In particular, for a repeated label $h$ in the
unrestricted problem it suffices to consider the number of copies
$d=h/\gcd(h,a)$, a divisor of $h$. For $v=z/\sqrt b\ge1$ we
may replace $a$ by $h/d$ since the price increases with $a\ge1$.
This replacement keeps the same $d$.

\subsection{The third term at the small endpoint}
Write $\varepsilon=\sqrt b$, $A=a_\infty=\zeta(2)^{1/4}$
and retain $a_j,B_j$ of Lemma~\ref{lem:dilation}. Use the allocation
$F_h^\circ=B_h-B_{h+1}$ of that lemma on $w\ge1$. Define
\begin{align}
 K_{<}&=\int_0^1\left(\min_{a\ge1,\ a\in\N}
                  \left(av^3+\frac1{av}\right)-2v\right)\dd v,\notag\\
 K_{\ge}&=\int_1^\infty\sum_{h\ge1} F_h^\circ(w)
               \left(\frac{w^3}h+\frac{h^2}w-2w\right)
                                      \frac{\dd w}{w^4},\qquad
 K_*=K_{<}+K_{\ge}.\label{eq:nextK}
\end{align}
Both integrands are nonnegative. In the first, taking
$a=\lceil v^{-2}\rceil$ gives an integrable bound. In the second,
$h\asymp w$ on the support, so the tail is $O(w^{-2})$.
The inequalities are strict on sets of positive measure.

\begin{theorem}[A uniform expansion]\label{thm:third}
Uniformly in $L\in\N\cup\{\infty\}$, as $b\downarrow0$,
\begin{align}
 \mathcal J^{[L]}(b)
    &=C_*\sqrt b-K_* b+A^3 I_L\, b^{3/2}+O(b^2),
                   \label{eq:third}\\
 I_L&=\frac12+\frac12\sum_{1\le j<L}\frac1{j^2(j+1)^2},
        \qquad I_\infty=\zeta(2)-1.\label{eq:IL}
\end{align}
In particular
\[
 \mathcal J(b)-\mathcal J_{\le1}(b)
    =\zeta(2)^{3/4}\big(\zeta(2)-\tfrac32\big)b^{3/2}+O(b^2).
\]
For every fixed $L<\infty$,
$\mathcal J(b)-\mathcal J_{\le L}(b)\asymp_L b^{3/2}$.
\end{theorem}

The leading and second terms use the same continuous allocation.
The third term comes from target positions $w$ of order
$b^{-1/2}$ and larger. At these positions the number of copies
affects the optimal gain per unit of target measure.

\paragraph{The allocation with multiplicity.}
First separate $v<1$ by the proof of \eqref{eq:separate-small}
at $r=1$. The upper bound there uses the pointwise optimum and
the lower construction uses only singleton lists, so for every $L$
this portion contributes
$\varepsilon-\varepsilon^2 K_{<}+O(\varepsilon^8)$, with the
remainder $v\ge1$ optimized separately. On $v\ge1$ let $r_{h,d}(v)$
be the source density with respect to $\dd z$ for $d\mid h$,
$d\le L$, and put
\[
     w=hv,\qquad F_{h,d}(hv)=d h^2v^4 r_{h,d}(v).
\]
Here and below all densities are nonnegative and $F_{h,d}(w)=0$
for $w<h$. By the same substitution as in
\eqref{eq:allocation}, the constraints become
\begin{equation}\label{eq:repeat-constraints}
    \sum_{h,d}F_{h,d}(w)\le1,\qquad
    \sum_{h,d}\frac{F_{h,d}(hv)}{d h^2}\le v^4 .
\end{equation}
The second is automatic for $v\ge A$, since the first bounds
$\sum_d F_{h,d}(hv)$ by one for each $h$. The image condition
$w\ge\sqrt b$ is automatic here for $b\le1$.

The value from $v\ge1$, divided by $\varepsilon$, is the supremum of
\begin{equation}\label{eq:repeat-value}
 \int_1^\infty\sum_{h,d}\frac h d\,
            G_{h,d}(w/h)F_{h,d}(w)\frac{\dd w}{w^4},
\qquad
 G_{h,d}(v)=\min(1,2\varepsilon v)+
      \pos{1-\varepsilon\left(\frac h d v^3+\frac d{hv}\right)} .
\end{equation}
Indeed a repeated label has optimal $a=h/d$ here. A square is
also covered by the formula, since it is dominated by $d=1$ with
the same $h$. Conversely each term of the formula is available.
Allowing countably many labels with the indicated constraints
gives the same supremum, by truncating nonnegative integrals.

For a nonnegative price $\psi_\varepsilon$ on sources define the
target price
\begin{equation}\label{eq:targetprice}
 \Lambda(w)=\max\left(0,\
    \max_{\substack{h\le w,\ d\mid h\\d\le L}}
          \frac h d\big(G_{h,d}(w/h)-\psi_\varepsilon(w/h)\big)\right).
\end{equation}
An upper bound on \eqref{eq:repeat-value} is
\[
  \int_1^\infty\psi_\varepsilon(v)\dd v+
  \int_1^\infty\Lambda(w)\frac{\dd w}{w^4}.
\]
This is weak duality directly from \eqref{eq:repeat-constraints}
after changing variables in the subtracted term.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{An exact price on the initial range of targets}
Discard for the moment the positive-part cutoff and take a single
copy. The resulting linear expression for the value at a target is
\begin{equation}\label{eq:linear-score}
 P_h(w)=h+\varepsilon\left(2w-\frac{w^3}h-\frac{h^2}w\right).
\end{equation}
It can be negative. For $j\ge2$ put
\begin{align*}
 D_j(v)&=\frac{P_j(jv)-P_{j-1}(jv)}j
       =\frac1j+\varepsilon\left(
          \frac{jv^3}{j-1}-\frac{2j-1}{j^2v}\right),
 \\
 \psi_\varepsilon(v)&=
 \begin{cases}
 D_j(v)& a_{j-1}\le v<a_j,\ j\ge2,\\
 0&v\ge A .
 \end{cases}
\end{align*}
Here $D_j(v)$ is a price difference local to this proof. In
particular $\psi_0$ is the price of Lemma~\ref{lem:dilation}.
For $1\le v<A$,
\begin{equation}\label{eq:psi-tight}
  \tfrac52(1-v/A)\le\psi_0(v)\le\psi_\varepsilon(v)
                    \le\psi_0(v)+4\varepsilon .
\end{equation}
Indeed \eqref{eq:spacing} implies $1-v/A\le1/(4j-3)$ on
the $j$th interval, and $(4j-3)/j\ge5/2$. The other inequalities
follow from the formula and $A<6/5$. For fixed $v\ge1$, $D_j(v)$
decreases with $j$ when $0<\varepsilon<1/2$. In fact
$j/(j-1)$ decreases and
$(2j-1)/j^2=2/j-1/j^2$ has successive decreases at most
$2(1/j-1/(j+1))$.

For each $w\ge1$ choose $j$ largest with $w\ge j a_{j-1}$.
Put $v_j=w/j$ and
\[
   p_\varepsilon(w)=P_j(w)-j\psi_\varepsilon(v_j).
\]
When $j\ge2$ one has $w/(j-1)>A$ by \eqref{eq:spacing}.
The only possible indices in $F_h^\circ(w)$ are $j$ and $j-1$.
Both occur only for $v_j<a_j$, in which case
$p_\varepsilon(w)=P_{j-1}(w)$ by definition. Wherever
$v_j\ge a_j$ and $j\ge2$, the same comparison gives
$p_\varepsilon(w)\ge P_{j-1}(w)$ by monotonicity of $D_j$
or by the vanishing source price. The allocation saturates every
source with positive price. Consequently, including the tail where
linear scores need not be optimal,
\begin{equation}\label{eq:linear-base}
 \int_1^\infty\psi_\varepsilon(v)\dd v+
 \int_1^\infty p_\varepsilon(w)\frac{\dd w}{w^4}
       = C_*-1-\varepsilon K_{\ge}.
\end{equation}
This is the exact value of the \emph{specified} allocation with
linear scores. The identity uses only its support, the tie just
proved, and the saturation verified in Lemma~\ref{lem:dilation}.

\begin{lemma}[Stability of the maximizing labels]\label{lem:stability-labels}
Fix $\eta=10^{-3}$. For $1\le w\le\eta/\varepsilon$ and every
copy limit $L$, the actual target price in \eqref{eq:targetprice}
satisfies $\Lambda(w)=p_\varepsilon(w)$. Every index used by
$F_h^\circ(w)$ attains this maximum with $d=1$ and the actual
gain agrees with the linear expression there.
\end{lemma}
\begin{proof}
Write $p_0$ for the price at $\varepsilon=0$. By
Lemma~\ref{lem:dilation} this is the maximum of
$h(1-\psi_0(w/h))$ over $1\le h\le w$. We have
$p_0\ge w/(2A)$. For $w\ge A$ take $h=\lfloor w/A\rfloor$,
and for $1\le w<A$ take $h=1$. As $w/j<2A$,
\eqref{eq:linear-score} and \eqref{eq:psi-tight} give
\[
       p_\varepsilon\ge p_0-10\varepsilon w^2>p_0/2.
\]
In particular every label with $d\ge2$ has score at most
$p_0/2$, since $G_{h,d}\le1$ and
$\psi_\varepsilon\ge\psi_0$. A square scores at most
$2\varepsilon w<p_0/2$. For $d=1$ the actual unpriced score
is the maximum of $\min(h,2\varepsilon w)$ and $P_h(w)$.
This follows directly from the positive part in
\eqref{eq:repeat-value}, using the arithmetic--geometric mean
inequality when $2\varepsilon w\ge h$. It thus suffices to
compare the linear scores.

As a function of real $h\in[1,w]$, $P_h$ has positive derivative
$1+\varepsilon(w^3/h^2-2h/w)$. This deals with all $h<j$ by
the comparison with $P_{j-1}$. For $h\ge j-1$ and $j\ge2$ the
derivative is at most $1+16\eta$ since $w/(j-1)<3A<4$.
If $j=1$ then $w<2$ and there is nothing else to check.

Suppose $h>j$ and $v_j<A$. By \eqref{eq:psi-tight},
\[
 h\psi_\varepsilon(w/h)\ge \tfrac52(h-w/A)
      \ge\tfrac52(h-j)
      >(1+16\eta)(h-j+1).
\]
Thus the competing score is below $P_{j-1}$. If $v_j\ge A$,
then $p_\varepsilon=P_j$. For $h=j+1$ we have $w/h<a_j$,
so $\psi_\varepsilon(w/h)\ge D_{j+1}(w/h)$ when this index
is available. Its score is then at most $P_j$. For
$h\ge j+2$, use $w<(j+1)A$ to obtain
\[
 h\psi_\varepsilon(w/h)\ge\tfrac52(h-j-1)
                  >(1+16\eta)(h-j).
\]
This proves the comparison in every case. Since every assigned
linear score after subtraction equals $p_\varepsilon$ and the
square alternative is strictly worse, the cutoff does not affect
any assigned value.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{What happens at the distant targets}
Set
\begin{equation}\label{eq:tailenvelope}
 s=\varepsilon A^2w,\qquad
 M_L(s)=\max_{1\le d\le L}\frac1d(1-s/d)_+ .
\end{equation}
The maximum is over integers. It exists even for $L=\infty$,
since the sequence tends to zero and has positive terms.
For $s\le2/3$ the maximum is given by $d=1$. We will show that
the normalized correction to \eqref{eq:linear-base} is an integral
of $M_L(s)-(1-s)$.

\begin{lemma}[Tail comparison]\label{lem:tail-L}
On $w\ge\eta/\varepsilon$, as $\varepsilon\downarrow0$,
\begin{align}
 \frac{p_\varepsilon(w)}w&=\frac{1-s}A+O(\varepsilon),\label{eq:tail-price}\\
 \frac{\Lambda(w)}w&\le\frac{M_L(s)}A+2\varepsilon .
 \label{eq:tail-upper}
\end{align}
Moreover, there is an assignment of all these targets using only
sources $v\ge A$ with unpriced value per unit of target at least
$w(M_L(s)/A-O(\varepsilon))$. All constants are independent of
$L$ and $w$.
\end{lemma}
\begin{proof}
At any index $h$ used by $F_h^\circ(w)$ we have
$h=w/A+O(1)$. This follows from
$h a_{h-1}\le w<(h+1)a_h$ and \eqref{eq:spacing}.
Thus $v=w/h=A+O(1/w)$ and
$\psi_\varepsilon(v)=O(1/w+\varepsilon)$, since for $v<A$
the band index is at least $h$ when $h\ge2$. Dividing the
linear score by $w$ yields
\[
         \frac{P_h(w)}w=\frac1v-\varepsilon wv+
                   \varepsilon(2-1/v^2)=\frac{1-s}A+O(\varepsilon).
\]
Here $1/w\le\varepsilon/\eta$. This proves \eqref{eq:tail-price}
even for the unpriced linear score at any used label.

For the upper bound put $t=\varepsilon w/d$. Since $h=w/v$,
the score in \eqref{eq:targetprice} divided by $w$ is at most
\[
      2\varepsilon+
             \frac{(1-tv^2)_+-\psi_\varepsilon(v)}{dv}.
\]
For $v\ge A$ the second term is at most
$(1-tA^2)_+/(dA)$ by monotonicity. For $1\le v<A$ only the
case $tv^2<1$ needs checking. In this case
\[
 \psi_\varepsilon(v)\ge\tfrac52(1-v/A)
                  \ge(1-v/A)(1+tAv),
\]
since $1+tAv<1+A/v<5/2$. Rearranging gives
$(1-tv^2-\psi_\varepsilon(v))/v\le (1-tA^2)/A$.
Taking a maximum gives \eqref{eq:tail-upper}.

For the assignment, when $M_L(s)>0$ take a maximizing $d$.
We may take $d\le2s+1$ since $1/d-s/d^2$ decreases past $2s$.
In particular $d/w=O(\varepsilon)$ throughout this range.
Take
\[
              h=d\left\lfloor\frac{w}{dA}\right\rfloor .
\]
For small $\varepsilon$ this is positive and gives
$A\le v=w/h\le A+O(d/w)$. Use $F_{h,d}(w)=1$. Since $s/d<1$,
the expression $(1-tv^2)/(dv)$ differs from
$M_L(s)/A$ by $O(1/w)$. More explicitly its derivative in $v$
has absolute value at most $(1/v^2+t)/d$, uniformly $O(1/d)$.
In \eqref{eq:repeat-value} the omitted reciprocal part of the
cube price costs at most $\varepsilon/(vw)$ after this
normalization. This proves the lower estimate.
If $M_L(s)=0$ choose $d=1$ and $h=\lfloor w/A\rfloor$,
using nonnegativity of the gain. The choices can be made measurably
by breaking ties in favor of the least integer. They all satisfy
$v\ge A$, where the source constraint is automatic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:third}]
For the upper bound apply the two lemmas to the target price and
subtract \eqref{eq:linear-base}. For a lower bound use
$F_h^\circ$ with $d=1$ below $\eta/\varepsilon$ and the new
assignment above it. Removing the old tail only loosens constraints
at $v<A$. At $v\ge A$ the constraint is automatic even after the
new assignment. By Lemma~\ref{lem:stability-labels} the initial
range has exactly its old linear value. In subtracting the old
tail one may use \eqref{eq:tail-price} for the unpriced score at
each used index. Thus the upper and lower estimates for the change
in normalized value agree up to
$O(\varepsilon\int_{\eta/\varepsilon}^\infty w^{-3}\dd w)
=O(\varepsilon^3)$. Their common main term is
\begin{align*}
 \frac1A\int_{\eta/\varepsilon}^{\infty}
       \big(M_L(\varepsilon A^2w)-(1-\varepsilon A^2w)\big)
                                  \frac{\dd w}{w^3}
   &=\varepsilon^2 A^3 I_L,\\
 I_L&=\int_0^\infty\big(M_L(s)-(1-s)\big)\frac{\dd s}{s^3}.
\end{align*}
We used $\eta A^2<2/3$ to extend the integral down to zero.

The lines $1/j-s/j^2$ and $1/(j+1)-s/(j+1)^2$ intersect at
$s_j=j(j+1)/(2j+1)$. These crossings increase strictly and
precede $j$, so every successive line appears on the upper
envelope. At $s_j$ its slope increases by
$1/j^2-1/(j+1)^2$. For finite $L$ there is a final increase
of $1/L^2$ at $s=L$ when the envelope reaches zero. Each slope
increase $\Delta$ at $s_0$ contributes
$\Delta\int_{s_0}^\infty(s-s_0)s^{-3}\dd s=\Delta/(2s_0)$.
Consequently for finite $L$,
\[
 I_L=\frac1{2L^3}+\frac12\sum_{j<L}
       \frac{(2j+1)^2}{j^3(j+1)^3}
   =\frac12+\frac12\sum_{j<L}\frac1{j^2(j+1)^2}.
\]
The identity follows by subtracting the telescoping difference
$1/j^3-1/(j+1)^3$ in each term. Monotone convergence and
$\sum_{j\ge1}1/(j^2(j+1)^2)=2\zeta(2)-3$ give the infinite
case. Multiplying the normalized value by $\varepsilon$ and
adding the contribution of $v<1$ proves \eqref{eq:third}.

Finally apply Lemma~\ref{lem:repeated}. With $R=2^{L-1}$ the
lower and upper limits of the difference for general lists satisfy
\[
 0<A^3(I_\infty-I_R)
 \le\liminf_{b\downarrow0}\frac{\mathcal J(b)-\mathcal J_{\le L}(b)}{b^{3/2}}
 \le\limsup_{b\downarrow0}\frac{\mathcal J(b)-\mathcal J_{\le L}(b)}{b^{3/2}}
 \le A^3(I_\infty-I_L).
\]
For $L=1$ the two constants coincide, and the uniform error in
\eqref{eq:third} gives the stated remainder.
\end{proof}

\begin{corollary}[Growth of the required list length]\label{cor:length-growth}
Suppose $\mathcal J(b)-\mathcal J_{\le L(b)}(b)=O(b^2)$ as
$b\downarrow0$. Then
\[
         L(b)\ge\tfrac16\log_2(1/b)-O(1).
\]
A sufficient length bound, even for repeated identical labels, is
$L(b)=\lceil b^{-1/6}\rceil$.
\end{corollary}
\begin{proof}
The tail in \eqref{eq:IL} is comparable to $L^{-3}$ by integral
comparison. Use the uniform remainder in \eqref{eq:third}, first
with $2^{L(b)-1}$ for necessity and then with $L(b)$ for sufficiency.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\begin{figure}[htbp]
\centering
\begingroup
\footnotesize
\begin{tikzpicture}[x=1.95cm,y=3.15cm,line cap=round,line join=round]
  \begin{scope}
    \draw[->] (0,0) -- (3.22,0) node[right] {$s$};
    \draw[->] (0,0) -- (0,1.09) node[above] {$M_L(s)$};
    \foreach \x in {1,2,3} {
      \draw (\x,0.013)--(\x,-0.013) node[below] {$\x$};
    }
    \foreach \y/\t in {1/1,0.5/{\frac12}} {
       \draw (.025,\y)--(-.025,\y) node[left] {$\t$};
    }
    \draw[thin,dotted] (0.666667,0)--(0.666667,0.33333);
    \node[below] at (0.61,-0.016) {$\frac23$};
    \draw[dashed,semithick] (0.666667,0.333333)--(1,0)--(3,0);
    \draw[thick] (0,1)--(0.666667,0.333333)--(1.2,0.2)
          --(1.714286,0.142857)--(2.222222,0.111111)
          --(2.727273,0.090909)--(3,0.083333);
    \fill (0.666667,0.333333) circle (1.25pt);
    \draw[thick] (1.16,0.88)--(1.55,0.88) node[right] {$L=\infty$};
    \draw[dashed,semithick] (1.16,0.70)--(1.55,0.70) node[right] {$L=1$};
  \end{scope}
  \begin{scope}[xshift=7.65cm,y=10.5cm]
    \fill[black!13] (0.666667,0)
        plot[domain=0.666667:1,samples=48] (\x,{(0.75*\x-0.5)/(\x*\x*\x)})
        plot[domain=1:1.2,samples=25] (\x,{(0.5-\x/4)/(\x*\x*\x)})
        plot[domain=1.2:1.714286,samples=30] (\x,{(1/3-\x/9)/(\x*\x*\x)})
        plot[domain=1.714286:2.222222,samples=25] (\x,{(1/4-\x/16)/(\x*\x*\x)})
        plot[domain=2.222222:2.727273,samples=25] (\x,{(1/5-\x/25)/(\x*\x*\x)})
        plot[domain=2.727273:3,samples=12] (\x,{(1/6-\x/36)/(\x*\x*\x)})
        --(3,0)--cycle;
    \draw[->] (0,0)--(3.22,0) node[right] {$s$};
    \draw[->] (0,0)--(0,0.327);
    \node[above right] at (-.07,.321) {$(M_\infty(s)-M_1(s))/s^3$};
    \foreach \x in {1,2,3} {
       \draw (\x,0.004)--(\x,-0.004) node[below] {$\x$};
    }
    \draw (.025,.25)--(-.025,.25) node[left] {$\frac14$};
    \draw[thin,dotted] (0,.25)--(1,.25)--(1,0);
    \draw[thick] (0,0)--(0.666667,0)
        plot[domain=0.666667:1,samples=48] (\x,{(0.75*\x-0.5)/(\x*\x*\x)})
        plot[domain=1:1.2,samples=25] (\x,{(0.5-\x/4)/(\x*\x*\x)})
        plot[domain=1.2:1.714286,samples=30] (\x,{(1/3-\x/9)/(\x*\x*\x)})
        plot[domain=1.714286:2.222222,samples=25] (\x,{(1/4-\x/16)/(\x*\x*\x)})
        plot[domain=2.222222:2.727273,samples=25] (\x,{(1/5-\x/25)/(\x*\x*\x)})
        plot[domain=2.727273:3,samples=12] (\x,{(1/6-\x/36)/(\x*\x*\x)});
    \node[below] at (0.61,-.005) {$\frac23$};
  \end{scope}
\end{tikzpicture}
\endgroup
\caption{The first change from one copy to two occurs at $s=2/3$.
The right panel shows the integrand of $I_\infty-I_1$ up to $s=3$.
Its integral over the full positive axis is $\zeta(2)-3/2$.}
\label{fig:envelope}
\end{figure}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{The length needed when labels may differ}\label{sec:length}
We close the gap in Corollary~\ref{cor:length-growth}. Two
observations enter the proof. A cover of length $L$ cannot use
an essential residue coordinate of prime size greater than $L$.
Conversely, when a large number of copies factors as $ij$, two
types at related targets can often be merged into a list of
length $i+j-1$. The merge must preserve the demand at both targets.

\begin{theorem}[The length transition]\label{thm:length}
Let $L\to\infty$ through integers and $b\downarrow0$. Then
\begin{equation}\label{eq:long-gap}
 \mathcal J(b)-\mathcal J_{\le L}(b)
    =\left(\frac{\zeta(2)^{3/4}\zeta(6)}{5}+o_L(1)\right)
           \frac{b^{3/2}}{L^5\log L}+O(b^2).
\end{equation}
The term $o_L(1)$ is bounded in absolute value by a function of
$L$ alone tending to zero, and the last error has an absolute
constant. The leading expression is therefore an asymptotic
equivalent when $\sqrt b\,L^5\log L\to0$.
For an arbitrary positive integer function $L(b)$ the following
two conditions are equivalent.
\begin{align*}
 &\mathcal J(b)-\mathcal J_{\le L(b)}(b)=O(b^2),\\
 &L(b)\gg b^{-1/10}(\log(1/b))^{-1/5}.
\end{align*}
If only one distinct label per type is allowed, the corresponding
necessary and sufficient order is $L(b)\gg b^{-1/6}$.
\end{theorem}

\subsection{Missing lines in the target price}
Retain $\varepsilon=\sqrt b$, $A=\zeta(2)^{1/4}$ and
$s=\varepsilon A^2w$. Write
\[
  Q_d(s)=1/d-s/d^2,\qquad
  s_d=\frac{d(d+1)}{2d+1},\qquad s_0=0,\qquad
  E_d=(s_{d-1},s_d).
\]
Except at ties, $M_\infty(s)=Q_d(s)$ on $E_d$. The intervals
have length less than one and $|d-2s|<1$ on $E_d$.
For any set of integers $\mathcal D$ containing one, put
$M_{\mathcal D}=\sup_{d\in\mathcal D}(Q_d)_+$. Denote the value
for repeated labels with permitted numbers of copies in
$\mathcal D$ by $J(\mathcal D)$, with the convention that a cube
uses exactly $h/\gcd(h,a)$ copies. Squares use one copy. The
upper estimates of Lemmas~\ref{lem:stability-labels}
and~\ref{lem:tail-L} imply, uniformly in $\mathcal D$,
\begin{equation}\label{eq:remove-lines}
 \mathcal J(b)-J(\mathcal D)
 \ \ge\ \varepsilon^3 A^3\int_0^\infty
       (M_\infty(s)-M_{\mathcal D}(s))\frac{\dd s}{s^3}
       -O(\varepsilon^4).
\end{equation}
Indeed every upper comparison there was pointwise in $d$,
and $d=1$ is available on the initial range. Thus one can
replace $M_L$ by the smaller envelope on the tail. The small
source interval retains the same upper bound.

Let $\mathcal P_L=\{d:\text{some prime }p>L\text{ divides }d\}$.
By the digit argument in Lemma~\ref{lem:repeated}, every induced
modulus in an irredundant cover of length at most $L$ lies outside
$\mathcal P_L$. The splitting in that lemma therefore gives
$\mathcal J_{\le L}\le J(\N\setminus\mathcal P_L)$.

\begin{lemma}[Cost of a single omission]\label{lem:one-miss}
For $d\ge2$,
\[
  w_d:=\int_{E_d}
    \big(Q_d(s)-\max(Q_{d-1}(s),Q_{d+1}(s))\big)\frac{\dd s}{s^3}
       =\frac1{d^2(d^2-1)^2}.
\]
Deleting any set of lines with indices $d\ge2$ costs at least
the sum of their $w_d$ in the integral in \eqref{eq:remove-lines}.
\end{lemma}
\begin{proof}
When only $d$ is omitted, the two neighboring lines exchange
at $s=(d^2-1)/(2d)$. All other intervals are unchanged.
More generally, consecutive indices $i<j$ in an envelope
exchange at $ij/(i+j)$. The slope contribution to the integral
used in \eqref{eq:IL} is then
\[
       \frac12\left(\frac1{i^3}-\frac1{j^3}
                                 +\frac{j-i}{i^2j^2}\right).
\]
Subtract the contribution of $(d-1,d+1)$ from the sum for
$(d-1,d)$ and $(d,d+1)$. Cancellation gives the claimed $w_d$.
On $E_d$ any further deletion only increases the loss there.
The intervals are disjoint, proving the last assertion.
\end{proof}

By the prime number theorem and partial summation,
\begin{equation}\label{eq:large-factor-sum}
 \sum_{d\in\mathcal P_L}w_d
    \sim\zeta(6)\sum_{p>L}p^{-6}
    \sim\frac{\zeta(6)}{5 L^5\log L}.
\end{equation}
To justify the first comparison, replace $w_d$ by $d^{-6}$
with relative error $O(L^{-2})$. Counting $d=mp$ once per
prime divisor $p>L$ gives the middle expression. The overcount
is bounded by $\zeta(6)(\sum_{p>L}p^{-6})^2$ by summing over
pairs of distinct prime divisors. Equations~\eqref{eq:remove-lines}
and \eqref{eq:large-factor-sum} give the required lower estimate
for the loss.

\subsection{Shortening a list at two targets}
Let
\[
 \mathcal B_L=\{1,\ldots,L\}\ \cup\
   \{ij: 2\le i\le j,\quad i+j-1\le L\}.
\]
We describe the additional condition that makes a factored size
usable. On the tail $w\ge\eta/\varepsilon$ of
Lemma~\ref{lem:tail-L}, choose a positive integer $d=d(s)$
measurably, or leave that target empty. We impose the following
rules away from the null set of ties.
\begin{enumerate}
\item If $s\in E_i$ for $i\le L$, use $d=i$.
\item Any other chosen $d$ has $Q_d(s)>0$ and $d=O(s+1)$ with a
fixed bound. For $d>L$ specify a factorization $d=ij$ as in
$\mathcal B_L$ such that
\begin{equation}\label{eq:compat}
                            s/j\in E_i .
\end{equation}
\end{enumerate}
Use $P(s)=Q_{d(s)}(s)$ at chosen targets and zero at empty targets.
Set $P(s)=M_\infty(s)$ below the tail. The constants below use
only the fixed bound on $d/(s+1)$.

\begin{lemma}[Merging two repeated types]\label{lem:merger}
Under these rules lists of length at most $L$ suffice for the estimate
\begin{equation}\label{eq:merger}
 \mathcal J(b)-\mathcal J_{\le L}(b)
 \le\varepsilon^3 A^3\int_0^\infty
        (M_\infty(s)-P(s))\frac{\dd s}{s^3}+O(\varepsilon^4).
\end{equation}
\end{lemma}
\begin{proof}
First ignore the length requirement and use the construction of
Lemma~\ref{lem:tail-L}. At every chosen target take
\[
 a=\lfloor w/(dA)\rfloor,\qquad h=da,\qquad v=w/h .
\]
Use $d$ copies of label $h$ with cube parameter $a$. The unpriced
score divided by $w$ is at least $Q_d(s)/A-O(\varepsilon)$
by the same derivative estimate, since $s/d<1$ and
$d/w=O(\varepsilon)$. For the initial range and $v<1$ use the
constructions of Theorem~\ref{thm:third}. Comparing the tail to the
full envelope as in that theorem gives \eqref{eq:merger}, provided
we can shorten the lists.

When $d=ij>L$, pair the target $w$ with $w'=w/j$.
By \eqref{eq:compat} the latter has exactly $i$ copies and is
itself in the tail since $i\ge2$. Its cube parameter is
$\lfloor w'/(iA)\rfloor=a$, its label is $ia$ and its source
coordinate is the same $v$. A new list uses $i-1$ copies of $ia$
and $j$ copies of $ija$. It covers $a\Z$. On division by $a$,
take every nonzero residue modulo $i$, then the $j$ residues
modulo $ij$ that are zero modulo $i$.

We verify the transfer at the level of densities. On the set
where these integers are fixed, write
\[
                      \lambda(v)=\frac1{j(ija)^2v^4}.
\]
By \eqref{eq:repeat-constraints}, the source density of the large
repeated type is $\lambda/i$. Remove all of it. Remove also
$(i-1)\lambda/i$ from the type at $w'$, and put density $\lambda$
on the mixed list. Supply is unchanged. The demand at the larger
label is $j\lambda$ before and after, and at the smaller it is
$(i-1)\lambda$ in both cases. All three types have the same $a$,
hence exactly the same gain per unit source.

At $w'$ the required fraction of its original density
$1/(i(ia)^2v^4)$ is $(i-1)/j^3$. For fixed $w'$ the smaller
index $i$ is prescribed by its interval, and each $j\ge i$
specifies just one possible larger target. The sum of required
fractions is at most
\[
 (i-1)\sum_{j\ge i}j^{-3}\le(i-1)(i^{-3}+1/(2i^2))<1 .
\]
The smaller indices are at most $L$ and thus never themselves
require shortening. All transfers are compatible. Truncation of
the resulting nonnegative measures to finitely many labels
preserves feasibility and approaches their value. This proves
the lemma.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{The exceptional sizes}

Let $B=\lfloor L/2\rfloor$ and
$\mathcal C_L=\N\setminus\mathcal B_L$. In particular
$\mathcal P_L\subseteq\mathcal C_L$. Call $d\in\mathcal C_L$
isolated if both adjacent integers are outside $\mathcal C_L$.

\begin{lemma}\label{lem:thin}
For every fixed $R>1$, as $L\to\infty$,
\begin{enumerate}
\item all but $O_R(1)$ elements of $\mathcal C_L$ up to $RL$
belong to $\mathcal P_L$,
\item the number of nonisolated elements of $\mathcal C_L$ up to
$RL$ is $o_R(L/\log L)$,
\item uniformly for $R\ge1$ and large $L$,
\[
  \sum_{\substack{d\in\mathcal C_L\\ d>RL}}d^{-4}
      \ll\frac1{R L^3\log L}+L^{-9/2}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
If $L<d\le B^{3/2}$ and all prime factors are at most $B$, we
can split $d$ into two factors at most $B$. A prime in $[d/B,B]$
suffices. Otherwise multiply prime factors until the product first
reaches $d/B$. It is then less than $(d/B)^2\le B$, also giving
a split. Thus $d\in\mathcal C_L$ in this range implies $d=mp$
with $p>B$ prime. For $d\le RL$ we have $m=O_R(1)$. If $p\le L$
and $m\ge2$, then for large $L$ the pair $m,p$ gives a split
unless $p>L+1-m$. There are only $O_R(1)$ exceptional products,
and $m=1$ cannot yield an exception. This proves part 1.

For part 2 it suffices to bound the number of primes
$p\le (R+1)L$ such that
\[
                     m p\pm1=m' q,\qquad p,q>B
\]
for another prime $q$ and fixed $m,m'=O_R(1)$.
Choose any finite set of primes $\ell>2$ not dividing $mm'$.
For large $L$ the prime $p$ avoids one specified nonzero class
modulo each $\ell$, since $q$ exceeds all these primes.
By the prime number theorem in fixed arithmetic progressions
\cite{MV} and the Chinese remainder theorem, the limit superior
of the proportion of possible $p$ among primes up to $(R+1)L$
is bounded by
\[
                   \prod_{\ell}\left(1-\frac1{\ell-1}\right)
\]
over the chosen set. Let the finite set increase. Divergence of
the prime reciprocal sum makes this bound tend to zero. The
order of limits requires no uniformity in the progression modulus.

Finally the integers greater than $B^{3/2}$ contribute
$O(B^{-9/2})$. Up to this cutoff, use the preceding factorization
and $d^{-4}\le (RL)^{-1}d^{-3}$ for $d>RL$. The bound
$\sum_{p>B}p^{-3}\ll B^{-2}/\log B$ by partial summation and the
convergent sum of $m^{-3}$ give part 3.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:length}]
It remains to match the lower estimate for the loss.
We give a choice for Lemma~\ref{lem:merger}. Take $L$ sufficiently
large. For $s>B^2/16$ leave the target empty. This costs at most
$O(L^{-6})$ in the integral of that lemma, since
$M_\infty(s)\le1/(4s)$ by continuous maximization.
For smaller $s$ with $s\in E_d$ proceed as follows.

\paragraph{An available size.}
If $d\in\mathcal B_L$, use $d$. For any factorization in that
definition the condition $s/j\in E_i$ follows from
\[
        \frac{d-1}{2d-1}<\frac sd<\frac{d+1}{2d+1}.
\]
Indeed these intervals about $1/2$ shrink with $d$,
and $d=ij\ge i$.

\paragraph{An isolated missing size.}
Choose the better of $d-1,d+1$ in the envelope. Write $d'$
for the chosen integer. When it requires a split $d'=ij$,
we have $i\le\sqrt{d'}$. Since $d>L$,
\[
       \left|\frac s{d'}-\frac12\right|
           <\frac1{d'}<\frac1{4i+2}
\]
for large $L$. This implies $s/j\in E_i$. The cost over the
whole interval $E_d$ is exactly $w_d$ by
Lemma~\ref{lem:one-miss}. A partial interval costs at most this.

\paragraph{Consecutive missing sizes.}
Here $s>s_L>L/2\ge B$. Set $i=\lceil4s/B\rceil$ and take $j$
so that $s/i\in E_j$. We have
\[
 4s/B\le i\le5s/B,\qquad
 2B/5\le2s/i\le B/2,\qquad |j-2s/i|<1 .
\]
Since $i\le B/4+1$, this gives $2\le i\le j\le B$ for large
$L$. Take $d'=ij$. The interval inclusion above applied first at
$j$ and then at $i$ yields $s/j\in E_i$. In particular
$Q_{d'}(s)>0$ and $d'\asymp s$. As $|d'-2s|<i=O(s/L)$,
\[
 0\le M_\infty(s)-Q_{d'}(s)
 \le\frac1{4s}-Q_{d'}(s)=\frac{(d'-2s)^2}{4s(d')^2}
                    \ll\frac1{s L^2}.
\]
The contribution on $E_d$ after applying the weight $s^{-3}$
is $O(d^{-4}/L^2)$.

In all three cases the rules of Lemma~\ref{lem:merger} hold,
with a common constant in $d'/(s+1)$ when a substitute is used.
For each fixed $R>1$, isolated omissions up to $RL$ cost at most
$\sum_{d\in\mathcal P_L}w_d+O_R(L^{-6})$ by
Lemma~\ref{lem:thin}(1). Consecutive omissions up to $RL$
cost $o_R(L^{-5}/\log L)$ by part 2, since $d>L$.
All omissions beyond $RL$ have total cost
\[
 \ll L^{-2}\sum_{\substack{d\in\mathcal C_L\\d>RL}}d^{-4}
           \ll\frac{1}{R L^5\log L}+L^{-13/2},
\]
apart from the initial $O(L^{-6})$ truncation.
For isolated omissions this uses $w_d\ll d^{-6}$.
First let $L\to\infty$, then $R\to\infty$. In view of
\eqref{eq:large-factor-sum}, the integral in \eqref{eq:merger}
is bounded above by $(\zeta(6)/5+o_L(1))/(L^5\log L)$.
This proves \eqref{eq:long-gap}.

If the loss is $O(b^2)$ then $L(b)\to\infty$ by
Theorem~\ref{thm:third}. Equation~\eqref{eq:long-gap} now gives
the necessary and sufficient condition
$L^5\log L\gg b^{-1/2}$. Monotonicity yields the stated equivalent
order by direct substitution. For repeated identical labels
use $I_\infty-I_L\asymp L^{-3}$ in \eqref{eq:third}.
\end{proof}

The distinction between the two length scales comes from
composite multiplicities. Using two labels lets the construction
simulate most large composite sizes near $L$. Missing primes and
their multiples have the smaller aggregate weight in
\eqref{eq:large-factor-sum}. The result concerns the variational
coefficient after passage to the state-count limit. It does not
supply a uniform rate in the original number of states.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Three entries and two target positions}\label{sec:three-prices}
The upper and lower comparisons of Lemma~\ref{lem:repeated}
coincide for $L=1,2$. At $L=3$ the answer lies strictly between
them. The difference comes from a nonconvex price as a function
of the target position.

\begin{theorem}[Three-entry optimum]\label{thm:three-prices}
As $b\downarrow0$,
\begin{equation}\label{eq:three-constant}
 \mathcal J_{\le3}(b)=C_*\sqrt b-K_*b+
                    A^3\frac{739}{1152}\,b^{3/2}+O(b^2).
\end{equation}
The coefficient after division by $A^3$ exceeds $I_3$ by $1/384$
and falls short of $I_4$ by $1/1152$. Thus allowing three entries
of different sizes recovers exactly three quarters of the
third-order benefit of a fourth identical entry.
\end{theorem}

\subsection{Pricing a list as a whole}
We give the upper argument for arbitrary fixed $L$. Put
$D=2^{L-1}$. For an irredundant cover of $a\Z$ write
\[
  d_i=\frac{h_i}{\gcd(a,h_i)},\qquad
  c_i=\frac{a}{\gcd(a,h_i)},\qquad
  \ell_i=\frac{d_i}{c_i}=\frac{h_i}{a}.
\]
Thus $d_i\le D$ and $\gcd(c_i,d_i)=1$. The induced classes
modulo the $d_i$ cover $\Z$. For a bounded nonnegative measurable
function $g$ on the positive half-line consider the inequalities
\begin{equation}\label{eq:profile-dual}
   \sum_i g(\ell_i t)\ \ge\ (1-t)_+,\qquad t>0.
\end{equation}
We require them almost everywhere for every such list, including
the singleton with $\ell_1=1$. There are only countably many lists.
If $g$ is nonincreasing, it suffices to check $c_i=1$ for every $i$.
In general a ratio $\ell_i\le1$ already pays the full right side,
since $g(s)\ge(1-s)_+$ almost everywhere.

\begin{lemma}[Lifting a target price]\label{lem:lift-price}
Suppose $g$ satisfies \eqref{eq:profile-dual}, and $g(s)=1-s$
on some interval $(0,\delta)$. Then
\begin{align}
 \mathcal J_{\le L}(b)
 &\le C_*\sqrt b-K_*b+A^3 I(g)b^{3/2}+O_{L,\delta}(b^2),
 \label{eq:lift-upper}\\
 I(g)&=\int_0^\infty\big(g(s)-(1-s)\big)\frac{\dd s}{s^3}.\notag
\end{align}
\end{lemma}
\begin{proof}
Separate $v<1$ as for Theorem~\ref{thm:third}. On $v\ge1$ a
cube type has gain
\[
 \Gamma_a(v)=\min(1,2\varepsilon v)
       +\pos{1-\varepsilon\big(av^3+1/(av)\big)}\le1.
\]
Its density $r(v)$ with respect to $\dd z$ uses a fraction
$h_i^2v^4 r(v)$ of the target at $w_i=h_i v$ for each entry.
Consequently it suffices for the upper estimate to have
\begin{equation}\label{eq:one-list-price}
 \Gamma_a(v)\le\psi_\varepsilon(v)+
                      \sum_i\frac{\Lambda(h_i v)}{h_i}.
\end{equation}
Indeed integrate against $r(v)\dd v$ and change variables separately
in each summand. The available target budget is
$\int_1^\infty\Lambda(w)w^{-4}\dd w$ as before.

Choose $0<\eta'\le10^{-3}/D$ with $A^2\eta'<\delta$ and use
\[
 \Lambda(w)=
 \begin{cases}
 p_\varepsilon(w),&w<\eta'/\varepsilon,\\
 w\big(g(\varepsilon A^2w)/A+2\varepsilon\big),
                                            &w\ge\eta'/\varepsilon .
 \end{cases}
\]
A square is paid for by one entry by Lemma~\ref{lem:stability-labels}
or by the term $2\varepsilon w$. We may discard redundant entries.
Set $t=\varepsilon A^2av$ and $x=v/A$, so $s_i=\ell_it$
and $\varepsilon av^3=tx^2$. We have
\begin{equation}\label{eq:whole-bonus}
 (1-tx^2)_+-\psi_\varepsilon(v)\le x(1-t)_+.
\end{equation}
For $x\ge1$ this is immediate. For $x<1$ and $tx^2<1$ use
$\psi_\varepsilon(v)\ge(1-x)(1+tx)$ by
\eqref{eq:psi-tight}, since $tx<1/x\le A$. When all entries
are in the second range, \eqref{eq:profile-dual} and
\eqref{eq:whole-bonus} prove \eqref{eq:one-list-price}.

It remains to check a list straddling the two ranges or lying
entirely in the first. Choose an entry $h$ in the first.
A singleton has $h\mid a$, so $h\le a$ and its price is sufficient
by Lemma~\ref{lem:stability-labels}, using monotonicity of
$av^3+1/(av)$ in $a\ge1$. Suppose there is a second entry.
The proof of that lemma gives both estimates
\begin{equation}\label{eq:initial-two}
 \frac{p_\varepsilon(hv)}h
 \ \ge\ v\left(\frac1{2A}-10\eta'\right),\qquad
 \frac{p_\varepsilon(hv)}h
 \ \ge\ 1-\psi_0(v)-10\eta'v .
\end{equation}
When $v\ge3$ the first exceeds one. Otherwise the second,
together with $\psi_\varepsilon(v)$, pays at least $1-0.03/D$.
If $t\ge 1/(10D)$ then $tx^2\ge1/(10DA^2)$, so this suffices
for $\Gamma_a(v)$ once $6\varepsilon<0.03/D$.
If $t<1/(10D)$ every $s_i$ is at most $1/10$. Any second entry
then pays at least $1/2-0.03/D$ in the first range, since
$\psi_0\le1/2$, or at least $0.9/A$ in the second.
This proves \eqref{eq:one-list-price} in all cases.

Finally subtract \eqref{eq:linear-base}. The expansion
\eqref{eq:tail-price} holds above $\eta'/\varepsilon$ with
constant depending on $\eta'$. The substitution $s=\varepsilon A^2w$
gives \eqref{eq:lift-upper} exactly as in the proof of
Theorem~\ref{thm:third}. We may choose $\eta'$ depending only
on $L,\delta$.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{The exact price for three entries}
\begin{proof}[Proof of Theorem~\ref{thm:three-prices}]
An irredundant cover with an induced modulus $4$ must have
moduli $(2,4,4)$. Indeed the only possible moduli are $1,2,3,4$.
One residue modulo $1$ ends the problem, two residues modulo $2$
would suffice or duplicate each other, and $(2,3,4)$ fails because
the class modulo $3$ meets both parities. More explicitly, on the
parity missed by the class modulo $2$, the last two classes cover
at most a fraction $1/3+1/2<1$. All remaining alternatives with
a $4$ have total density below one. Conversely $(2,4,4)$ works by
taking the odd integers and both even residues modulo four.

Let $u=12/7$ and define a continuous price
\begin{equation}\label{eq:three-price}
 g(s)=\begin{cases}
 M_3(s),&0\le s\le u,\\
 Q_4(s),&u\le s\le12/5,\\
 1/3-7s/72,&12/5\le s\le 2u,\\
 0,&2u\le s .
 \end{cases}
\end{equation}
It is nonincreasing and dominates $M_3$. Lists with all $d_i\le3$
satisfy \eqref{eq:profile-dual} because
$g(d_it)\ge (1-t)_+/d_i$ and $\sum_i1/d_i\ge1$.
For the exceptional list the constraint reads
$g(s/2)+2g(s)\ge1-s/4$. In fact
\begin{equation}\label{eq:half-price}
 g(s)=\max\left(M_3(s),\ \frac{1-s/4-M_3(s/2)}2\right),
\end{equation}
and on $u\le s\le2u$ the second expression gives equality and
$g(s/2)=M_3(s/2)$. To check the formula, for $s\le12/5$ use
$M_3(s/2)\ge Q_2(s/2)$ with equality for $4/3\le s\le12/5$.
The resulting bound is $Q_4(s)$, which first reaches $M_3$ at $u$.
For $12/5\le s\le6$ the competing expression is $1/3-7s/72$.
It dominates $Q_3(s)$ and vanishes at $2u$. Beyond $6$ the
competing expression is negative. This proves feasibility, including
all denominators $c_i$, and Lemma~\ref{lem:lift-price} applies.

For a matching assignment use the initial allocation of
Lemma~\ref{lem:stability-labels} below $\eta'/\varepsilon$.
Use the repeated-label construction of Lemma~\ref{lem:tail-L}
for $M_3$ on the remaining targets with $s<u$.
Leave $s>2u$ empty. For $u<s<2u$ set
\[
  a=\lf{w/(4A)},\qquad v=w/(4a),\qquad
  (h_1,h_2,h_3)=(2a,4a,4a),\qquad
  r(v)=\frac{1}{2(4a)^2v^4}.
\]
These formulas are read on each interval where $a$ is fixed,
with one density for each resulting type. They cover $a\Z$.
Demand is exactly one at $w$ and $1/8$ at $w/2$. At the latter
position delete one eighth of the old assignment. The two ranges
$(u,2u)$ and $(u/2,u)$ are disjoint, and $w\mapsto w/2$ is one-to-one,
so no demand is counted twice. Every new source has $v\ge A$.
For general lists the source constraint there is still automatic.
Summing all target loads at $hv$, divided by $h^2v^4$, over
$h\ge1$ counts each source density at least once and gives at
most $\zeta(2)/v^4\le1$.

On the upper interval $v=A+O(\varepsilon)$. Its value, in the
normalization of \eqref{eq:repeat-value} and per $w^{-3}\dd w$,
is
\[
 \frac{\Gamma_a(v)}{2v}=\frac{1-s/4}{2A}+O(\varepsilon).
\]
At $w/2$ the removed part has price $M_3(s/2)/(8A)+O(\varepsilon)$
per $(w/2)^{-3}\dd(w/2)$. This last measure equals
$4w^{-3}\dd w$. The net contribution at $w$ is consequently
$g(s)/A+O(\varepsilon)$ by \eqref{eq:half-price}.
Thus the construction attains the integral bound in
\eqref{eq:lift-upper} up to $O(b^2)$ in the original units.

For completeness the five slope changes in \eqref{eq:three-price}
are
\[
\begin{array}{c|rrrrr}
 s&2/3&6/5&12/7&12/5&24/7\\ \hline
 \Delta&3/4&5/36&7/144&-5/144&7/72 .
\end{array}
\]
The signed sum $\sum\Delta/(2s)$ is $739/1152$ by the integration
formula following \eqref{eq:tail-price}. The negative jump is
essential. The value of the resource at $w/2$ changes slope while
the same mixed cover continues to be used at $w$. Substitution of
$I_3=23/36$ and $I_4=185/288$ gives the stated differences.
\end{proof}

\begin{remark}
A pointwise maximization using only the largest entry of a cover
would make the class at $w/2$ free. Charging it at the fourth-copy
price for every $s$ is also incorrect. Its actual alternative use
switches from two to three copies at $s/2=6/5$. This is the reason
for the additional interval of \eqref{eq:three-price}.
\end{remark}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Sharp prices for every fixed cover length}\label{sec:sharp-price}

We now prove that the best price of Lemma~\ref{lem:lift-price}
gives the exact third coefficient for every fixed length cap.
The construction for three entries paired two intervals by hand.
Several different dilations can feed the same target. We account
for all its preimages before assigning integer labels. No monotonicity
or assumption about the set of tight inequalities is needed.

\subsection{The coefficient problem}
Retain $\varepsilon=\sqrt b$, $A=\zeta(2)^{1/4}$ and $D=2^{L-1}$.
For an irredundant cover use $d_i=h_i/\gcd(h_i,a)$,
$c_i=a/\gcd(h_i,a)$ and $\ell_i=d_i/c_i$ as in
Section~\ref{sec:three-prices}. Let $B(s)=(1-s)_+$ and
$\dd\mu(s)=s^{-3}\dd s$. A price is a bounded measurable
$g\ge0$ satisfying \eqref{eq:profile-dual} for each irredundant
profile, including the singleton $(1)$.
Define its cost and the optimal cost by
\begin{equation}\label{p19:price}
 I(g)=\int_0^\infty\big(g(s)-(1-s)\big)\dd\mu(s)
     =\tfrac12+\int_0^\infty(g-B)\dd\mu,\qquad
 \gamma_L=\inf_g I(g).
\end{equation}
The integrands after subtraction are nonnegative. The term $1/2$
is $\int_1^\infty(s-1)\dd\mu(s)$.

\begin{theorem}[Exact third coefficient]\label{p19:main}
For every fixed positive integer $L$, the infimum in
\eqref{p19:price} is attained, and
\begin{align}
 \mathcal J_{\le L}(b)-\mathcal J_{\le1}(b)
   &=A^3(\gamma_L-\tfrac12)b^{3/2}+O_L(b^2),\label{p19:increment}\\
 \mathcal J_{\le L}(b)
   &= C_*\sqrt b-K_*b+A^3\gamma_L b^{3/2}+O_L(b^2)
                         \qquad (b\downarrow0).\label{p19:full}
\end{align}
Here $C_*,K_*$ are the constants of \eqref{eq:constant} and \eqref{eq:nextK}.
There is a maximizing allocation for the coefficient problem.
For fixed $L$, rational linear programs enclose $\gamma_L$ to
arbitrary prescribed precision.
\end{theorem}

\subsection{A finite collection of dilation constraints}

If some $\ell_i\le1$, the profile inequality follows from $g\ge B$. Define
$\mathcal P_L$ using only the remaining profiles with all $\ell_i>1$. Specifically,
enumerate irredundant covers of $\Z$ of length at most $L$ with
$2\le d_i\le D$, testing residues over their common period. For each
cover allow all $1\le c_i<d_i$ coprime to $d_i$ independently.
This finite enumeration is exact. Indeed, for any multiple $a$ of
all the $c_i$, take $h_i=ad_i/c_i$. The class
$x\equiv u_i\bmod d_i$ is equivalent to
$ax\equiv au_i\bmod h_i$ by coprimality. In particular, the freedom
in choosing $a$ will be available even for denominators that differ.

Put $\alpha=1/(2D)$, $T=[\alpha,1]$ and $S=[\alpha,D]$.
For $t<\alpha$, every remaining profile has at least two entries,
each with $B(\ell_i t)\ge1/2$. For $t>1$ the right side of
\eqref{eq:profile-dual} vanishes. On $T$ all arguments belong to $S$. We may
therefore set $g=B$ off $S$ and clip $g$ at one on $S$ without
raising the cost or losing feasibility. In particular there are
finite-cost prices.

For $P\in\mathcal P_L$ write
\[
  c_P(t)=1-t-\sum_{i\in P} B(\ell_i t),\qquad
  (Ry)_P(t)=\sum_{i\in P}y(\ell_i t).
\]
Here $i\in P$ runs over occurrences. With $y=g-B$ the price
problem above baseline is to minimize $\int_S y\dd\mu$ subject
to $y\ge0$ and $Ry\ge c$. For nonnegative measurable $x_P$ on
$T$, extended by zero, set
\begin{equation}\label{p19:transpose}
  H_x(s)=\sum_{P\in\mathcal P_L}\sum_{i\in P}
                       \ell_i^2 x_P(s/\ell_i).
\end{equation}
The power two is forced by
$\dd\mu(s/\ell_i)=\ell_i^2\dd\mu(s)$. In particular
$\sum_P\int_T x_P(Ry)_P\dd\mu=\int_S yH_x\dd\mu$.

\begin{theorem}[Packing formula]\label{p19:packing}
Both extrema below exist and agree.
\begin{equation}\label{p19:pack}
 \gamma_L-\tfrac12
 =\min_{\substack{y\ge0\\ Ry\ge c}}\int_S y\dd\mu
 =\max_{\substack{x_P\ge0\\ H_x\le1}}
                \sum_{P\in\mathcal P_L}\int_T c_P x_P\dd\mu .
\end{equation}
For feasible $x,y$ the difference of the two objectives equals
\begin{equation}\label{p19:gap}
 \int_S y(1-H_x)\dd\mu+
 \sum_P\int_T x_P\big((Ry)_P-c_P\big)\dd\mu.
\end{equation}
\end{theorem}

\begin{proof}
All spaces in this proof carry the finite restriction of $\mu$.
The identity \eqref{p19:gap} follows by expanding the right side and
using the change of variables. In particular it gives weak duality.

We include the argument for equality because a formal dual of a
program on function spaces need not give a density-valued optimizer.
The box $Y=\{0\le y\le1\}$ is weak-star compact in $L^\infty(S)$ by
the Banach--Alaoglu theorem. Each inequality $Ry\ge c$ can be tested
against nonnegative $L^1(T)$ functions, and \eqref{p19:transpose} takes
such tests to $L^1(S)$. These constraints are weak-star closed.
Clipping the price as above shows that the minimum $p$ exists on
this box and equals the unrestricted minimum. Likewise every feasible
$x$ has $x_P\le1$ almost everywhere, by considering a single term
of $H_x$ at $\ell_i t$. Testing $H_x\le1$ against $L^1(S)$ uses the
same change of variables in reverse. The feasible packing set is a
closed subset of a finite product of weak-star compact boxes. The
objective is weak-star continuous, so a maximum exists.

For any $q<p$ and $x$ in the nonnegative cone of
$\prod_P L^1(T)$ consider the continuous affine function of $y$
\[
 F(y,x)=\int_S y\dd\mu+\sum_P\int_T x_P(c_P-(Ry)_P)\dd\mu.
\]
For each $y\in Y$ some $x$ gives $F(y,x)>q$. Take zero if the
cost suffices, and otherwise a large multiple of the indicator of
a violated constraint on a set of positive measure. Compactness
gives finitely many choices $x^1,\ldots,x^n$ covering $Y$ by these
strict inequalities. The compact convex image
$\{(F(y,x^j))_{j=1}^n:y\in Y\}$ misses $(-\infty,q]^n$. Strict
separation in $\R^n$ gives a nonzero normal with nonnegative
coordinates, since the latter set is unbounded below in every
coordinate. Normalize the coordinates to sum to one. The resulting
convex combination $x$ of the tests then satisfies
\begin{equation}\label{p19:penalty}
 q<\min_{y\in Y} F(y,x)=
       \sum_P\int_T c_Px_P\dd\mu-\int_S(H_x-1)_+\dd\mu .
\end{equation}
The last equality minimizes $(1-H_x)y$ pointwise over $[0,1]$.

This test can overload targets. Reduce it simultaneously at all
preimages by putting
\[
 x'_P(t)=x_P(t)\min_{i\in P}\rho(\ell_i t),\qquad
 \rho(s)=1/\max(1,H_x(s)).
\]
Then $H_{x'}\le\rho H_x\le1$. All statements concern almost every point. Since $c_P\le1$, the loss of objective
is at most
\[
 \sum_P\int_T x_P(t)\sum_{i\in P}(1-\rho(\ell_i t))\dd\mu(t)
 =\int_S H_x(1-\rho)\dd\mu
 =\int_S(H_x-1)_+\dd\mu.
\]
Consequently a feasible packing has value greater than $q$.
Letting $q$ increase to $p$ proves equality. The case of an empty
profile family gives zero on both sides directly.
\end{proof}

\subsection{From measurable allocations to integer covers}

\begin{proof}[Proof of Theorem~\ref{p19:main}, asymptotic statements]
The upper bound is Lemma~\ref{lem:lift-price} applied to the minimizing
price, which equals $1-s$ on $(0,\alpha)$. That lemma charges
the entries of a list together. In particular, it does not require
a separate bound on each entry in terms of its induced modulus.

We recall how the two capacity constraints read in the coordinates
$v=z/\varepsilon$ and $w=hv$. A type $\tau$ has source density
$r_\tau(v)$ with respect to $\dd z$, and each entry $h$ contributes
one target term. By the substitution in \eqref{eq:allocation},
\begin{equation}\label{p19:loads}
 \sum_\tau r_\tau(v)\le1,\qquad
 \sum_\tau\sum_{h\in H_\tau} h^2(w/h)^4 r_\tau(w/h)\le1 .
\end{equation}
For the reverse inequality take an optimal packing $x$ in
\eqref{p19:pack}. In the single-entry construction of
Theorem~\ref{thm:third} and Lemma~\ref{lem:tail-L}, use the variable
$s=\varepsilon A^2 w$. On $S$ all targets lie in its tail for
sufficiently small $\varepsilon$. To see this for large fixed $L$,
one may use a cutoff $\eta'/\varepsilon$ with
$0<\eta'<\min(10^{-3},\alpha/A^2)$.
The initial allocation is still valid by Lemma~\ref{lem:stability-labels}.
The tail estimate uses $1/w\le\varepsilon/\eta'$ and its error
constant can depend on this fixed cutoff.

Keep the allocation outside $S$. Inside $S$ retain a fraction
$1-H_x(s)$ of the singleton allocation. Where $s<1$ this assignment
at full capacity has $a=h=\lf{w/A}$, $v=w/h\ge A$ and value per
unit of $w^{-3}\dd w$, after division by $\varepsilon$, equal to
\[
               \Gamma_a(v)/v=B(s)/A+O_L(\varepsilon).
\]
Indeed $v=A+O_L(\varepsilon)$ and $\varepsilon av^3=sv^2/A^2$.
Where $s\ge1$ one may simply leave the singleton target empty,
since the same leading term is zero. As
$w^{-3}\dd w=\varepsilon^2 A^4\dd\mu(s)$, the removal from the
singleton benchmark costs
\begin{equation}\label{p19:removed}
 \varepsilon^3 A^3\int_S B H_x\dd\mu+O_L(\varepsilon^4)
\end{equation}
in original units. The singleton construction attains
$\mathcal J_{\le1}(b)$ up to $O_L(\varepsilon^4)$.

Fix a profile $P$, put $C_P=\lcm_{i\in P} c_i$ and, for $t\in T$,
choose
\begin{equation}\label{p19:rounding}
 a=C_P\lf{\frac{t}{\varepsilon A^3 C_P}},\quad
 v=\frac{t}{\varepsilon A^2a},\quad
 h_i=a\ell_i,\quad
 r_{P,a}(v)=\frac{x_P(t)}{a^2 v^4}.
\end{equation}
The density applies on each interval of constant $a$ and is zero
elsewhere for that choice. Sum densities if types coincide. There
are only finitely many such integers at fixed $\varepsilon$. They
are positive for small $\varepsilon$, realize \eqref{eq:cover}, and
give $A\le v\le A+O_L(\varepsilon)$ uniformly since $t\ge\alpha$.

The $i$th target has $s=\ell_i t$. Its load from \eqref{p19:rounding}
is $h_i^2v^4r_{P,a}(v)=\ell_i^2x_P(t)$. For almost every $s$ the
pair $(P,i)$ specifies a unique $t=s/\ell_i$ and hence a unique
$a$ whenever it contributes. Thus the added loads sum to $H_x$,
including collisions between different profiles and repetitions
within one profile. No new source has $v<A$. For $v\ge A$ the first
constraint in \eqref{p19:loads} follows from the second, since
\[
 \sum_\tau r_\tau(v)
 \le\sum_{h\ge1}\frac{\text{total load at }hv}{h^2v^4}
 \le\frac{\zeta(2)}{v^4}\le1 .
\]
The first inequality counts each occurrence of a source at least
once. Countably many changes of variables preserve the null-set
convention.

On a piece of constant $a$, $\dd v=\dd t/(\varepsilon A^2 a)$.
The new contribution is therefore
\[
 \varepsilon\Gamma_a(v)r_{P,a}(v)\dd v
  =\varepsilon^3 A^4\frac{\Gamma_a(v)}v x_P(t)\dd\mu(t).
\]
Here $\varepsilon av^3=tv^2/A^2$ and
$\varepsilon/(av)=\varepsilon^2 A^2/t$. The positive part is
Lipschitz, so $\Gamma_a(v)/v=(1-t)/A+O_L(\varepsilon)$,
even at the cutoff $t=1$. Sum and subtract \eqref{p19:removed}.
By \eqref{p19:transpose} the net gain is
\[
 \varepsilon^3 A^3\sum_P\int_T c_P x_P\dd\mu+O_L(\varepsilon^4).
\]
All errors integrate uniformly over the fixed compact domains.
The packing formula and the $L=1$ expansion of
Theorem~\ref{thm:third} finish the proof of
\eqref{p19:increment} and \eqref{p19:full}.
\end{proof}

\subsection{Rational approximations with an error bound}

The compactness proof alone has no stopping rule for numerical
approximations. We give one using random dilations of the price.
Centering the dilation at one is essential near the origin, where
a change of slope would have infinite cost.

For an integer $N\ge4$, take any rational grid on $S$ including the
endpoints and $1$ such that consecutive nodes $a<b$ satisfy
$b-a\le a/N$. For instance multiply successively by $1+1/N$,
inserting $1$ and stopping at $D$. Write $U_N$ for the minimum
cost on prices continuous and piecewise affine on this grid, with
$g=B$ off $S$. Jumps at the two outer endpoints are allowed.
Require $B\le g\le2$ on $S$ and \eqref{eq:profile-dual} for the finite
profiles on $T$.

\begin{theorem}[Effective enclosure]\label{p19:grid}
The number $U_N$ is the optimum of a rational linear program and
\[
             U_N-\frac{1/6+2/\alpha^2}{N}
                  \le\gamma_L\le U_N .
\]
In particular the infimum over rational piecewise affine prices is
the measurable minimum.
\end{theorem}
\begin{proof}
Use the nodal values as variables. For each profile subdivide $T$
at the points where an $\ell_i t$ is a grid node. On each resulting
interval both sides of \eqref{eq:profile-dual} are affine. Testing its endpoints
suffices. No argument leaves $S$ on $T$. The objective has rational
coefficients since
\begin{equation}\label{p19:integrate}
 \int_a^b(u+vs)\dd\mu(s)
   =\tfrac u2(a^{-2}-b^{-2})+v(a^{-1}-b^{-1}).
\end{equation}
The feasible polytope is bounded and nonempty, as is seen by
setting all nodal values to one. It has a rational optimal vertex.

Take an optimal price $g$ bounded by one with the prescribed exterior
values. Put $\delta=N^{-1/2}\le1/2$ and
\[
 k(u)=\frac{(\delta-|u-1|)_+}{\delta^2},\qquad
 G(s)=\int_0^\infty k(u)g(us)\dd u .
\]
The density $k$ has mean one and variance $\delta^2/6$. For any
fixed $t>0$, the exceptional null set for \eqref{eq:profile-dual} is null in
$u$ after scaling by $t$. Integrating yields
$\sum_i G(\ell_i t)\ge\int k(u)B(ut)\dd u\ge B(t)$ by convexity,
and $G\ge B$ as well. Subtract $1-us$ before using Tonelli's
theorem. The mean identity cancels the linear term exactly and
the change of variable $s\mapsto us$ gives
\begin{equation}\label{p19:moment}
                      I(G)=(1+\delta^2/6)I(g).
\end{equation}

Here is an explicit bound on the interpolation error.
Writing the averaging kernel as $s^{-1}k(v/s)$ and differentiating
twice in $s$ gives the kernel
$s^{-3}(2k+4u k'+u^2 k'')$ at $u=v/s$, with $k''$ a signed
measure. It follows that
\[
 |G''(s)|\le s^{-2}(2+12/\delta+9/\delta^2)
           \le 16/(\delta^2s^2)
 \quad\text{almost everywhere}.
\]
Indeed $u\le3/2$ on the support, $\int|k'|=2/\delta$ and
$\|k''\|_{\rm TV}=4/\delta^2$. For a direct justification with
measurable $g$, approximate $g$ by smooth functions in $[0,1]$
in local $L^1$. The displayed kernel bound holds for their averages
and these converge uniformly on each compact subinterval of
$(0,\infty)$. Thus the following interpolation estimate passes to
the limit as well. On $[a,b]$ the chord of $G$ differs from $G$ by
at most
\[
      \frac{(b-a)^2}8\,\frac{16}{\delta^2a^2}\le\frac2N .
\]
Interpolate $G$ on $S$ and increase each nodal value by $2/N$.
The resulting price lies between $G$ and $G+4/N$ there and is at
most two. Restoring $B$ outside $S$ preserves all the required
inequalities by the initial reduction. Its cost is at most
$I(G)+4\mu(S)/N$. Finally $I(g)\le1$, for instance by comparison
with $\max_{1\le d\le D}(1-s/d)_+/d$.
Indeed at $s=\ell_i t$ the line with $d=d_i$ pays at least
$B(t)/d_i$ and $\sum_i1/d_i\ge1$ by density. Its cost is $I_D$
of \eqref{eq:IL}, at most $\zeta(2)-1<1$.
Combining \eqref{p19:moment} with $\mu(S)\le1/(2\alpha^2)$ proves
the estimate and the last assertion of Theorem~\ref{p19:main}.
\end{proof}

\begin{corollary}[The sequence of exact costs]\label{p19:growth}
The sequence $\gamma_L$ is nondecreasing and, as $L\to\infty$,
\[
         \zeta(2)-1-\gamma_L
           \sim \frac{\zeta(6)}{5L^5\log L}.
\]
\end{corollary}
\begin{proof}
Monotonicity follows by inclusion of the profile families. Subtract
\eqref{p19:full} from the unrestricted expansion and compare with
Theorem~\ref{thm:length}. To avoid any uniformity assumption on the
remainder in \eqref{p19:full}, for each $L\ge2$ choose $b_L<1/L$
so small that, after division by $A^3 b_L^{3/2}$, the error in the
fixed-$L$ difference is at most $L^{-6}$ and
$\sqrt{b_L}\le L^{-6}$. Apply the joint limit of that theorem along
this sequence. Both errors are $o(1/(L^5\log L))$.
\end{proof}

\section{When an optimal price must increase}\label{sec:turns}

The price for three entries in Section~\ref{sec:three-prices} has
a downward change of slope, but is still nonincreasing. It is
tempting to impose monotonicity in \eqref{eq:profile-dual} since it
removes every denominator $c_i$ from consideration. We will see
that this restriction first has a strictly positive cost at seven
entries. The mechanism is an exchange of capacity between four
smaller positions and one larger position. A second change occurs
at ten entries, when the optimal price vanishes on an interval
and then becomes positive again.

\subsection{A finite recursion and an optimality criterion}

Use $B$, $\mu$, $D$, $\alpha$ and $\mathcal P_L$ from
Section~\ref{sec:sharp-price}. For a profile $P$ write $d(P)$ for
its largest \emph{ratio} and $m(P)$ for the multiplicity of that
ratio. For each smaller entry put $q_i=\ell_i/d(P)$, counted with
repetitions. In this section $\sum_i'$ denotes the sum over these
smaller entries. Consider the operator
\begin{equation}\label{p20:rec}
 (\mathcal T f)(s)=\max\left\{B(s),\
    \max_{P\in\mathcal P_L}
     \frac{1-s/d(P)-\sum_i' f(q_i s)}{m(P)}\right\}.
\end{equation}
An empty inner maximum contributes no term. A nonnegative price
satisfying this recursion with equality is feasible. Indeed, put
$s=d(P)t$ and move the smaller terms to the left. The case $t>1$
is automatic.

\begin{lemma}[Finite termination]\label{p20:termination}
For each fixed $L$ there is exactly one pointwise fixed point of
\eqref{p20:rec}. It is a continuous rational piecewise affine
function with finitely many pieces, obtainable by iterating from
$B$. It equals $B$ on $(0,\alpha]$ and vanishes on $[D,\infty)$.
\end{lemma}
\begin{proof}
For $f\ge B$, every expression inside the maximum is at most one.
At $s\le\alpha$ the baseline at the largest and smaller arguments
already pays any profile, since there are at least two terms and
each is at least $1/2$. Hence $(\mathcal T f)(s)=B(s)$ there.
For $s\ge D$ the terms besides $B$ are nonpositive.
Let $\rho<1$ be the largest smaller ratio $q_i$ in the finite
family, taking zero if none occurs. Agreement on $(0,h]$ implies
agreement after applying $\mathcal T$ on $(0,h/\rho]$, with direct
termination if $\rho=0$. Thus two successive iterates agree
everywhere once the interval of agreement reaches $D$. Every fixed
point has the same initial segment, so is the resulting function.
Dilation, finite addition and taking maxima preserve the stated
piecewise affine property.
\end{proof}

The lemma constructs a candidate. Decreasing a smaller value can
force an increase elsewhere, and increasing it can make several
larger values cheaper. For this reason pointwise equality in
\eqref{p20:rec} is not by itself an optimality argument.

Let $g$ be feasible with finite cost and $W=\{s:g(s)>B(s)\}$.
On each measurable piece $E_P$ of a partition of $W$ choose a
profile $P$ achieving equality
\begin{equation}\label{p20:tight}
 m(P)g(s)+\sum_i'g(q_i s)=1-s/d(P).
\end{equation}
Allow empty pieces. Define
\begin{equation}\label{p20:beta}
 \beta=\mathop{\rm ess\,sup}_{u>0}
    \sum_P\frac1{m(P)}\sum_i' q_i^2 [u/q_i\in E_P].
\end{equation}
It is enough to find one choice with $\beta<1$. Several profiles
can give the same line on a whole interval while placing different
demands at the smaller positions.

\begin{theorem}[Stability and uniqueness]\label{p20:stable}
If the choice above has $\beta<1$, every feasible price $h$ of
finite cost satisfies
\begin{equation}\label{p20:stab}
 I(h)-I(g)\ \ge\
       \frac{1-\beta}{1+\beta}\int_0^\infty |h-g|\dd\mu .
\end{equation}
In particular $I(g)=\gamma_L$ and the optimizer is unique up to
null sets.
\end{theorem}
\begin{proof}
Set $p=(h-g)_+$ and $n=(g-h)_+$. Both are integrable since $g-B$
and $h-B$ are nonnegative and integrable. The function $n$ vanishes
off $W$. At $s\in E_P$ with $n(s)>0$, subtract \eqref{p20:tight}
from the corresponding inequality for $h$. Thus on all of $E_P$,
\[
 n(s)\le\frac1{m(P)}\sum_i'p(q_i s).
\]
Substituting $u=q_i s$ and summing gives
$\int n\dd\mu\le\beta\int p\dd\mu$. Consequently
\[
 (1+\beta)\int(p-n)\dd\mu-(1-\beta)\int(p+n)\dd\mu
            =2\int(\beta p-n)\dd\mu\ge0 .
\]
The left side gives exactly \eqref{p20:stab}.
\end{proof}

There is also a direct way to see the associated packing. Given
the indicator of $W$, assign primary load $z(s)$ by
\begin{equation}\label{p20:back}
 z(s)=[s\in W]\left(1-\sum_P\frac1{m(P)}
                       \sum_i' q_i^2 [s/q_i\in E_P]z(s/q_i)\right).
\end{equation}
For the fixed point of Lemma~\ref{p20:termination} this recursion
runs downwards from $D$, terminating because each dependency
increases the argument by a factor at least $1/\rho$. If $\beta<1$,
induction gives $1-\beta\le z\le1$ almost everywhere on $W$.
At $s\in E_P$ set $x_P(s/d(P))=z(s)/(m(P)d(P)^2)$, taking
zero elsewhere. Here $s/d(P)\le1$ by tightness, and it exceeds
$\alpha$ since profiles are already paid by the baseline below
that cutoff and $g(s)>B(s)$. At targets in $W$ the total load
is one by \eqref{p20:back}, and off $W$ it is at most $\beta$.
Both terms of \eqref{p19:gap} vanish. Rational intervals of
selection therefore give rational step allocations.

\subsection{From integer partitions to all possible covers}

Our search considers an easily generated family of partitions.
Starting with $\Z$, split one distinguished class of modulus $h$
into $j$ classes of modulus $jh$ for $j\ge2$, retain $j-1$ of them
and continue with the last class. The budget decreases by $j-1$.
The resulting ordered moduli satisfy
$d_1\mid d_2\mid\cdots\mid d_r$ and $\sum_i1/d_i=1$.
Conversely, any such list gives a partition. Choose the classes
in order, since earlier classes occupy whole residues modulo the
next modulus and the density condition guarantees a free one.

For candidate generation we use these partitions with $c_i=1$
in \eqref{p20:rec}. Between changes at smaller arguments, compare
the resulting affine functions. At a tie prefer the larger right
slope and then the smaller
$\sum_i' q_i^2/m(P)$. The accepted certificates contain all price
nodes and the selected interval endpoints. Their verification uses
neither the search order nor the assumption that the worst cover is
a partition.

For completeness we give the enumeration bound, a theorem of
Simpson~\cite[Theorem 2]{Simpson}. The matching argument explains
the form of the restrictions used below. Write
$\omega_*(n)=\sum_{p\mid n}(p-1)\nu_p(n)$.

\begin{lemma}[Divisor bound]\label{p20:simpson}
Let $n$ be the least common multiple of the moduli $d_i$ of an
irredundant cover of $\Z$ of size $r$. For every proper divisor
$a$ of $n$,
\begin{equation}\label{p20:filter}
     \#\{i:d_i\nmid a\}\ge1+\omega_*(n)-\omega_*(a).
\end{equation}
In particular $n\le2^{r-1}$.
\end{lemma}
\begin{proof}
Write residues modulo $n$ in Chinese remainder coordinates with
ordinary base-$p$ digits for each prime power. Each class prescribes
values on some digits. All digits occur, by the definition of $n$.
Give a digit of alphabet size $p$ exactly $p-1$ slots. For a set of
digits $U$, write $N(U)$ for the classes prescribing at least one
of them and $c(U)$ for the number of slots.

Suppose $U$ is inclusion-minimal among nonempty sets with
$|N(U)|\le c(U)$. Match each class of $N(U)$ to one of the slots
of the digits it prescribes in $U$. Hall's condition holds. Indeed,
for a nonempty set of such classes with neighboring digits $V$,
their number is at most
$|N(U)|-|N(U\setminus V)|\le c(V)$ by minimality, including
$V=U$. Pick for each digit a value different from the values
prescribed by its at most $p-1$ matched classes. This avoids all
of $N(U)$ simultaneously. Every assignment of the other digits
must now be covered by a class outside $N(U)$, which is independent
of those in $U$. That proper subfamily covers everything,
contradicting irredundancy.

Take the digits of $n$ beyond those specified by modulus $a$.
Their neighboring classes are exactly those with $d_i\nmid a$.
This proves \eqref{p20:filter}. Taking $a=1$ gives
$\omega_*(n)\le r-1$ when $n>1$, so $n\le2^{r-1}$.
\end{proof}

\subsection{A four-entry calculation by hand}

\begin{proposition}\label{p20:four}
The unique optimal price at length four, up to null sets, is the
continuous polygon through the following nodes, extended by zero.
Its cost is $\gamma_4=2969/4608$.
\[
\begin{array}{c|rrrrrrrr}
s&0&2/3&6/5&12/7&12/5&24/7&24/5&6\\ \hline
g(s)&1&1/3&1/5&1/7&1/10&1/14&1/20&0
\end{array}
\]
\end{proposition}
\begin{proof}
The lines from Section~\ref{sec:length} occur in order of indices
$1,2,3,4,6,8$, followed by $1/4-s/24$ and finally zero.
The price is nonincreasing, so it suffices to check integer moduli.
Evaluation at the endpoints shows $g\ge M_4$ everywhere and
$g\ge\max(Q_6,Q_8)$ up to $24/5$. The first comparison handles
every list of period at most four by the density bound.

By Lemma~\ref{p20:simpson} the only periods above four are six
and eight. For period six there must be at least three multiples
of three and two even moduli by \eqref{p20:filter}. If a modulus
two occurs, the profile costs at least as much as $(2,6,6,6)$.
Otherwise the density bound forces $(3,3,6,6)$. For period eight
there are at least two eights. Density forces a two, and two
classes modulo two are impossible by irredundancy. The only
possibility is $(2,4,8,8)$.

Put $s=dt$ for the largest modulus $d$. Up to $s=24/5$ each
entry of modulus $e$ pays at least $(1-t)/e$. For $s>24/5$
only $s\le d$ needs checking. For the first two profiles the
required inequalities are
\[
 g(s/3)+3g(s)\ge1-s/6,\qquad
 2g(s/2)+2g(s)\ge1-s/6 .
\]
Use $Q_3(s/3)$ and $Q_6(s/2)$ respectively on the smaller
arguments. Together with $g(s)=1/4-s/24$ these give slacks at
least $1/12+s/216$ and $-1/6+s/18$. For the last profile,
$g(s/4)+g(s/2)\ge Q_3(s/4)+Q_6(s/2)=1/2-s/24$.
Adding $2g(s)$ proves the bound for $s\le6$, and the first
two entries suffice from $6$ to $8$.

Up to $12/5$ use the tight repeated profiles. Then use $(2,6,6,6)$
to $24/7$ and $(2,4,8,8)$ to $6$. Substitution in the lines above
gives \eqref{p20:tight}, including after the change at $24/5$.
The three smaller-position loads in \eqref{p20:beta} are
$1/27,1/32,1/8$ on $(4/5,8/7),(6/7,3/2),(12/7,3)$ respectively.
Their maximum combined load is $1/8$. Apply
Theorem~\ref{p20:stable} and sum each slope jump divided by twice
its position as in Section~\ref{sec:three-prices}.
\end{proof}

\subsection{Two changes in the shape of the optimum}

\begin{theorem}[Exact prices through ten entries]\label{p20:finite}
For $1\le L\le10$ the minimizing price has a unique continuous
representative. It is the rational piecewise affine fixed point
of \eqref{p20:rec}. For $L\le6$ it is nonincreasing. Each of the
four prices for $7\le L\le10$ has a strictly increasing segment.
At $L=7$ every feasible nonincreasing price costs at least
$\gamma_7+10^{-9}$. The positive set of the continuous price is
an interval for $L\le9$. At $L=10$ it is
\begin{equation}\label{p20:gap}
 \left(0,\frac{65880}{301}\right)
     \ \cup\
 \left(\frac{774144}{3457},\frac{37440}{131}\right).
\end{equation}
\end{theorem}

\begin{proof}[Proof with finite rational certificates]
At $L=1,2$ the repeated prices are forced by their individual lines.
At $L=3$ use \eqref{eq:three-price}. The only secondary load for
the selected tight profiles is $1/8$ on $(6/7,12/7)$, so
Theorem~\ref{p20:stable} also gives uniqueness there.
Proposition~\ref{p20:four} handles the next case.

For $4\le L\le10$ the data for this proof are in
\texttt{price-certificates.json} in the archive's
\texttt{work/tests} directory. Each entry consists of rational
nodes $(s,g(s))$ with linear interpolation and zero extension,
and the left endpoints of the intervals of selection with the
chosen lists. An empty list records an interval where $g=0$.
The following verification steps specify a finite proof by
exhaustion. The program \texttt{check\_prices.py} implements them
using integer and fraction arithmetic. Appendix~\ref{app:prices}
gives exact totals and replication details.

\begin{enumerate}
\item Check increasing abscissae, $g\ge B$, the initial line $1-s$
and terminal value zero. Check $g(s/c)\ge g(s)$ for each integer
$2\le c<D$ at every node and every node multiplied by $c$.
Both functions are affine between these points and vanish
eventually. This justifies replacement of every $d_i/c_i$ by $d_i$
in the feasibility test even for a price with positive slopes.
\item For every $2\le r\le L$ and $2\le n\le 2^{r-1}$ with
$\omega_*(n)<r$, take the nondecreasing $r$-tuples of divisors
$d_i\ge2$ of $n$ with least common multiple $n$. Keep only
those satisfying \eqref{p20:filter} and $\sum n/d_i\ge n$.
With $r>d$ there cannot be $d$ occurrences of $d$, since
either a residue repeats or those classes alone suffice.
\item For each surviving list test
$\sum_i g(d_it)\ge1-t$ at $0,1$ and at the interior points
$s/d$ for nodes $s$ and divisors $d\ge2$ of $n$. The endpoint
conditions at zero and one are automatic. A row with
$d g(dt)\ge1-t$ for every such $d$ follows from density.
If a list fails, examine its possible residues modulo $n$.
Beginning with the first uncovered point, branch on the modulus
of a remaining class that contains it. The point fixes that
residue uniquely. Reject a branch if the remaining densities
are insufficient, if a chosen class loses its last private point,
or if full coverage occurs before the list is used up.
Every irredundant realization can follow one branch to completion,
since a private point in the final cover is private at all earlier
stages. None of the failing lists has such a realization.
\item Verify the divisibility and density-one conditions on each
selected list. For $s$ in its assigned interval check
\eqref{p20:tight} at both ends and at all internal preimages
of price nodes under the dilations $s\mapsto q_i s$ and the
identity. Check that empty pieces are identically zero.
For each smaller entry add $q_i^2/m(P)$ on the interval scaled by
$q_i$. Sort all endpoints and sum the changes to obtain $\beta$.
\end{enumerate}

The resulting data are as follows. Nodes include zero and the
last endpoint. The fourth column counts positive-slope pieces.
The costs in the last column are rounded for readability.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$L$ & Nodes & $\beta$ & Rises & $\gamma_L$\\
\midrule
4 & 8 & $1/8$ &0&0.644314236111\\
5 &15 &$59/432$ &0&0.644838847094\\
6 &19 &$1/8$ &0&0.644910945365\\
7 &39 &$59/432$ &4&0.644930741935\\
8 &51 &$5/32$ &7&0.644932785218\\
9 &78 &$43/216$ &13&0.644933113118\\
10&99 &$167/864$ &17&0.644933159283\\
\bottomrule
\end{tabular}
\end{center}
All maxima are below one. Theorem~\ref{p20:stable} gives
optimality and uniqueness almost everywhere. Continuous
representatives agreeing almost everywhere agree everywhere.
Feasibility and tightness give the fixed point identity.
The signs of the slopes and the zero nodes give the asserted
positive sets. In particular $g(256)=1/1024$ in the second
component of \eqref{p20:gap}.

It remains to quantify the cost of monotonicity at seven entries.
On the interval
\[
 (a,b)=\left(\frac{171360}{7993},\frac{240}{11}\right)
\]
the tight list is $(2,4,12,12,24,48,48)$. The four smaller
positions $s/24,s/12,s/4,s/2$ have prices $Q_2,Q_4,Q_{10},Q_{20}$
respectively. Substitution gives
\[
 2g(s)=1-s/48-Q_2(s/24)-Q_4(s/12)
                     -2Q_{10}(s/4)-Q_{20}(s/2)=s/960 .
\]
For nonincreasing $h$, pair $a+x$ with $b-x$ for
$0<x<(b-a)/2$. The sum of the two absolute errors is at least
$(b-a-2x)/1920$. Integration, followed by \eqref{p20:stab},
gives
\[
 I(h)-\gamma_7\ge
 \frac{1-59/432}{1+59/432}\frac{(b-a)^2}{4\cdot1920\,b^3}
 =\frac{79274063}{57819399891148800}>10^{-9}.
\]
\end{proof}

\begin{figure}[htbp]
\centering
\begingroup
\footnotesize
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\begin{scope}
 \node[anchor=west] at (-.12,3.5) {$L=7$\qquad $10^3g(s)$};
 \fill[black!10] (2.8775,0) rectangle (3.6364,3.1);
 \foreach \y/\t in {0/10.8,.8/11.2,1.6/11.6,2.4/12.0} {
   \draw[black!28,thin] (0,\y)--(6,\y);
   \node[left] at (0,\y) {$\t$};
 }
 \draw[->] (0,0)--(6.4,0) node[below] {$s$};
 \draw[->] (0,0)--(0,3.35);
 \foreach \x/\t in {0/20,2/21,4/22,6/23}
    \draw (\x,0)--(\x,-.055) node[below] {$\t$};
 \draw[thick] (0,3.09136)--(.71813,1.53984)--(1.14286,.92025)
   --(2.87752,.73204)--(3.63636,1.12727)--(6,.10139);
 \draw[very thick] (2.87752,.73204)--(3.63636,1.12727);
 \node at (3.25,2.27) {$g(s)=s/1920$};
 \draw[->] (3.25,2)--(3.25,1.13);
\end{scope}
\begin{scope}[xshift=7.8cm]
 \node[anchor=west] at (-.12,3.5) {$L=10$\qquad $10^3g(s)$};
 \fill[black!10] (.9791,0) rectangle (1.3366,3.1);
 \foreach \y/\t in {0/0,1.25/0.5,2.5/1} {
   \draw[black!28,thin] (0,\y)--(6,\y);
   \node[left] at (0,\y) {$\t$};
 }
 \draw[->] (0,0)--(6.4,0) node[below] {$s$};
 \draw[->] (0,0)--(0,3.35);
 \foreach \x/\t in {0/205,1.05882/220,2.47059/240,3.88235/260,5.29412/280}
    \draw (\x,0)--(\x,-.055) node[below] {$\t$};
 \draw[thick] (0.00000,2.87174)--(0.12489,2.79463)--(0.19005,2.62154)--(0.28540,2.33209)
  --(0.58824,1.78612)--(0.97909,0.00000)--(1.33660,0.00000)--(1.57895,0.60838)
  --(1.88641,1.41350)--(1.92410,1.48819)--(1.94932,1.53657)--(2.02262,1.72147)
  --(2.12736,1.99350)--(2.39529,2.33796)--(3.01708,2.52016)--(4.66298,2.29779)
  --(5.60784,0.48225)--(5.70364,0.00000)--(6.00000,0.00000);
\end{scope}
\end{tikzpicture}
\endgroup
\caption{Two local views of the unique continuous prices.
Shading marks the first increase at seven entries and the open
interval of zero price at ten entries. The left vertical scale is
truncated. The plotted coordinates are rounded for display.}
\label{fig:turns}
\end{figure}

\section{Limits of the method and open questions}\label{sec:limits}
The finite simulation and prime-sum estimates do not require any
assumption on the nontrivial zeros of $\zeta$. The numerical smooth
bound of Theorem~\ref{thm:optimal} uses the classical zero-location
theorem as an external input. None of these results decides
$\Pclass$ versus $\NP$. Three points delimit the argument.

\paragraph{Simultaneous successes.}
The pumping argument uses a bound independent of word length.
Even polynomial growth of ambiguity with length permits two cycles
in sequence. A path may spend $i$ steps on a first self-loop, cross
one edge, and spend $N-1-i$ steps on a second self-loop. There are
$N$ accepting paths on length $N\ge1$. The single-cycle description
of a run already fails in this example.

\paragraph{Density and divisibility.}
Example~\ref{ex:failure} rules out a direct upper bound by $V^+$,
and Example~\ref{ex:two} shows that a real-valued capacity can also
overestimate the true cost. Theorem~\ref{thm:third} shows that covers with
several entries affect the third term at the small endpoint.
Lemma~\ref{lem:repeated} reduces all covers to repeated identical
labels at the expense of a possible increase in length.
Theorem~\ref{thm:three-prices} determines the exact cost at length
three by pricing a pair of target positions together.
Theorem~\ref{p19:main} proves that a minimizing price gives the
exact third term for every fixed length. Theorem~\ref{p19:grid}
allows rational piecewise affine approximation to arbitrary accuracy.
Theorem~\ref{p20:finite} gives exact rational prices through
length ten. Beyond length six the price need not be monotone,
and its positive set can be disconnected.
\begin{question}
For every $L>10$, is the fixed point in \eqref{p20:rec}
optimal? If it fails, can some minimizing price still be chosen
piecewise affine with finitely many rational pieces?
\end{question}

\paragraph{Time and certificate consistency.}
A machine reading fresh choices can merge histories that reach the
same current state. With repeated queries, two histories at that state
can prescribe different future answers. For example, test $y=x_1$,
forget the value on success, and then test $y=x_2$, with absorbing
failure. Fresh choices would incorrectly accept $(x_1,x_2)=(0,1)$.
Theorem~\ref{thm:reset} integrates the later private queries into a
count vector, but its update rule can fail at width three. The path-count restriction leaves this logical issue
untouched. An affine list has only one continuing branch at each
test, which is also the key to Theorem~\ref{thm:eliminate}. Already
the individual-bit disjunction of two independent parities can require
another state. At width three one can verify $y=x$ using individual
bit queries alone. Store each $x_i$ in one of two live states, reject
a disagreement at $y_i$ into a third absorbing state, and repeat.
Thus $k=1$ permits every private string to succeed somewhere.
Proposition~\ref{prop:NP} identifies the strength of allowing
arbitrary reordered second readings. The extra pass of
Theorem~\ref{thm:return} sees only the public input length, so it has
no such consistency requirement.

\begin{question}
With an explicit partial table Theorem~\ref{thm:joint} has polynomial
cost. What is the corresponding complexity when a nonaffine initial
bit is given by an affine list, the changes by equations on the joint
space and $k$ in binary? The fourth-count recursion need only follow
three numbers, but the list of candidate triples can be exponentially
large in this description.
\end{question}

\begin{question}
For $r$ tending to infinity and $kr/\kappa_n$ converging to a positive
finite constant, what determines the correction? The compactness
step in Theorem~\ref{thm:critreturn} fixes the return cycle, and the
proof of \eqref{eq:separate-small} uses bounds on gaps between integers
coprime to $r$. Neither estimate is uniform for arbitrary $r$.
\end{question}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\appendix
\section{Integer check of the limiting constant}\label{app:cert}
For reproducibility the following Python code uses integer arithmetic.
With $Q=10^{22}$ and $s=\sum_{i\le j}\lfloor Q/i^2\rfloor$,
one has $s\le Qa_j^4\le s+j$. Two consecutive integer square roots
give a floor fourth root. The output interval is contained strictly in
the decimal interval of Theorem~\ref{thm:limit}.
\begin{small}
\begin{verbatim}
from math import isqrt
N, Q = 100000, 10**22
s = lo = hi = old_l = old_h = 0
for j in range(1, N + 1):
    s += Q // (j*j)
    l = isqrt(isqrt(s * Q**3))
    h = isqrt(isqrt((s+j) * Q**3)) + 1
    lo += 4 * (l-old_h) // (3*j)
    hi += (4 * (h-old_l) + 3*j-1) // (3*j)
    old_l, old_h = l, h
hi += (Q + 3*N*(N+1) - 1) // (3*N*(N+1))
assert 1391767283*Q < lo*10**9 <= hi*10**9 < 1391767284*Q
print(lo, hi)
\end{verbatim}
\end{small}
The two numerators over $10^{22}$ are $13917672833019243041932$
and $13917672833352573187559$.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{An integer enclosure of the new constants}\label{app:third}
We describe the numerical verification of Theorem~\ref{thm:third}.
With $S_j=\sum_{i\le j}i^{-2}$ and $B(x)=x\log x-x+1$ we have
\begin{align}
 K_{<}&=-\frac12+\frac12\sum_{j\ge2}\frac{\log j}{j^2-1},
      \label{eq:less-sum}\\
 K_{\ge}&=-\frac34+
 \sum_{j\ge2}\left(
 \frac{\log j}{j(j-1)}+
 \frac{j(B(S_j)-B(S_{j-1}))}{4(j-1)}
 +\frac{2j-1}{4j^2}\log\frac{S_j}{S_{j-1}}\right).
 \label{eq:greater-sum}
\end{align}
For the first identity the minimizing integer is $j$ between
$v=(j(j+1))^{-1/4}$ and $v=(j(j-1))^{-1/4}$, with upper
endpoint one for $j=1$. Integration of $jv^3$ contributes
$(1+\sum_{j\ge1}1/(j(j+1)))/4=1/2$ by telescoping.
Integration of $1/(jv)$ gives
$\sum_{j\ge1}\log(j(j+1))/(4j(j+1))$ and the remaining
integral is $-1$.

For the second identity, on $w\ge1$ telescope the differences
$F_h^\circ=B_h-B_{h+1}$ from Lemma~\ref{lem:dilation}. This gives
\[
 \sum_h\frac{F_h^\circ}h=
    \sum_{j\ge2}\frac{1-B_j(w)}{j(j-1)},\qquad
 \sum_h h^2 F_h^\circ=1+\sum_{j\ge2}(2j-1)B_j(w).
\]
For $j\ge2$ the function $B_j(w)$ is the distribution function
of $W_j=jU_j^{1/4}$ for $U_j$ uniform on $[S_{j-1},S_j]$.
The two integrals against $w^{-1}\dd w$ and $w^{-5}\dd w$ use
$\mathbb E\log W_j$ and $\mathbb E W_j^{-4}/4$, respectively.
Substitute the two moments and include the integral of
$w^{-5}-2w^{-3}$ to obtain \eqref{eq:greater-sum}. All
interchanges of nonnegative sums and integrals are justified
by monotone convergence.

For the tail beyond $N\ge3$ set $H(x)=(1+\log x)/x$.
The omitted part of \eqref{eq:less-sum} lies between
$H(N+1)/2$ and $(1+N^{-2})H(N)/2$ by integral comparison.
For \eqref{eq:greater-sum} its lower and upper bounds are
\[
 H(N)+\frac{\log S_N}{4N},\qquad
 H(N)+\frac{\log S_N+1/N}{4N}+\frac{5}{4N^2}.
\]
Indeed $\int_{j-1}^j x^{-2}\dd x=1/(j(j-1))$ and
$0\le\log j-\log x\le1/N$ there for $j>N$. Also
$\log S_N\le\log U_j\le\log S_N+1/N$ and
$\sum_{j>N}(2j-1)\mathbb E W_j^{-4}/4\le1/(4N^2)$.

The script \texttt{verify\_third.py} takes $N=120\,000$ and
scale $Q=10^{32}$. For logarithms it removes powers of two,
then uses
\[
   \log x=2\sum_{i\ge0}\frac{z^{2i+1}}{2i+1},
       \qquad z=(x-1)/(x+1),\quad 1\le x\le2.
\]
After $38$ terms the geometric tail is below $1/Q$. Starting
with $\lfloor Qz\rfloor$ and rounding down at each multiplication
by $z^2$ leaves error at most $9/8$ units in each scaled power,
since $z^2\le1/9$. Rounding each quotient down, the total
shortfall is below $6\cdot38+2$ units per reduced logarithm.
One may stop when the scaled power vanishes because the subsequent
rounded powers remain zero. Using these bounds, the rounded sums
for $S_j$ as above and
$S_N+1/(N+1)\le\zeta(2)\le S_N+1/N$ gives
\begin{align*}
   0.6444134604 &< K_* < 0.6444134610,\\
   0.9367564436 &< A^3 I_\infty < 0.9367564439,\\
   0.2105144199 &< A^3(I_\infty-I_1)<0.2105144201 .
\end{align*}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Numerical enclosure of the upper coefficient}\label{app:numbers}
The accompanying \texttt{verify\_oscillation.py} checks the endpoints
in Theorem~\ref{thm:optimal} by integer and rational operations.
Here are the estimates needed to reproduce the calculation.

Let $N=20000$ and $f$ be one of
$t^{-1}$, $t^{-3/2}$, $(\log t)t^{-3/2}$. On $[N,\infty)$ it is
convex, decreasing and has derivative tending to zero. On each
unit interval the trapezoidal sum minus the integral is the integral
of $f''$ against $s(1-s)/2$, $0\le s\le1$, by two integrations by
parts. Thus for either integrable function the sum after $N$ lies
between
\[
 \int_N^\infty f(t)\dd t-\tfrac12 f(N)
 \quad\text{and}\quad
 \int_N^\infty f(t)\dd t-\tfrac12 f(N)-\tfrac18 f'(N).
\]
The two integrals are $2/\sqrt N$ and $2(\log N+2)/\sqrt N$.
Applying the finite version to $1/t$ and taking the limit gives
\[
 0\le\gamma_{\rm E}-\sum_{j=1}^N 1/j+\log N+1/(2N)
 \le1/(8N^2).
\]
For each logarithm reduce the argument to $r\in[1,2]$ by a power
of two. Sum the first 28 terms of
$2\sum_{j\ge0}v^{2j+1}/(2j+1)$ with $v=(r-1)/(r+1)$, bounding the
tail by $2v^{57}/(57(1-v^2))$. Bound square roots by integer square
roots after scaling by $10^{48}$. For $\pi$ use
$16\arctan(1/5)-4\arctan(1/239)$ and the two alternating sums of
lengths 24 and 25. Outward rounding in the finite sums is at scale
$10^{-24}$. In particular this gives
\[
 2.61237534868<\zeta(3/2)<2.61237534869,\qquad
 3.9322397374<-\zeta'(3/2)<3.9322397375 .
\]
The final comparisons use the rational endpoints before decimal display.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Finite bounds for the intermediate coefficient}\label{sec:computable}
One might worry that Definition~\ref{def:types} trades an asymptotic
limit for an inaccessible supremum. There is a finite approximation
with an explicit error. The point is that a small common dilation of all
positions $z$ moves \emph{every} image coordinate by the same factor,
independently of its integer label.

\begin{proposition}\label{prop:finitelp}
For rational $b>0$ and any positive rational tolerance, one can bound
$\mathcal J(b)$ from both sides to that tolerance by finite rational
linear programs.
\end{proposition}
\begin{proof}
Choose rational $0<r<1<R$ and integer $H_0\ge1$. Restrict $z$ to
$[r,R]$ and all entries $h$ to $h\le H_0$. The total possible loss is
at most
\begin{equation}\label{eq:remove-tail}
 r+\frac1{2R}+\frac{b^2}{2r^3H_0^2}.
\end{equation}
The first two terms follow from the mass bounds in the proof of
Theorem~\ref{thm:limit}. A type containing some $h>H_0$ consumes
weight at least $2r$ per unit mass in the target interval
$[0,b^2/(H_0r)^2]$. Types with $a>b/r^3$ may be replaced by squares.
In testing \eqref{eq:cover}, duplicate copies of the same residue
modulo the same $h$ can be deleted. Thus at most $h$ occurrences of
each $h$ are needed, leaving finitely many types. Their covering
condition can be checked over a common period.

Let $0<d\le1/4$ be rational, $D=1+d$ and $E=1+d^2$. Divide the
target interval up to $1$ at $E^{-2j}$ for integers $j\ge0$, stopping
just below $b^2/(H_0R)^2$ if the latter is at most one. If it exceeds
one, the restricted value is zero. Partition $[r,R]$ geometrically
with endpoint ratios at most $E$, inserting all inverse images $bE^j/h$
of the target cuts. This uses only rational endpoints.

On each source cell $I=[l,u]$ allow masses $m_{\tau I}$ for types
admissible on its interior. Their sum is at most $|I|$.
For each $h$ in the type, assign $2l m_{\tau I}$ to the target cell
containing the image of the interior. Require total assigned weight
at most the length of each target cell and total source mass at most
one. Maximize $\sum_{\tau,I}\Gamma_\tau(u)m_{\tau I}$ and write $W$
for the result. Every restricted measure yields such a feasible
assignment, because endpoint sets have zero mass. A dilation by a
factor in $[1,1+t]$ for $0<t\le1/4$ changes each gain by at most
$5t$. Indeed the change of the first term of \eqref{eq:gamma} is at
most $t$, and the ratio of the two values of $g_a$ is between
$(1+t)^{-1}$ and $(1+t)^3$. Thus $W+5d^2$ bounds the restricted
value from above.

Conversely put the LP masses at the right endpoints $u$, and spread
each of them by the same rule $u\mapsto u\lambda$ for $\lambda$ uniform
on $[1,D]$. All target coordinates remain at most one. The source
density at $z$ is at most
\[
 L_1=\frac{D}{d}\left(1-\frac1{DE}\right).
\]
Indeed the contributing right endpoints lie in $[z/D,z]$, so their
cells have total length at most $z-z/(DE)$, and the density per unit
mass is at most $D/(dz)$. For an individual target coordinate $y_0$
the new coordinate is $y_0/\lambda^2$ and its weight is multiplied
by $\lambda$. At $y$ the density per unit of original target weight
is at most $D^2/(2dy)$. Contributing $y_0$ lie in $[y,D^2y]$, so their
assigned cells lie in $[y/E^2,D^2E^2y]$. Passing from the left to
the right source endpoint increases weights by at most $E$. Thus
target density is at most
\[
 L_2=\frac{ED^2}{2d}(D^2E^2-E^{-2}).
\]
After division by $\max(1,L_1,L_2)$ both constraints are satisfied.
In particular
\[
 \frac{W-5d}{\max(1,L_1,L_2)}
 \le\mathcal J(b)\le W+5d^2+r+\frac1{2R}+\frac{b^2}{2r^3H_0^2}.
\]
Here $0\le W\le1$ and $L_1,L_2\to1$ as $d\downarrow0$. Choose the
truncations first and then the mesh to obtain the stated precision.
\end{proof}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Finite checks of the period model}\label{app:finite}
These checks are independent of the asymptotic arguments. We enumerated
all increasing irredundant lists of integers at least two with sum at
most $60$, including the empty list. Lemma~\ref{lem:irred} justifies the
restriction. Every sublist of an irredundant list is irredundant, so a
redundant prefix cannot lead to a missed example.

To reproduce the enumeration, start with an empty list, period $L=1$
and no residues. Append a larger modulus $m$ if the new sum fits and
deleting any entry changes the new least common multiple. For each
append operation it suffices to take the new residue from
$\{0,\ldots,\gcd(L,m)-1\}$. Indeed the translations preserving all
previous residues are the multiples of $L$, and these give exactly one
orbit for each residue modulo $\gcd(L,m)$. Update $L$ to $\lcm(L,m)$.
Evaluate every prefix as well as every terminal list.

The enumeration gave $8\,026$ lists and $19\,683$ residue assignments
up to translation. Over $204\,939\,739$ positions taken across their
individual periods, direct overlap agreed in every case with the maximum
size of a subfamily passing the pairwise gcd tests. The least period of
each union equaled the least common multiple. These are finite
consistency checks, not evidence for a particular asymptotic constant.
Table~\ref{tab:values} gives a sample of the resulting maxima. In
particular the maximizing budget in \eqref{eq:exact} can be strictly
less than $n-1$.
\begin{table}[htbp]
\centering
\caption{Selected exact values. The state counts use \eqref{eq:exact}.}
\label{tab:values}
\begin{tabular}{r@{\qquad}rrr@{\qquad}rrr}
\toprule
&\multicolumn{3}{c}{$G(n,k)$}&\multicolumn{3}{c}{$D(n,k)$}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
$n$& $k=1$ & $k=2$ & $k=3$ & $k=1$ & $k=2$ & $k=3$\\
\midrule
10&12&21&30&11&21&21\\
20&42&120&280&42&121&212\\
30&120&440&1320&92&441&926\\
40&240&1092&4680&242&1093&3962\\
50&560&2640&12012&424&2641&10012\\
60&880&6930&32760&882&5713&32761\\
\bottomrule
\end{tabular}
\end{table}
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\section{Checks of the finite-width results}\label{app:checks}

\subsection{Scope of the formal proofs}
The accompanying files use Lean 4.19.0 with the standard library.
They address the positive simulation in Theorem~\ref{thm:reset}
and both directions of the classification in
Theorem~\ref{thm:classification}. They also verify the sharp
fourth-count bound of Theorem~\ref{thm:caps}.
A second implementation and small exhaustive tests are described
below. The analytic proofs in this paper are ordinary mathematical
proofs.

\begin{center}
\small
\begin{tabular}{@{}p{.23\linewidth}p{.715\linewidth}@{}}
\toprule
Lean module & Statement checked\\
\midrule
\texttt{Projection} &
The future transformation, the vector invariant, commutation with a
public update, and correctness of the capped answer.\\[3pt]
\texttt{Width} &
Enumeration of $(c+1)^d-c^d$ slots and decoding of a capped histogram
of known total mass. This includes the identity $2c+1$ at width two.\\[3pt]
\texttt{Precompute} &
Factoring the later private tests by variable, including repeated
occurrences, forbidden answers and the contribution of a reset.\\[3pt]
\texttt{Bridge} &
End-to-end equality of the factored simulation and direct counting.
For raw two-state transitions the required commutations follow
from the classification of all four maps.\\[3pt]
\texttt{Cuts} &
Every assignment occurs exactly once, with zero padding after $m$
bits. At any fixed cut, a common total mass and list of $2c+1$ codes
work for all public inputs and both initial states.\\
\bottomrule
\end{tabular}
\end{center}

In particular the theorem \texttt{Certificate.binary\_projection}
compares two expressions, one running the simulation and one summing
over assignments. The theorem
\texttt{Certificate.width\_two\_every\_cut} supplies the code at
each cut. The public input is an arbitrary parameter, so the public
action at a layer may also be a function of that parameter.

\paragraph{The counting theorem.}
The second group of files starts with affine maps defined by preservation
of $x+y+z$. The private cube is the function type
\texttt{Fin} $m\to\texttt{Bool}$. A family of affine equations is
encoded by repeated intersections with single affine tests. The
inconsistent system is allowed. The formalization proves the
following chain of statements.
\begin{enumerate}
\item \texttt{BooleanSpace}, \texttt{Fibers} and \texttt{Counts}
give the basic objects, elimination of a coordinate, parity integration
over a fiber and a normal form for the integer count of an actual list.
\item \texttt{Changes} and \texttt{Eliminate} prove the two half-interval
identities and the sufficiency theorem. The central lemma
\texttt{AffineCount.projection\_general} allows the entire predicate
to depend on the public argument under
\eqref{eq:initial-bit}--\eqref{eq:flat}.
\item \texttt{Closure}, \texttt{FourBits}, \texttt{Characterization}
and \texttt{Minimal} prove necessity. Twelve explicitly listed affine
planes suffice to refute all possible nonempty first exits for the
common four-bit obstruction. Lean checks this finite certificate by
reduction. The file \texttt{Minimal} proves that every function on three
bits has an affine list.
\item \texttt{Machines} proves equivalence with raw two-state programs
and transfers the characterization. For each layer the two possible
actions are arbitrary maps of a Boolean state. The last instruction
is stored first. The file \texttt{Literal} constructs a counterexample
with $3m+4$ individual queries. Thus
\texttt{AffineCount.sharp\_classification} tests preservation on exactly
this length and four public bits, while
\texttt{AffineCount.machine\_preservation} supplies the implication
for arbitrary public dimensions.
\end{enumerate}
\paragraph{Completing a plane of counts.}
The five modules added for Theorem~\ref{thm:caps} work with the
same machine semantics. The theorem
\texttt{AffineCount.form\_iff\_machine} in \texttt{Realization}
proves the converse to the count normal form. In particular a
formal private split is implemented by testing a private bit,
putting an affine output on its exit and lifting the realizing
machine for the residual count. The file \texttt{Forced} proves
that a public test whose exit misses three corners also misses
the fourth. At strictly interior nonmidpoint counts this forces
a private split. The files \texttt{CornerBound} and
\texttt{PlaneFit} give the extremal obstruction in every larger
private dimension and the matching construction, respectively.

The combined theorem \texttt{AffineCount.Fourth.cap\_interval}
in \texttt{CapInterval} has hypotheses
$d\le m$ and $k\le 2^d<2k$. It proves that all triples of
counts up to $k$ can be completed by a two-state affine-query
machine on two public and $m$ private bits, with the same cap
on all four inputs, if and only if $2^d\le k+3$.
The companion theorem \texttt{optimal\_corner} constructs a
machine attaining equality in the extremal example, including
the precise fourth count. The formal argument uses forced
offsets and constructions directly. The running time of
\eqref{eq:fourth}, Lemma~\ref{lem:helly} and the full
parameter-table classification of Theorem~\ref{thm:joint}
remain ordinary mathematical proofs.

We rebuilt all 21 modules from source with warnings treated as errors.
The printed theorem dependencies use only the standard Lean principles
of propositional extensionality, classical choice and quotient soundness,
or subsets of these. The formal statements do not bound the run time
of the constructions. The sharpness arguments for the schedule-preserving
simulation, the global support estimates and the analytic results
are outside the preceding verification.

\subsection{Direct and exhaustive evaluations}
For each of the $16^4$ possible transition choices for the schedule
$y_1,x_1,y_1,y_2$ in width two, we computed the intermediate vector
by individual private assignments for both public inputs and compared
each cut with the factored simulation at caps $1,2,3,4$. We repeated
the check at caps $1,2,3,32$ for $900$ seeded programs of widths two
through six on three public and five private bits, including
noninjective commuting maps. The values agreed in every case.

An independent enumeration used the entire $16$-bit truth table
of the current state as a vertex for four variables. Start at the
zero table and close the set under all allowed queries, with either
of the four maps on each answer. This finite closure includes programs
of arbitrary length. We obtained $21\,216$ functions for single-bit
queries. With $n$ public and $4-n$ private bits, the respective numbers
for separate affine queries were $37\,760$, $30\,912$, $37\,760$ for
$n=1,2,3$. The two inequalities of Theorem~\ref{thm:support} held in
all these cases, using exhaustive minimization for the covering
number. For single-bit queries, every projection of ambiguity at most
one belonged to the single-bit deterministic closure on the public
bits. Allowing arbitrary mixed affine tests gave $50\,304$ functions
on four variables.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo

\subsection{Change sets and constructive counterexamples}
The symbolic implementation in \texttt{affine\_elimination.py} uses
integer bit masks for affine forms. It reduces private coordinates by
row operations. Only the small test harness expands the truth tables
of the predicates. For every predicate on up to four private bits we
tested the affine condition in Theorem~\ref{thm:classification}. For
every failure we generated the individual-bit program from the proof,
counted its successes directly, and verified that the new four-bit
function is absent from the independently enumerated affine closure.
Here are the results, counting predicates and then distinct
programs constructed as witnesses.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$m$ & Predicates & Preserving & Failing & Distinct witnesses \\
\midrule
0 & 4 & 4 & 0 & 0\\
1 & 8 & 8 & 0 & 0\\
2 & 32 & 24 & 8 & 4\\
3 & 512 & 104 & 408 & 67\\
4 & 131\,072 & 616 & 130\,456 & 1\,068\\
\bottomrule
\end{tabular}
\end{center}
The positive tests include every preserving predicate in the table,
$1\,000$ sequences of three eliminations checked after each step, and
thresholds on examples with as many as $256$ private bits. In the
last examples the known counts are sums of the dyadic group sizes
from the sharpness construction. The tests use them directly, without
expanding all assignments.

For a further exhaustive check, construct one list for each of the
$50\,304$ functions on four bits in the mixed affine closure. Use
$m=1,2,3$ private bits in turn and every preserving predicate for each
choice. This gives $50\,304(8+24+104)=6\,841\,344$ pairs of lists
and predicates. On every public assignment the normalized result
agreed with direct counting. This checks the accompanying implementation
on the stated finite range. It is separate from the Lean proof.

The arity tests used the following independent minimization. At a
proposed arity, search all admissible affine tests for a nonempty
proper exit on which the table is affine. If such an exit exists,
keep any one of them and repeat on the other half. This is exact
since a successful list remains correct under restriction, with its
original tests available on the smaller domain. If the table is
affine on the current domain, finish with an affine output. Among
three-bit functions we found two constants, $238$ further functions
of minimum arity one, and $16$ of minimum arity two. The construction
in the parity case of Theorem~\ref{thm:arity} gave the stated
minimum on all $210$ triples $1\le n\le7$, $0\le m\le5$,
$1\le s\le5$. We also tested the relative ternary condition against
affine hull intersection for all $131\,070$ pairs $(k,S)$ with
$1\le k\le16$ and $S\subseteq I_k$ on four index bits.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{Checking parameter tables and return residues}
The file \texttt{parameter\_tables.py} implements the fourth-count
minimum, reconstruction, the decision in Theorem~\ref{thm:joint}
and actual elimination on a promised block. For an independent
comparison we stored a Boolean array of attainable quadruples.
A public exit fills all choices on the complementary line and
a private exit translates an array from the previous dimension.
For $m\le2$ we also obtained the whole array by enumerating raw
program functions using the closure method above.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$m$ & Quadruples examined & Attainable & Maximum of $T_m$\\
\midrule
0&16&16&0\\
1&81&81&0\\
2&625&593&1\\
3&6\,561&4\,889&5\\
4&83\,521&40\,593&13\\
5&1\,185\,921&332\,713&29\\
6&17\,850\,625&2\,697\,985&61\\
\bottomrule
\end{tabular}
\end{center}
Taking the first occupied fourth position agreed with the recursion
for all $55\,633$ sorted triples with repetitions across these
dimensions. We evaluated $8\,203$ reconstructed lists directly.
A separate enumeration kept all possible default regions of every
truth table on up to four bits, using all flags of affine spaces.
It found no minimal obstruction of size greater than three. With
four bits this compared $65\,536$ truth tables and $307$ nonempty
affine spaces. We also evaluated the compiled answers directly on
$600$ seeded parameter examples.

For Lemma~\ref{lem:cylinder}, the file \texttt{check\_residues.py}
checked all $41\,478$ cylinder specifications on $1\,172$ pairs
$r\le120,u\le96$ with $u$ supported on the primes of $r$, in
rational arithmetic. Numerical solutions of the full residue
linear program agreed on $407$ of these pairs selected by
$r\le60,u\le36$. A further rational test checked $353\,218$
inequalities on extended residue periods. In the range
$1\le r\le10\,000$, the failures of \eqref{eq:finite-test}
were exactly $2310$ and $6930$. These checks have finite scope.
They supply neither the general extremal proof nor the asymptotic
passage from finite lists to measures.

For the shortening step in Section~\ref{sec:length}, we checked
the formula for $w_d$ by direct integration with rational
endpoints for $2\le d\le2001$. The script
\texttt{check\_multiplicities.py} subdivided $59\,962$ intervals
for nine length caps from $64$ to $1024$. At each endpoint of
each piece it checked the closed-interval versions of the
compatibility inequalities and a bound on the replacement loss.
It also checked the equalities of source and target masses for
$39\,674$ factor pairs counted across the nine caps. All these
checks used rational arithmetic. A separate floating-point
test compared $9\,145\,656$ candidate prices in the initial range
with the label predicted by Lemma~\ref{lem:stability-labels}.

For Theorem~\ref{thm:three-prices}, the script
\texttt{check\_three.py} tested all $425$ residue specifications
with sorted induced moduli up to four and length at most three.
It recovered the four possible irredundant lists. For their
$14$ ordered ratio profiles after the denominator reduction, it
checked the price inequalities at $140$ endpoints in rational
arithmetic. Direct integration of the assignment gave the same
coefficient as the signed slope calculation.
% Research archive https://github.com/PolloXDDD/pnp-trial-astra-repo
\subsection{Checking both sides of the packing formula}
The gap identity \eqref{p19:gap} provides an exact test for a
candidate price and allocation. For rational piecewise affine
prices and rational step allocations, refine at all dilated
breakpoints. Check the inequalities at the two ends of each piece,
using one-sided limits. Then integrate by \eqref{p19:integrate}.
For example, the following rows implement the allocation of
Theorem~\ref{thm:three-prices} in \eqref{p19:pack}. The density
$x_P$ vanishes elsewhere. The singleton is accounted for in $B$.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Profile $P$ & Left endpoint of $t$ & Right endpoint of $t$ & $x_P$\\
\midrule
$(2,2)$ & $1/3$ & $3/7$ & $1/8$\\
$(2,2)$ & $3/7$ & $3/5$ & $7/64$\\
$(3,3,3)$ & $2/5$ & $4/7$ & $7/216$\\
$(2,4,4)$ & $3/7$ & $6/7$ & $1/32$\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{cover\_prices.py} generated the $13$ ordered
profiles after removing the singleton and ratios at most one.
It checked $92$ endpoint inequalities on $[0,1]$ and five distinct
load events. Direct integration of $c_P x_P$, including the baseline
$1/2$ in the total, and separate integration of the price both
gave $739/1152$. This finite check illustrates the formula.
The general arguments in Section~\ref{sec:sharp-price} are ordinary
mathematical proofs outside the Lean development.

\section{Certificates for the fixed-length prices}\label{app:prices}

The following are the exact costs in Theorem~\ref{p20:finite}.
They are computed twice, by integrating successive affine pieces
after subtraction of $1-s$ and by summing the slope jumps.
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$L$&Numerator of $\gamma_L$&Denominator of $\gamma_L$\\
\midrule
4&2969&4608\\
5&8022827&12441600\\
6&89865709&139345920\\
7&279291486899679197&433056557455441920\\
8&282197763956661855839&437561510942932992000\\
9&4949793563443727786519&7674894439069777920000\\
10&212967615938961028100277143777&330216570312010626288844800000\\
\bottomrule
\end{tabular}
\end{center}

For the checks below, a list is counted after the length, density,
multiplicity and divisor tests of Lemma~\ref{p20:simpson}.
The next column counts lists failing a price inequality. Each
of those was ruled out by the residue search. The last column
gives the number of step intervals in a separate primal witness,
with different profiles counted separately.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$L$ & Candidate lists & Residue exclusions & Primal intervals\\
\midrule
4 &10 &0 &14\\
5 &42 &0 &47\\
6 &237 &0 &104\\
7 &1\,515 &8 &454\\
8 &11\,299 &38 &902\\
9 &100\,939 &214 &2\,742\\
10&1\,084\,845 &949 &6\,133\\
\bottomrule
\end{tabular}
\end{center}

From \texttt{work/tests} run \texttt{python3 -B check\_prices.py}
and \texttt{python3 -B pack\_prices.py}. The complete output is
in \texttt{price-checks.txt}. The code uses the Python standard
library and exact integers and fractions. To regenerate the input
data, run \texttt{python3 -B find\_prices.py 4 10} and compare
standard output with \texttt{price-certificates.json}. The search
can be omitted when checking a certificate.

For speed, each rational test row is cleared of denominators to
give $\sum_i V_{d_i}\ge R$ with nonnegative integers. In a field
of radix $2H$ for a power of two $H>\max(R,L\max V_d)$ put
$H-R+\sum_i V_{d_i}$. Its high bit is one exactly when the
inequality holds, and there is no carry into the next field.
This checks many separate inequalities with one integer addition
per entry and a mask.

The option \texttt{--direct} uses the residue search in the proof.
The default first splits modulo a prime $p$ dividing the smallest
modulus. A class with $p\mid d$ is confined to one fiber and has
modulus $d/p$ there. Every other class appears in each fiber with
modulus $d$. Try every distribution of the confined classes up to
permutation of the fibers, recursively testing each fiber. The
sum of the moduli decreases on each branch. Allowing common
classes to choose residues independently across the fibers gives
a necessary test. Whenever it passes, direct residue search is
still required. Both methods gave the same exclusions.

For independent integration of \eqref{p19:pack}, all the smaller
ratios of the chosen partitions are reciprocals of integers at
least two. Subdivide the selected intervals at every endpoint
divided by an integer, stopping below the first selected nonsingleton
position. This set of cuts is finite and closed under the required
further divisions above the cutoff. In descending order, assign
exactly the remaining load using \eqref{p20:back}. The verifier
then starts again with an empty load table, adds every occurrence
at both scaled endpoints, and integrates $c_P x_P$ by splitting
where $\ell_i t=1$. Adding $1/2$ gives every fraction displayed
above. These are finite computer-assisted proofs and cross-checks.
They are outside the Lean formalization and imply no assertion
for $L>10$.

\end{document}